\documentclass[11pt,a4paper]{article}
\usepackage[left=25.5mm,right=25.5mm,top=23mm,bottom=25mm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,array,longtable,booktabs,calc}
\providecommand{\mathscr}{\mathcal}
\usepackage[unicode,hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\hypersetup{pdfauthor={Chunqing Liu and Chuyu Liu},pdftitle={Recognizing Closed Balls among Positive Monotone Rauzy Tiles in Every Order},pdfsubject={MSC 37B10, 28A80, 52C22, 11K16; CC BY 4.0}}
\makeatletter\def\ps@licensed{\let\@oddhead\@empty\let\@evenhead\@empty\def\@oddfoot{\normalfont\rlap{\footnotesize\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}\makeatother
\title{Recognizing Closed Balls among Positive Monotone Rauzy Tiles in Every Order}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\begin{document}
\maketitle\thispagestyle{licensed}
\begin{abstract}We give a finite arithmetic test for a central Rauzy tile to be intrinsically a closed ball. The input consists of any number of positive weakly decreasing substitution coefficients, with final coefficient one; the tile is formed from all prefixes of the fixed word. In orders at least five, failure of ballity is equivalent to a periodic ternary carry whose two digit streams pass strict reversed lexicographic tests at every phase. A directed graph with exactly \(5\cdot3^{n+1}-(16n+52)2^{n-1}+14n+9\) template states detects such a carry. Two explicitly listed quartic exceptions give a single test in every order. The proof treats both the complete set of addresses at a contact and the passage from local manifold charts to a global intrinsic ball. For fixed order the ball parameters have a rational generating function and a positive rational density. These statements concern the intrinsic tile and do not classify its ambient embedding.\end{abstract}
\noindent\textbf{Keywords:} Rauzy tile; Pisot substitution; intrinsic ball; symbolic dynamics; finite automaton.\par\noindent\textbf{Mathematics Subject Classification (2020):} Primary 37B10; Secondary 28A80, 52C22, 11K16.
\begingroup\small\tableofcontents\endgroup\clearpage
\section{The recognition problem}\label{sec:intro}

A substitution determines a lattice walk by counting the letters in its successive prefixes. Project the walk onto the contracting eigenspace of the substitution matrix. Its closure can fill out a set with interior, but the topology of that set is not read off from the eigenvalues. The difficulty is local: two addresses may meet in a way not seen in a cell model, and a third address through the same point can join pieces that appeared separated. We prove that for a positive monotone family of arbitrary order these alternatives can nevertheless be decided by integer arithmetic.

Rauzy introduced the tribonacci construction \cite{Rauzy}. In degree three, the planar boundary-graph method of Siegel and Thuswaldner \cite[Theorems 4.11, 4.13 and 6.18]{ST} and Loridant\textquotesingle s disk criterion \cite{Loridant} provide the relevant precedents. Minervino and Steiner \cite[Theorems 1 and 4]{MS} analyze tilings associated with Pisot numeration; a tiling assertion alone supplies no ball chart. For integral self-affine tiles in dimension three, Conner and Thuswaldner \cite[Theorem 7.24]{CT} give a recognition criterion with hypotheses on the boundary and on loops; see also Thuswaldner and Zhang \cite{TZ} for collinear digits. Higher-dimensional arithmetic ball criteria are known in other families. Deng, Liu and Ngai \cite[Theorem 1.6]{DLN} characterize tame balls for their triangular expanding matrices and complete rectangular digit grids. Their comparison, between the shearing coefficients and diagonal expansion factors, concerns a different construction. Here the input is the companion matrix of a Pisot unit; the stable action is a contraction, and the digits must belong to actual occurrences of letters in one fixed substitution word.

The quartic classification \cite{Quartic} and the classical equal-to-one family \cite{Classical} are special cases against which one can test a uniform criterion. The question here is whether one can pass from a defect in a finite arithmetic graph to a defect of the \emph{whole tile}, and conversely whether the absence of that defect determines the entire intrinsic ball, without requiring an input-specific analysis of its boundary.

Let \(n\ge2\) and

\[
b_1\ge\cdots\ge b_{n-1}\ge b_n=1,
\qquad\sigma(i)=1^{b_i}(i+1)\ (i<n),\qquad\sigma(n)=1.
\]

Let \(K_b\) be the closure of the projections, along the Perron line, of the population vectors of \textbf{all} finite prefixes of the fixed word beginning in \(1\), including the empty prefix. Its stable ambient space has real dimension \(n-1\). Set

\[
g_j=b_j-b_{j+1}\quad(1\le j<n),\qquad b_h=1+\sum_{j=h}^{n-1}g_j.
\]

For a periodic word \(D\in\{-1,0,1\}^{\mathbb Z}\), with all indices read cyclically, define

\[
\Delta_iD=D_{i-1}+D_{i+n}-(b_1+1)D_i+\sum_{j=1}^{n-1}g_jD_{i+j},
\qquad r_i=(\Delta_iD)^+,\quad s_i=(-\Delta_iD)^+.
\tag{1}
\]

Call \(D\) \textbf{admissible} if every consecutive \(n\)-window contains both \(-1\) and \(1\) and, for \(d=r,s\), at every phase \(i\),

\[
(d_i,d_{i-1},\ldots,d_{i-n+1})<_{\mathrm{lex}}(b_1,\ldots,b_n).
\tag{2}
\]

This is a strict inequality. Matching all \(n\) entries is forbidden. Short periods are wrapped when testing windows and reversed blocks. Put

\[
P_n=5\,3^{n+1}-(16n+52)2^{n-1}+14n+9.
\tag{3}
\]

\textbf{Theorem 1 (uniform arithmetic ball criterion).} For every \(n\ge5\),

\[
K_b\cong\overline B^{n-1}\iff
\text{no admissible periodic word of period }p\le P_n\text{ exists}.
\tag{4}
\]

If an admissible word exists, the same original tile has a genuine nonmanifold point. The point supplied by the complete-source theorem need not be the point represented by the first unsafe pair.

There is also a literal all-order version. Let \(\mathcal E\) consist of the two full order-four coefficient vectors \((1,1,1,1)\) and \((2,2,2,1)\). Then, for all \(n\ge2\),

\[
K_b\cong\overline B^{n-1}\iff b\in\mathcal E\ \text{or no admissible word of period }p\le P_n\text{ exists}.
\tag{5}
\]

The low-order inputs are explicit: order two is an interval; order three is a disk exactly when \(2b_2-b_1\le3\) \cite{Loridant}; the established order-four classification is

\[
\max(b_1-b_2,b_2-b_3)>b_3-3,\qquad
2b_2-b_1<2b_3,\qquad(b_1=b_2\ \text{or}\ b_2>b_3).
\tag{6}
\]

The comparison below of the published geometric classification \cite{Quartic} with the signed graph gives exactly the two exceptions in \(\mathcal E\). Formula (4) is the statement without exceptions in high order; formula (5) retains the established low-order cases. Under the unary convention \(\sigma(1)=1\), the zero-dimensional projected object is a point; the expanding-root argument concerns \(n\ge2\).

\subsection{The geometric passage}

Call two heads at the same depth a \emph{contact} if their closed cylinders meet. The difference of their two lattice labels is a carry. Its width is the range of the partial sums of the carry coordinates, starting with zero. The contact is \emph{safe} when the width is at most one. Write \(U(b)\) for the existence of a genuine unsafe contact. For a point of the tile, keep \textbf{all} central addresses through it, not only a pair responsible for a given contact. At sufficiently large depths their labels identify the same finite vertex set and their safe edges stabilize. This defines the complete central safe-source graph at the point.

The proof uses the following three implications, whose hypotheses are distinct. A ternary word satisfying (1)--(2) is equivalent to a genuine unsafe contact: the arithmetic proof in Section~\ref{sec:occ} works in both directions and retains the original digit language. If there is no such contact, the construction of local charts yields ball or half-ball neighborhoods at all points; the global recognition argument then gives a closed ball. If there is such a contact, the separation argument in orders at least five produces, possibly at another point of the same tile, a disconnected complete central safe-source graph. The separation of its central sectors rules out a manifold-with-boundary neighborhood there. These implications do not assert that the original pair alone detects the local topology or that a spherical physical boundary suffices for intrinsic recognition.

\paragraph{Organization of the proof.}
In Section~\ref{sec:occ} we establish original occurrence legality, interpolate actual width-two contacts and realize periods; in Section~\ref{sec:sources} we prove that the complete central source graph is finite and stabilizes. The local geometric recognition is proved in Section~\ref{sec:geom}; the passage to the global intrinsic ball is proved in Section~\ref{app:global}. The full-width minimum-mass principle and the all-source disconnection argument are established in Sections~\ref{neg:mass} and~\ref{neg:main}. The signed graph of Section~\ref{sec:graph} then gives the stated finite test, followed by the parameter and counting consequences. Appendix~\ref{app:mixed} contains the finite mixed-word calculation used in the geometry proof; Appendix~\ref{neg:sparse} supplies the explicit exceptional-support and small-order constructions used in the disconnection argument. They are proofs of the stated sublemmas, not assumptions on the original tile.

\section{Occurrences, interpolation and simultaneous central realization}\label{sec:occ}

In this section, write \(B_h=b_h\) and index gaps from zero: \(g_j=B_{j+1}-B_{j+2}\) for \(0\le j\le n-2\). Thus \(g_j\) here is \(g_{j+1}\) in Section~\ref{sec:intro}. The uncentered ternary window \(u=D+1\) takes the values \(0,1,2\); adding a constant does not change its signed digit difference. In these coordinates \[
\delta_i=u_{i-1}+u_{i+n}-2u_i+\sum_{j=0}^{n-2}g_j(u_{i+j+1}-u_i).
\] The two nonnegative streams are \(r_i=(\delta_i)^+\) and \(s_i=(-\delta_i)^+\). They must give strictly smaller reversed \(n\)-blocks than \(B\) at every phase. \subsection{Original occurrences, slab labels and the whole tile}

Let \(M\) have first row \(B\) and ones on the subdiagonal. The decreasing function \(\sum_{h=1}^n B_h x^{-h}\) equals one at a unique \(\beta\in(B_1,B_1+1)\). The inequalities at the two endpoints follow from the first summand and the infinite geometric series with numerator \(B_1\), respectively. Set

\[
t_j=\sum_{h=j+1}^n B_h\beta^{j-h},\qquad
p_j=t_j-t_{j+1}\quad(0\le j<n),\qquad
\ell=(t_0,\ldots,t_{n-1}).
\]

Here \(t_0=1,t_n=0,\ \beta t_{h-1}=B_h+t_h,\ \ell M=\beta\ell\). Subtracting the shifted sums gives

\[
p_j=\sum_{b=1}^{n-j-1}(B_{j+b}-B_{j+b+1})\beta^{-b}
       +B_n\beta^{-(n-j)}>0,\qquad \sum_jp_j=1 .
\]

The characteristic polynomial \(P=X^n-\sum_{h=1}^n B_h X^{n-h}\) factors as \((X-\beta)Q\), where \(Q=X^{n-1}+t_1X^{n-2}+\cdots+t_{n-1}\). At a zero \(z\) of \(Q\), the identity \((X-1)Q=X^n-\sum_{j=0}^{n-1}p_jX^{n-1-j}\) excludes \(|z|>1\). Equality at modulus one forces the constant and linear powers to have the same argument, hence \(z=1\), whereas \(Q(1)>0\). A proper monic integral factor missing \(\beta\) would have a nonzero integral constant term of modulus less than one. Consequently \(P\) is irreducible. The successive monic polynomials \(t_j=\beta^j-B_1\beta^{j-1}-\cdots-B_j\) form a rationally independent list. Write \(\pi\) for projection along the expanding eigenline onto \(\ker\ell\), \(H=M|_{\ker\ell}\) and \(v=\pi e_1\). Then \(\pi M=H\pi\), \(H^m\to0\) exponentially, and \(M\) is unimodular.

An occurrence in the image of a \textbf{high} letter \(h\) has prefix population \(d e_1\). For \(0\le d<B_h\) the \textbf{low} letter is 1. For \(d=B_h\) and \(h<n\) the low letter is \(h+1\). These are all the occurrences. With \(I_h=[0,t_{h-1})\), the sets \((d+I_{\rm low})/\beta\) partition \(I_h\). In particular the terminal equality at \(h=n\) is forbidden.

Write \(\Gamma=\{w\in\mathbb Z^n:0\le\ell w<1\}\). A digit step is \(Mw'=w+d e_1\) with both labels in \(\Gamma\). Then \(d=\lfloor\beta\ell w'\rfloor\). A finite slab path has an original decoration. Start at its high end with letter 1 and apply the interval partitions downwards. At each step the partition produces precisely the given digit and the next height belongs to the indicated low interval. For an infinite slab path, finite branching of the tree of decorations of its finite heads gives one coherent infinite decoration. Conversely a decorated path from height zero stays in its successive intervals because zero belongs to every possible initial \(I_h\).

The sums \(\sum_{i\ge0}H^i d_i v\) of paths from zero give exactly \(K\). Each finite head of length \(m\) ending at high letter \(h\) selects a position in \(\sigma^m(h)\). Fix one occurrence of each \(h\) in the fixed word, with preceding population \(P_h\). All letters occur by the substitution chain. The chosen head sum differs from a fixed-word prefix projection by \(H^m\pi P_h\), uniformly tending to zero. Conversely any fixed-word prefix together with its next letter occurs at the beginning of some \(\sigma^m(1)\). Its finite occurrence head extends by zero digits at high letter 1. Compactness of the address space and convergence of the series finish the identification.

The parent of a slab label is \(F(w)=Mw-\lfloor\beta\ell w\rfloor e_1\). It lies in \(\Gamma\) and is unique. A digit head from zero has displacement \(H^m\pi w\) at its endpoint \(w\), by telescoping. Its complete continuations are precisely the slab continuations concatenated to that head, by the decoration argument. Thus from two heads at the same depth one can test coincidence at the cut using the two labels plus their tails. Conversely any pair of full original addresses gives such cut labels.

\subsection{Homogeneous coordinates and stabilization}

For \(q\in\mathbb Z^n\) define \({\rm wd}(q)\) to be the width of \(0,q_1,q_1+q_2,\ldots,\sum_{h=1}^n q_h\). Width at most one means that the nonzero components alternate between \(+1\) and \(-1\), including the empty case and either initial sign. The safe-carry convention excludes the two single carries \(\pm e_1\). They cannot occur between slab labels since \(\ell e_1=1\) and the slab is half open. On true pairs, unsafe therefore means \({\rm wd}(q)\ge2\).

For a single one-sided inverse path, the subdiagonal equations allow one to write

\[
w_i=(X_i-X_{i-1},X_{i+1}-X_i,\ldots,X_{i+n-1}-X_{i+n-2})
       =:\nabla_i X .
\]

Choose any initial additive integer constant and then use the overlapping differences. Telescoping gives

\[
\ell w_i=\sum_{j=0}^{n-1}p_jX_{i+j}-X_{i-1},\qquad
X_{i-1}=\left\lfloor\sum_{j=0}^{n-1}p_jX_{i+j}\right\rfloor. \tag{O1}
\]

Conversely any integer sequence obeying (O1) gives a slab path. The shifted difference vectors have matching subdiagonals, so \(Mw_{i+1}-w_i=d_i e_1\) for some integer, necessarily \(d_i=\lfloor\beta\ell w_{i+1}\rfloor\). This converse will also apply to the new paths constructed below.

For a single label take a homogeneous window \(R=(X_i,\ldots,X_{i+n-1})\), defined up to common translation. Its parent window is \((\lfloor\sum p_jR_j\rfloor,R_0,\ldots,R_{n-2})\). The inserted integer belongs to the old range and is strictly below its maximum when the window is nonconstant. Within \(n\) parent steps either a constant has appeared or every copy of the old maximum has left. A constant window represents the zero label by (O1). Thus a window of width \(k\) reaches zero by \(nk\) steps. The full carry width of each such single label is at most \(k\), since the additional entry from (O1) is also in the window range.

Follow both tails of a genuine intersection. Write their homogeneous sequences as \(X,Z\) and \(D=Z-X\), so \(q_i=\nabla_iD\) is their difference. The contracting projection \(\pi q_i\) equals a difference of two stable digit tails, up to sign. Those tails are uniformly bounded at the fixed input \(g\), since the digits are bounded by \(B_1\). Also \(|\ell q_i|<1\). The map \((\pi,\ell)\) is invertible onto its image, so all components of all \(q_i\) are bounded. Now

\[
 \left|\sum_{j=0}^{n-1}p_jD_{i+j}-D_{i-1}\right|<1 .
\]

The integer \(D_{i-1}\) lies in the closed interval \(J_i\) spanned by \(D_i,\ldots,D_{i+n-1}\). Consequently \({\rm wd}(q_i)={\rm width}(J_i)\) and \(J_i\subseteq J_{i+1}\). These integer intervals have bounded width by the component bound. They stabilize. Starting from an unsafe cut makes their eventual width \(k\ge2\). After discarding a finite prefix and translating \(Z\) by an integer, every remaining \(D_t\) is in \([0,k]\), and every remaining \(n\)-window contains both 0 and \(k\).

\subsection{Interpolating a genuine width-two witness}

The scalar parent in (O1) is coordinatewise nondecreasing and commutes with integer translations. Both facts are needed. At each surviving index \(t\) consider the integer interval

\[
 \max(X_t,Z_t-(k-2))\ \le\ W_t\ \le\ \min(X_t+2,Z_t). \tag{O2}
\]

It is nonempty because \(0\le Z_t-X_t\le k\). All four sequences defining its bounds solve (O1). Choose any integer in each of the last \(n\) intervals of a finite segment. Propagate \(W\) backwards by (O1). If the next window is above both lower solutions, monotonicity puts its computed parent above both of their parents. Both upper inequalities propagate in the same way. This constructs arbitrarily long finite solutions of (O2) and of (O1) off their final window. Each coordinate has at most three choices. A diagonal subsequence as the terminal time tends to infinity gives an infinite \(W\) satisfying both equations everywhere on the tail.

At \(D_t=0\), (O2) forces \(W_t=X_t\). At \(D_t=k\), it forces \(W_t=X_t+2\). Hence \(u=W-X\) is ternary and every \(n\)-window contains 0 and 2. Equation (O1) gives \textbf{two genuine slab paths}, with differences \(\nabla_i u\). For their actual digits \(a_i',b_i'\), the first component of \(M\nabla_{i+1}u-\nabla_i u\) is exactly the displayed \(\delta_i=a_i'-b_i'\). Dropping the common digit part yields \(r_i\le a_i'\) and \(s_i\le b_i'\). This constructs an entire compatible tail. Pointwise deletion of middle digits alone gives a weaker object, which need not have a common legal lift.

One can also interpolate a whole chain at the same tail point. For each \(h=0,\ldots,k\), use (O2) with 2 replaced by \(h\) and choose terminal values \(\min(X_t+h,Z_t)\). Consecutive terminal sequences are ordered and differ by at most one. The parent preserves both inequalities, including the upper comparison with the preceding sequence plus one. Take the diagonal limit jointly for these finitely many sequences. At every old minimum they all equal \(X_t\), and at every old maximum their values are \(X_t+h\). Consecutive difference windows therefore have width one. All these true slab paths meet at the original \textbf{tail} point by bounded differences and stable telescoping. Statements about how their ancestors sit at a prescribed coarse cut require further information.

Larger original carries occur even with order fixed. In any \(n\ge3\), including \(n=9\), take \(g_1=2k\) and all other gaps zero, \(k\ge2\). The two-symbol period \(0,k\) has signed digits of magnitude \(k(1+{\bf1}_{n\ {\rm odd}})\), strictly within \(B_1=2k+1\). The realization in the realization argument works for this width \(k\) as well. The bound of two is on the width of a witness needed to decide existence.

\subsection{Literal cycles, period bound and central heads}

\textbf{Lowering and direction of reading.} Suppose a digit \(d\) is legal from high letter \(h'\). A digit \(0\le e\le d\) is legal from every \(h\le h'\), and its resulting low letter is at most the old one. Indeed \(e<B_h\) resets to 1. In the remaining case, monotonicity of the bounds forces \(e=d=B_h=B_{h'}\), the old equality was legal, and \(h+1\le h'+1\). Thus a coordinatewise lowered finite word is readable from high letter 1. Applying this to the two genuine paths of the interpolation argument proves the claim for all finite blocks of \(r,s\).

For a periodic nonnegative stream \(d\), readability of its finite blocks is equivalent to the strict reversed test. From high letter 1, equality advances through \(B_1,B_2,\ldots\), a strict smaller digit resets to 1, and matching all \(n\) bounds is illegal. Conversely the strict reversed test supplies a strict reset within \(n\) digits each time a read starts at 1. It therefore supplies arbitrarily long reads. The same argument tests a circular word of period less than \(n\) by wrapping its indices.

\textbf{The finite signed graph.} A state is \((w,h_+,h_-)\), where \(w=(u_i,\ldots,u_{i+n})\) and both of its length-\(n\) windows contain 0 and 2. The letters \(h_\pm\) are the two high letters ready to read phase \(i\). Choose \(x=u_{i-1}\) and require \((x,w_0,\ldots,w_{n-1})\) to be a valid new window. Evaluate \(\delta_i\) using this predecessor, read \(r_i,s_i\) from the two marks by the original occurrence rule, and advance to the new window with the resulting marks. The graph scans toward \textbf{decreasing} phases. Initialize both marks at 1 at any valid window. Since one of the two digits is always zero, at most one resulting mark exceeds 1. There are at most \(S=(2n-1)3^{n+1}\) reachable states.

The tail in the interpolation argument gives arbitrarily long paths in this graph at its fixed \(g\). A repeated state gives a cycle, and a simple cycle has length at most \(S\). Its overlapping windows read around the cycle specify an ordinary ternary periodic word. Its recurrent marks give legal finite reads, hence the strict reversed test at every phase. Conversely a periodic word satisfying the strict reversed test gives arbitrarily long paths from the initial marks, and hence a cycle. This proves the symbolic pumping step for \textbf{genuine} contacts.

\textbf{Realization at the central tile.} Take any periodic integer word of width \(k\ge2\) with both endpoints in every \(n\)-window and with legal positive and negative parts of the difference stream. Let \(Q_i=\nabla_i u\). For the two streams there are unique periodic real solutions of

\[
 \beta y_{i+1}=y_i+r_i,\qquad \beta z_{i+1}=z_i+s_i .
\]

For instance \(y_i=(\sum_{j=0}^{p-1}\beta^j r_{i+j})/(\beta^p-1)\). Starting at zero an integer number \(m\) of periods earlier gives \((1-\beta^{-mp})y_i\). Its legal finite decoration puts this height in \([0,1)\), giving \(y_i\le1\) and likewise \(z_i\le1\). The \(\delta_i\) sum to zero by cyclicity. If every \(\delta_i\) were zero, then at a minimum of \(u\) each neighbor contribution to \(\delta_i\) would be nonnegative. The predecessor has unit weight, so must also be a minimum. Continuing around the period would make \(u\) constant. Both signs therefore occur, and all \(y_i,z_i\) are strictly positive. Applying \(\ell\) to the matrix recurrence and using periodic uniqueness gives \(y_i-z_i=\ell Q_i\).

At phase 0 subtract \(b=\min(y_0,z_0)>0\) from both heights. If \(y_0\ge z_0\), take the lattice pair \((Q_0,0)\). In the other case take \((0,-Q_0)\). Its heights are exactly the two shifted heights in \([0,1)\), including when an original periodic height equalled 1. Follow the two literal digit streams from these labels. Unimodularity supplies integer children. After \(j\) steps the heights are \(y_j-b\beta^{-j},z_j-b\beta^{-j}\), strictly below one and nonnegative by the digit recurrence. They give true slab paths. Their differences are \(Q_j\), by uniqueness of the matrix step. Since \(Q_j\) is bounded,

\[
\pi Q_0+\sum_{j\ge0} H^j(r_j-s_j)v
       =\lim_{m\to\infty} H^m\pi Q_m=0 .
\]

Thus the two tail points coincide. The nonzero initial label has homogeneous window \(\pm(u_0,\ldots,u_{n-1})\) up to translation. It reaches zero by \(nk\) parent steps. The other label uses zero digits to the same depth. Reversing these parent paths and concatenating the slab continuations yields \textbf{two addresses from the actual central source}. Their cut difference \(Q_0\) has width \(k\). At \(k=2\) this proves the \(2n\) depth bound and completes both implications of the criterion.

\subsection{Proof of the positive nonincreasing-gap lemma}

Suppose \(g_0\ge g_1\ge\cdots\ge g_{n-2}\ge1\). The following proof excludes even a cyclic word whose streams are obtained by keeping only the digits at extreme centers, with zeros at middle centers. Call these its \textbf{clipped streams}. One digit is active at a minimum, the opposite digit at a maximum. Both use the same original strict occurrence reverse lexicographic test of the main theorem.

Write \(v_i=u_i-1\). Reflect \(v\mapsto-v\) if necessary to make the period sum nonnegative. Reflection exchanges the two streams. There is a phase \(i\) such that \(v_i=-1\) and

\[
 S_b=\sum_{s=1}^b v_{i+s}\ \ge0\qquad(b\ge1).
\]

To see this, take running sums over one period and minimize the running sum \textbf{immediately after a negative step}, among all such steps of that period. These steps exist. Any later negative step has post-step sum at least this minimum, also after a wrap because the period drift is nonnegative. Between negative steps the sums do not decrease. This choice secures the specified negative center even at positive drift.

Attempt the positive-stream read at \(i,i-1,\ldots\) from high letter 1. Suppose the centers \(i-k,\ldots,i\) all have \(v=-1\) and the first \(k\) digits have matched, \(0\le k<n\). Write \(m=n-k\) and use

\[
 b_s=g_{k+s-1}\quad(1\le s<m),\qquad b_m=1 .
\]

At the low extreme \(i-k\), substitution in \(\delta\) cancels the first \(k\) gap terms against \(B_{k+1}\), giving

\[
\begin{aligned}
 \delta_{i-k}-B_{k+1}
 &=1+v_{i-k-1}+\sum_{s=1}^{m}b_s v_{i+s}\\
 &=1+v_{i-k-1}+S_m+\sum_{s=1}^{m-1}(b_s-b_{s+1})S_s\ \ge 0 .
\end{aligned}\tag{O3}
\]

All summands on the last line are nonnegative, including when \(m=1\). A positive difference violates the read immediately. Equality forces \(v_{i-k-1}=-1\) from the first summand, so the next center is again an actual low extreme and the current equality advances the same stream. Starting at \(k=0\), one either exceeds a bound or reaches the forbidden equality at \(B_n\). The same reasoning uses exactly the retained digits of the clipped streams. This proves the proposed lemma and, by necessity, excludes unsafe central contact on the entire cone.

There is also a uniform potential on the whole cone for the clipped or signed marked graph. Even allow each edge of a hypothetical cycle to choose its own tuple in the cone. At the selected start its positive mark is at least 1. After \(k\) forced equalities its high letter \(h\) is at least \(k+1\). Formula (O3) at the \textbf{current edge\textquotesingle s} tuple gives a digit at least \(B_{k+1}\ge B_h\). Enabledness forces equality throughout and advancement, or fails at the terminal letter. Thus the finite union of enabled marked edges over this cone is acyclic. The longest-path rank on that union works simultaneously at every tuple.

\section{Complete sources and periodic references}\label{sec:sources}

\subsection{Fixed original objects}

Let \(n\ge2\), \(b_1\ge\cdots\ge b_n=1\), and let \(M\) be the integer companion substitution matrix. It is unimodular. Let \(\beta>1\) be its Perron eigenvalue, let \(\ell M=\beta\ell\) with \(\ell e_1=1\), let \(\pi\) be projection along the Perron line onto the stable space, and write \(H=M|_{\ker\ell}\), \(v=\pi e_1\), and \(a=b_1\).

Use the half-open slab \(\Gamma=\{z\in\mathbb Z^n:0\le\ell z<1\}\). Original central digit addresses satisfy

\[
 z_0=0,\qquad Mz_{i+1}=z_i+d_i e_1,\qquad z_i\in\Gamma,
 \qquad x=\sum_{i\ge0}H^i d_i v.
\]

The original occurrence rule is: from high letter \(h\), digits \(0\le d<b_h\) lead to low letter \(1\), while \(d=b_h\) leads to \(h+1\) only if \(h<n\). The equivalence of these original occurrence addresses with the closure of \emph{all} finite fixed-word prefix projections is the interval partition in Section~\ref{sec:occ}; no topology model is required for that equivalence.

Choose any norm on the stable space and set

\[
 R=a\sum_{k\ge0}\|H^k v\|<\infty,
 \qquad
 Q=\{q\in\mathbb Z^n:|\ell q|\le1,\ \|\pi q\|\le2R\}.
\]

Since \(q\mapsto(\pi q,\ell q)\) is an invertible real linear map, \(Q\) is finite. One may replace \(R\) with any certified rational upper bound and replace the strict slab-height bound by the displayed closed bound. No assertion that every member of \(Q\) occurs is needed.

\subsection{Uniform finite-source theorem}

\textbf{Finite-source bound.} Every physical point represented by original central addresses has at most \(|Q|\) distinct infinite digit addresses. This is a statement about complete digit sources, not merely a selected finite list of neighbors.

\textbf{Proof.} Fix one address \(r\) of \(x\). For any other address \(d\), write \(q_i=z_i(d)-z_i(r)\). Dividing the two address series at depth \(i\), stable telescoping gives

\[
 \pi q_i
 =\sum_{k\ge0}H^k(r_{i+k}-d_{i+k})v.
\]

Consequently \(\|\pi q_i\|\le2R\). Both labels lie in the same half-open slab, so \(|\ell q_i|<1\); hence \(q_i\in Q\), uniformly in \(i\), \(x\), and the competing address.

A central depth-\(i\) endpoint label determines its entire preceding digit head. Indeed its parent and last digit are uniquely

\[
 \mathcal Gz=Mz-\lfloor\beta\ell z\rfloor e_1,
 \qquad d=\lfloor\beta\ell z\rfloor.
\]

Thus different length-\(i\) digit heads have different labels, and there are at most \(|Q|\) such heads above \(x\). If there were \(|Q|+1\) distinct infinite digit addresses, a sufficiently large single depth would distinguish all of their heads. This contradicts the preceding bound. \(\square\)

This proof establishes the needed uniform finiteness directly. It does not infer finiteness from a numerical search, a finite graph drawn at one depth, or a preassigned period.

\subsection{Eventual stabilization of the complete source graph}

The depth-\(i\) central label set is precisely the set of original address heads ending at that depth. Parent maps are onto: every label in that set has an infinite continuation representing the same \(x\). Their cardinalities are therefore nondecreasing and bounded by the finite-source bound. They are eventually constant, after which parent maps identify all vertices bijectively with the complete finite address fibre.

Safety is preserved on taking parents, with a safe pair allowed to merge. Here is a direct reason. Write a label in homogeneous cumulative coordinates and express its parent coordinate as the floor of a convex combination with strictly positive coefficients. For two windows whose coordinate differences lie in an integer interval \([c,c+1]\), monotonicity and integer-translation equivariance of the floor map put the two new parent coordinates in the same difference interval. Thus width at most one is preserved. The excluded difference \(\pm e_1\) cannot occur between two slab labels because \(\ell e_1=1\).

After vertex stabilization, the safe edge sets are decreasing under the fixed vertex identifications. There are only finitely many possible edges, so they too stabilize. This gives the complete stable graph used in the separation argument, without replacing its vertex set by a guessed list.

\subsection{An explicit deterministic presentation of original digit legality}

Let \(A_0=\{1,\ldots,n\}\). Reading a digit \(d_i\) in the low-to-high direction, update the nonempty set of possible high letters by

\[
 A_{i+1}=\{h:\text{there is }l\in A_i\text{ such that the original occurrence }h\xrightarrow{d_i}l\text{ exists}\}.
\]

Reject if this set is empty. This is the standard subset construction for the reversed original occurrence automaton, with at most \(2^n-1\) nonempty states. It records exactly the finite original decorated heads. Infinite nonempty updates admit a coherent infinite decoration by finite branching. The interval-partition argument then gives the original central slab address from height zero. Conversely every original address supplies nonempty updates. Different decorations of one digit sequence are not counted as different digit sources.

\subsection{Periodic reference implies all-source eventual periodicity}

\textbf{Finite periodic presentation.} Suppose an original central reference address is eventually periodic, with period \(p\) after some finite head. Then every competing original central digit address of its physical point is eventually periodic. After entering the reference\textquotesingle s periodic regime, a deterministic presentation has at most

\[
 V=p\,|Q|\,(2^n-1)
\]

states, and each competing path has preperiod plus eventual period at most \(V\), measured from that entry state. This is a derived bound; it is not a cutoff imposed on unknown sources.

\textbf{Proof.} Synchronize the reference phase, the relative carry \(q_i\in Q\), and the subset state \(A_i\) just defined. A competing digit \(d_i\) determines the next carry uniquely by

\[
 q_{i+1}=M^{-1}\bigl(q_i+(d_i-r_i)e_1\bigr),
\]

and determines the next subset state uniquely. Keep exactly the legal transitions for which \(q_{i+1}\in Q\). The sign here follows the convention \(q_i=z_i(d)-z_i(r)\).

Every genuine competitor follows this finite graph. Conversely every infinite graph path following a fixed genuine finite prefix produces an original legal infinite digit address; bounded carries imply equality of physical points by stable telescoping. Distinct digit paths are distinct sources, because the state update is deterministic given the digit. Therefore the finite-source bound makes the graph\textquotesingle s infinite digit language from each such state finite.

Follow any one infinite path. Among its first \(V+1\) states there is a repetition. Write its digit tail as \(u c t\), where \(c\) labels the nonempty loop between the first repeated state. For each \(k\ge0\), the word \(u c^k t\) is another accepted infinite word. If two of these words coincide, cancellation of the common finite prefix shows \(t=c^j t\) for some \(j>0\); hence \(t=c^\infty\). Otherwise they are infinitely many distinct sources, contradicting the finite-source bound. Thus the original path repeats that loop forever. Taking the first repeated state gives the stated bound. \(\square\)

Because the complete fibre is finite, all its sources have a common late starting point and a common period (take a maximum of the finite preperiods and a least common multiple of the periods). Relative carries can be included in the deterministic state, so they are periodic there as well. The cumulative histories have no drift: their integer window extrema are nested and their widths uniformly bounded; hence their cumulative values are globally bounded once an additive constant is chosen. A nonzero drift would contradict that boundedness.

\section{Geometric recognition from the actual incidences}\label{sec:geom}

Steps G1--G10 below are the local geometric steps of this section; Step G11 is the finite verification in Appendix~\ref{app:mixed}. Equations with prefix G are local to this geometric argument.

\subsection*{G1. Result and scope}\label{result-and-scope}

Let \(n\ge2\), \(a_1\ge\cdots\ge a_{n-1}\ge1\) be integers, \(b=(a_1,\ldots,a_{n-1},1)\), and \(d=n-1\). Use the substitution \(\sigma(i)=1^{a_i}(i+1)\) for \(i<n\), \(\sigma(n)=1\). Take \textbf{all} prefixes of the fixed word starting with 1, including the empty prefix, project their populations along the Perron line, and close in the real contracting space \(E^s\). Denote this compactum by \(K\).

\textbf{Theorem A.} Suppose every pair of distinct tiles meeting at a point of the actual same-level tiling has a safe difference. Then \[
                     (E^s,K)\ \cong\ (\mathbb R^d,\overline B^d).
\] The same conclusion holds for every ambient tile at every level. Every intersection with \(k\) incident labels is a marked closed \((n-k)\)-ball. The mark is the union of the intersections obtained by adjoining another label. The open stratum has exactly the specified labels. These statements use simplices of distinct labels with nonempty intersection. They include all ordered block sizes and all slab heights. For a closed subset of the ancestral mark, deleting it from any same-dimensional descendant leaves a contractible space. The boundary of each whole tile has cofinal ambient neighborhoods with contractible portions on each specified open side.

Safety means that the nonzero entries of the difference alternate in sign and have modulus one. Equivalently its cumulative sums, including zero, have width at most one. For slab labels this is also equivalent to the same test on the tail coordinates alone. If the tail has a nonconstant binary cumulative window, the slab inequality forces the missing previous cumulative coordinate to lie between its two extrema, by the weighted-average formula in Step G2. A constant tail forces equal labels. The vectors \(\pm e_1\) cannot occur. All estimates below are uniform over labels for \textbf{one} tuple. The dimension and the coefficients can vary between applications. If one includes the unary convention \(\sigma(1)=1\) with the constant infinite fixed word, projection onto the zero-dimensional stable space gives a point directly.

\textbf{Theorem B.} Without the safety assumption, the safe-edge graph of the full ambient incidence at any point and level is connected. If its induced graph on the fine labels belonging to the central ancestor is disconnected at some point and depth, that point is not a manifold-with-boundary point of \(K\). Existence of this obstruction for a fixed tuple is decidable by the finite carry and occurrence construction in Step G10. Whenever it occurs, some ultimately periodic central address witnesses it. The arithmetic implication from an unsafe contact to the existence of such a central point is established separately; no pointwise implication from a single unsafe pair is used.

The proof uses the pure-polygon argument and the finite mixed-word calculation given below. The larger ground enters through an exact Boolean embedding with a block of unused transmitted atoms. The remaining arguments concern the physical tiling in its own dimension.

\subsection*{G2. The original geometric object}\label{the-original-geometric-object}

The companion matrix \(M\) has top row \(b\), subdiagonal ones, and determinant \((-1)^{n-1}\). Let \(\sum b_i\beta^{-i}=1\), \(t_j=\sum_{h>j} b_h\beta^{j-h}\), \(0\le j\le n\), and \(\omega_j=t_j-t_{j+1}\), \(0\le j<n\). The unique positive solution has \(a_1<\beta<a_1+1\). The differences are positive since \[
 \omega_j=\sum_{h=1}^{n-j-1}(b_{j+h}-b_{j+h+1})\beta^{-h}+\beta^{-(n-j)}.
\] Their sum is 1. The characteristic polynomial divided by \(X-\beta\) is \(Q=X^{n-1}+t_1X^{n-2}+\cdots+t_{n-1}\). At a root of \(Q\), multiplication by \(X-1\) gives \(X^n=\sum_{j=0}^{n-1}\omega_j X^{n-1-j}\). The triangle inequality excludes modulus greater than one. Equality at modulus one forces \(X=1\), where \(Q(1)>0\). A nonconstant monic integral factor missing \(\beta\) would have nonzero integral constant term of modulus less than one. Thus \(\beta\) is a degree \(n\) Pisot unit. Put \(\ell=(1,t_1,\ldots,t_d)\), \(E^s=\ker\ell\), \(H=M|_{E^s}\), \(\pi M=H\pi\), and \(v=\pi e_1\). The powers of \(H\) are summable in operator norm.

The labels are \(\Gamma=\{w\in\mathbb Z^n:0\le\ell w<1\}\). Their parent is \(G(w)=Mw-\lfloor\beta\ell w\rfloor e_1\). Over \(u=(w_2,\ldots,w_n)\) one has \(w_1=-\lfloor\tau u\rfloor\), \(\tau=(t_1,\ldots,t_d)\). Writing \(u_i=R_i-R_{i-1}\), the homogeneous parent, modulo common integral translation, is \[
 (R_0,\ldots,R_d)\longmapsto
       (\lfloor\textstyle\sum\omega_i R_i\rfloor,R_0,\ldots,R_{d-1}).
\] While nonconstant, it inserts a value between the minimum and the maximum minus one. In \(n\) steps the old maximum disappears or the window has become constant. Every finite set of labels therefore has a simultaneous zero ancestor. Multiplication by the corresponding power of \(H\) realizes any ambient contact as a contact between descendants of \(K\) with the same label differences. Thus an all-depth safety hypothesis stated just for the original central cylinders is equivalent to the ambient one. For a difference of two slab labels the height difference is \(\sum\omega_i R_i-R_{-1}\) in consecutive-difference coordinates and has absolute value \(<1\). This proves the tail formulation of safety in Step G1.

The inverse digits from \(w\), of height \(r\), are exactly the integers \(0\le j<\beta-r\), with child \(M^{-1}(w+j e_1)\) and height \((r+j)/\beta\). In the word \(\sigma(h)\) the occurrences of 1 have \(0\le j<b_h\), and for \(h<n\) the final \(h+1\) has \(j=b_h\). The intervals \(I_h=[0,t_{h-1})\) are partitioned in order by \((j+I_{\rm low})/\beta\) for these occurrences. For an allowed finite inverse path, start at its highest height in \(I_1\) and read the partition backwards. Conversely a decorated occurrence path starting at a permitted low height stays in its intervals. Finite branching supplies compatible infinite decorations. Zero belongs to every \(I_h\). In particular a finite inverse path from zero gives the projected prefix before an actual position of \(\sigma^m(1)\). Every prefix occurs before such a position for sufficiently large \(m\) and can be prolonged at the high end by zero digits. Consequently \[
 T_w=\pi w+\left\{\sum_{j\ge0}H^j d_jv:\text{inverse path from }w\right\},
 \qquad T_0=K,\qquad T_w=\bigcup_{Gu=w} HT_u.
\] The unscaled shapes relative to their centers have a common compact bound. We write \(T_w^m=H^m T_w\). Their mesh tends to zero, including for all descendants of any fixed level.

For the tiling input, the \(t_i\) are monic integer polynomials in \(\beta\) of successive degrees and give an integral basis of \(\mathbb Z[\beta]=\mathbb Z[\beta^{-1}]\) as a lattice. Taking the contracting embeddings gives an invertible real change of coordinates on \(E^s\) by the Vandermonde determinant. The finite centers \(H^m\pi G^{-m}(w)\) converge in Hausdorff distance to \(T_w\) by the common tail estimate. In these coordinates they are precisely the inverse images used in equation (2.2) of Minervino--Steiner, and there are no non-Archimedean factors for a unit. Termination above implies their condition (W), since the only purely periodic ring height is zero. Their Theorems 1(i),(ii) and 4(i),(iv) give a covering by nonempty regular closed tiles with disjoint interiors and null boundaries. Local finiteness follows from the common shape bound, slab bound and invertibility of \((\pi,\ell)\). To see that distinct labels give distinct tiles, observe that increasing the initial height can only restrict the digit language, while \(\pi(w-u)\ne0\) for distinct labels. Equality would force a nonempty compact set to contain its nonzero translate. \href{https://arxiv.org/pdf/1310.1277}{Minervino--Steiner, §§2.3, 2.6, 2.9 and Theorems 1, 4}

For the binary start there is also an unconditional check. Normalize \(v=1\) on the stable line and set \(h=\beta^{-1}\), so \(H=-h\), \(\beta=a_1+h\). The two low-letter subtiles are \(S_1=[-1,\beta-1]\) and \(S_2=[\beta-1,\beta]\). Indeed their actual occurrence equations are \(S_1=(-hS_2)\cup\bigcup_{j=0}^{a_1-1}(j-hS_1)\) and \(S_2=a_1-hS_1\). The first interval on the right is \([-1,-1+h]\) and its successors are the consecutive \([j-1+h,j+h]\). The interval pair satisfies both equations, and contraction gives uniqueness. In these coordinates the whole \(K=[-1,\beta]\). At general height \(r\) the relative shape is the union of the \(S_i\) for which \(r\in I_i\), since the descending occurrence partition and finite branching characterize the allowed decorations at that initial height. Thus every tile's left endpoint is its center minus one. In the contracting conjugate coordinate the centers are \(-\lfloor hu\rfloor-\beta u\), strictly ordered by the integer tail \(u\). Only consecutive intervals meet. This verifies safety directly in order two.

\subsection*{G3. The full nerve, the resolution, and arbitrary closed boundary deletions}\label{the-full-nerve-the-resolution-and-arbitrary-closed-boundary-deletions}

Use the Kuhn triangulation \(P\) in cumulative coordinates \(\mathbb R^n/\mathbb R{\bf1}\) with its integer lattice. At a vertex, a nonzero neighboring displacement is the indicator of a nonempty proper subset modulo constants. Incident simplices are strict chains of such subsets. This follows by ordering fractional parts in a chart with one coordinate pinned to zero and taking successive gaps. Two different masks at a base have safe difference exactly when nested. The safety assumption thus puts each full physical incidence \(I_m(z)=\{w:z\in T_w^m\}\) in a simplex.

The homogeneous parent is order preserving and commutes with addition of \({\bf1}\), so is simplicial. Its affine realization in tail coordinates is \((F(u),u_1,\ldots,u_{d-1})\). At vertices \(F=-\lfloor\tau u\rfloor\). On every full simplex there is a primitive edge parallel to the last tail axis, possibly the cyclic closing edge. On it \(F\) changes by zero or minus one in the increasing direction. The vertex bound \(0\le F+\tau u\le1\) persists everywhere. Since \(t_d>0\), every point fiber is a compact vertical interval or point, and the map is proper and onto. A preimage of a simplex barycenter has a minimal carrier mapping onto that simplex. Taking one vertex per image color gives a bijective lift. Iterate such lifts indefinitely. The tiles for each chosen color are nested, their diameters tend to zero, and their centers at level \(m\) differ by \(O(\|H^m\|)\), since vertices in a simplex have bounded label differences. Their limits are the same actual point. This gives the other nerve inclusion, even without safety. Closed finite child covers give the stronger, pointwise equality \[
                            G I_{m+1}(z)=I_m(z).                         \tag{G1}
\]

For a simplex \(s\) of \(k\) labels, write \(p=n-k\), \(C_s=\bigcap_{w\in s}T_w\), \(B_s=\bigcup_{t\supsetneq s} C_t\), and \(U_s=C_s\setminus B_s\), with the level understood. Write \(D(s)\) for its closed barycentric dual. For a simplicial map \(h\), \(bh\) sends face barycenters to image-face barycenters, linearly on flags. It is functorial. At depth \(j\) put \(A_j=(b(G^j))^{-1}D(s)\). It is the union of the duals of all bijective lifts. Its boundary is the inverse image of \(\partial D(s)\). Indeed Cohen's inverse dual of an \(i\)-simplex for a simplicial map from a PL \(d\)-manifold is a PL \((d-i)\)-manifold, with boundary the inverse duals of strict cofaces together with the source-boundary term. Here the ambient source has empty boundary, and properness gives finite blocks. \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/mcohen.pdf\#page=11}{Cohen, Propositions 5.5--5.6, pp.~227--228}

Moving the barycenter of each source face to the point with weight \(1/(m_i h_0)\) per vertex of image color \(i\), where \(m_i\) is its multiplicity and \(h_0\) the number of colors, defines a face-preserving PL homeomorphism by coning along flags. Composing it with the affine map gives the barycentric map. Thus one-step bonding maps on \(A_j\) and their boundary restrictions have PL point or arc fibers. Their boundaries are saturated. Triangulate with arbitrarily fine target mesh. To make the map simplicial, intersect source simplices with inverse images of the new target simplices and use a common pulling triangulation. If a vertex of an intersection projected away from the new vertices, one could move its image slightly both ways in its minimal new face and adjust its positive barycentric coordinates proportionally in each color group. This contradicts extremality. For this triangulation Cohen's collapse of the inverse dual to its barycenter fiber gives a collapsible PL manifold for every nonempty inverse dual, also on the boundary. Such a manifold is a PL ball. The inverse duals and their boundary terms have exactly the dual incidences by the full inverse-image description. Extend boundary identifications by coning in increasing dimension to obtain a pair homeomorphism taking each inverse block onto its target block. The affine and barycentric versions have images in the same small target simplex, and dual blocks have size at most twice the target mesh. This gives arbitrary pair approximation of the bonding map. Its image is the entire target because the ambient map is onto and the blocks are full inverse images. Start with the PL ball \(D(s)\). This use of collapsibility has an independently established PL manifold as domain. \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/mcohen.pdf\#page=11}{Cohen, §5} · \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/rsplx.pdf\#page=49}{Rourke--Sanderson, Corollaries 3.27--3.29}

Here the marked version of the inverse-limit approximation argument follows directly. Write \(g_j:A_{j+1}\to A_j\) for the bonding maps, \(q_j\) for the limit projections, and \(h_j\) for pair homeomorphisms approximating \(g_j\). Put \(H_0=\operatorname{id}\), \(H_j=h_0\cdots h_{j-1}\), and \(F_j=H_jq_j\). Inductively choose \(\delta_j>0\) such that, if two points in \(A_j\) have \(H_j\)-images at distance less than \(\delta_j\), their first \(j+1\) backward coordinates under the actual bonding maps are at distance less than \(1/(j+1)\) in their respective metrics. This is possible by uniform continuity of those finitely many compositions on compact spaces. Choose \(h_j\) so close to \(g_j\) that \[
 \lVert F_{j+1}-F_j\rVert_\infty<\epsilon_j,
 \qquad \epsilon_j\le2^{-j-3}\min(1,\delta_0,\ldots,\delta_j).
\] One may impose any smaller common bound on the sum of the \(\epsilon_j\). The maps \(F_j\) converge uniformly to a map \(F\) onto \(A_0\): each \(F_j\) is onto and the domain is compact. If \(F(x)=F(y)\), then the distance of their \(F_j\)-images is less than \(\delta_j\) for each \(j\), which forces all inverse-limit coordinates of \(x,y\) to agree by the choice of \(\delta_j\). Thus \(F\) is a homeomorphism. Each \(F_j\) maps the limit of the marked subspaces onto the mark in \(A_0\). Compactness and closedness show that \(F\) does also. Starting at any finite level proves the corresponding pair-preserving approximation assertion for that projection. This marked form of Brown's argument gives \((E,L)=\varprojlim(A_j,\partial A_j)\cong(B^p,S^{p-1})\). Each finite projection is likewise approximable preserving the mark. Send \(e\in E\) to the unique point of the nested physical intersections determined by the minimal original simplex carriers of its projections. The carriers map onto their predecessors. Upper stars of a carrier give continuity by the physical mesh estimate. Call the map \(q:E\to C_s\). \href{https://doi.org/10.1090/s0002-9939-1960-0115157-4}{Brown, inverse-limit approximation theorem}.

By (G1), \(|I_j(z)|\) increases weakly and is bounded by \(n\). Beyond some \(N(z)\) all its maps are bijections. Projection to level \(N\) identifies the fiber over \(z\) with \(A_N\cap |I_N(z)|\), since each point there extends by simplex isomorphisms. Write \(m_i\) for the multiplicities above the coarse colors \(I_0(z)\). In the reweighted affine coordinates for \(G^N\), all group sums for \(i\in s\) must equal the common maximum. Divide by this positive maximum. The fiber becomes \[
 \prod_{i\in s}\Delta^{m_i-1}\ \times
 \prod_{i\in I_0(z)\setminus s}\{u_i\ge0:\textstyle\sum u_i\le1\}.       \tag{G2}
\] The inverse divides by the sum of all coordinates. This proves surjectivity. The mark in a fiber with outside colors is the part with at least one outside sum equal to 1. In the outside product this cap projects radially to the simplex of total outside sum 1, divided into regions according to the maximizing groups. The inverse divides by the maximum group sum. This identifies face subdivisions and gives a PL ball cap, with its cone the entire outside product. Multiplication by the inside factors gives a ball with a standard boundary ball of codimension one. With no outside color the fiber misses \(L\). Both fibers are compact and cell-like whenever present.

The boundary restriction \(f:L\to B_s\) is \textbf{cellular} in its source. For a fiber \(Q_0\subset O\subset L\), \(O\) open, the nested compact inverse images of the projections of \(Q_0\) have intersection \(Q_0\). At a large stabilized level the projected fiber therefore misses the projection of \(L\setminus O\). It is a collapsible subpolyhedron by the cap description. Take a small PL regular neighborhood, a ball, disjoint from that latter compact set. Sufficiently close pair-homeomorphic approximation to the projection pulls the ball back inside \(O\) with \(Q_0\) in its interior. The compact targets lie in a Euclidean space. Lacher's Corollary 3.3 gives ENRs for these finite-dimensional metrizable images of proper cell-like maps from ENRs. His Theorem 1.2 gives homotopy equivalences on every open restriction. Thus \(C_s\) is contractible, \(B_s\simeq S^{p-1}\) for \(p>0\), and \(U_s\ne\varnothing\). For \(p=0\), \(C_s\) is a point. \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/lacher3.pdf}{Lacher, \emph{Cell-like mappings I}, Theorem 1.2 and Corollary 3.3}

For any nonempty compact \(A\subset B_s\), both \(P_A=q^{-1}A\) and \(P_A\cap L\) map onto \(A\) with acyclic compact fibers. Vietoris--Begle and naturality give a Čech cohomology isomorphism for their inclusion, including degree zero. Double \(E\) to \(S^p\), writing \(D'\) for the other ball. Mayer--Vietoris makes \(P_A\cup D'\) reduced Čech-acyclic. Alexander duality makes its nonempty complement \(\operatorname{int}E\setminus P_A\) reduced singular-acyclic. Pushing radially into the ball by displacement less than \(\operatorname{dist}(u,P_A)/2\), with the displacement also bounded by half the radius of the unit ball, gives the same homotopy type for \(E\setminus P_A\). Lacher on the open restriction gives \(C_s\setminus A\) nonempty, path connected and acyclic. Empty \(A\) uses \(E\) directly.

For \(z\in C_s\), remove all depth-\(m\) same-dimensional leaves missing \(z\). The relative open star has diameter at most twice the mesh. Its retained leaves are indexed by the product of the representative choices in \(I_m(z)\), one for each color of \(s\). Within each leaf the restriction to the star and \(U_s\) removes only a compact part of its mark, so is nonempty and path connected by the preceding paragraph. Changing one representative gives a union simplex with one repeated color. Its exact open stratum has a point, where precisely these two choices of leaf occur and the coarse colors are \(s\). The product of choices is connected by such changes. Thus the star meets \(U_s\) in a nonempty path-connected set. In particular \(U_s\) is dense. Small stars disjoint from \(A\) subdivide the parameter of a loop in \(C_s\setminus A\). Choose its new subdivision points in \(U_s\) in the successive overlaps, and join inside each star. The approximations can be arbitrarily close, keeping an interior basepoint. An ENR neighborhood retraction applied to straight interpolation near the compact loop gives a homotopy. Hence \[
                    \pi_1(U_s)\twoheadrightarrow\pi_1(C_s\setminus A).
                                                                            \tag{G3}
\] If \(\pi_1(U_s)=1\), Hurewicz and Whitehead on the CW homotopy type of the ENR give contractibility for \textbf{every} such deletion. The missing fundamental-group input is supplied next.

\subsection*{G4. Actual child rows of an ordered-partition face}\label{actual-child-rows-of-an-ordered-partition-face}

Fix a dimension \(p\ge3\) for which \textbf{all lower-dimensional actual faces at all levels} already have compatible marked ball charts. This is the induction hypothesis in Steps G4--G7. A cyclically based \(k\)-label simplex has ordered nonempty increments \(D_1,\ldots,D_k\) partitioning \(n\) names, with \(\sum(|D_i|-1)=p\). When \(k=1\), keep the two ends of the full Boolean interval distinct upstairs. An inserted vertex is a nonempty proper initial subset in one block. Several such insertions are possible precisely when they nest in each block. Thus the link is the join of the subdivided simplex boundaries of the blocks. To identify its dual complex with the physical \(B_s\cong S^{p-1}\), glue the lower-dimensional charts by their actual incidences, extending preassigned boundary maps by coning. A singleton block has no extra direction.

For any bijective descendant, the iterated parent maps its cyclic block interval monotonically from its lower to its upper ancestral endpoint. For the full original deletion \(B_s\), (G1) says that its footprint is exactly the union of those \textbf{closed} descendant facets for which the extra vertex has an ancestor outside \(s\). More precisely, a point has a specified extra ancestral color \(i\) if and only if its full fine incidence contains a vertex mapping to \(i\). This applies to any selected union of closed ancestral color footprints. Thus the allowed raw directions in each block \(D\) are the nonempty members of a lower ideal \(K_+\), and the complements of the nonempty members of a lower ideal \(K_-\) at the upper end. Both contain the empty set, and no member of \(K_+\) has complement in \(K_-\). These statements use the homogeneous lifts of the endpoints. The signed complex has simplices \((P,N)\) with \(P\in K_+\), \(N\in K_-\), \(P\cap N=\varnothing\). Its separate barycentric subdivisions on the two signs give the order complex of the allowed raw masks. The reverse cross-comparison, an upper-end direction below a lower-end one, is excluded by endpoint order. Distinct blocks take joins. In the dual chart of the physical marked boundary, take a flag outside the deleted closed blocks, erase weights of simplices containing any forbidden direction, then normalize. The smallest positive-weight simplex was entirely allowed, so the operation is defined and preserves the surviving dual pieces. Equivalently allowed partial facets intersect along a lower ball with a compact part of its boundary deleted, which contracts in a round chart. A raw edge is represented by an actual path through the exact interior of the common ridge, with endpoints at facet anchors. Choosing another such crossing or paths to the anchors gives the same path class after the endpoint adjustments. A signed same-sign edge expands through its two-name support or its complement. Cross-sign edges in one slot are comparable already.

\textbf{The row is in the primal realization.} Over the barycenter of a coarse simplex, each vertex group in a fine carrier shares a prescribed positive total. The fiber dimension in its relative interior is the sum of the group sizes minus their number. By Step G3 it is at most one. Its vertices pick one representative per color and its edges double exactly one. Ordered along the compact vertical fiber these are all the bijective children \(W_0,\ldots,W_h\). At a step one representative gains the positive last tail unit \(M^{-1}e_1=e_n\). If two distinct child label sets have a common physical point, their union is a simplex by safety. It lies over the coarse simplex with at most one doubled color, hence its two bijective choices are consecutive. Conversely every consecutive union is a realized simplex. This proves that adjacent children meet in the entire indicated \((p-1)\)-face \(J_i\), all other pairs are disjoint, and different seams are disjoint. At the exact interior of \(J_i\) the repeated color has the same parent. The row covers by (G1). For a longer coarse chain, forgetting extra representatives takes each step to a stationary step or a positive adjacent step of the shorter row, by the same union-simplex argument. Each exchange increases the sum of the \(k\) representative digits by one, giving the tuple-dependent bound \(h\le k a_1\). The argument imposes no fixed row-length cutoff.

In the formulas below \(x\) denotes the forgotten fine bit and \(y\) the inserted coarse bit. The other bits \(T\) transmit after rotation. At a fixed coarse base with height \(r\), write \(j\) for its representative digit. To derive the actual parent rule, take fine bits \(e_0,\ldots,e_d\) in cyclic increments, whose tail displacement is \((e_0-e_d,e_1-e_0,\ldots,e_{d-1}-e_{d-2})\). Rotate to \((e_d,e_0,\ldots,e_{d-1})\). The tail height displacement is the rotated \(\omega\)-sum minus \(e_d\). The forgotten bit at the last rotated position has weight \(1/\beta\). Subtracting the two first-coordinate floors, with fine base height \((r+j)/\beta\), gives \[
 P_j(S)=(S\cap T)\ \cup\
 \{y:r+j\ge v(T\setminus S)+{\bf1}_{x\notin S}\},\qquad
 v_i=\beta\omega_i\quad(i\in T),\quad v(T)=\beta-1.                  \tag{G4}
\] Here \(v(A)\) is the sum of the indicated weights. The endpoints are fixed and equality belongs to the high value. This description includes repeated row types and runs of arbitrary length.

\textbf{A common real parameter for ridges.} A complete flag corresponds to a permutation. A bijective lift must put \(x\) in the \(y\)-position, since every one of its steps changes exactly one old bit. If \(z\) is the transmitted weight after \(y\) in that permutation, the two prefix tests at \(y\) in (G4) give \(z\le j+r<z+1\). All others follow by monotonicity. The unique digit is \(\lceil z-r\rceil\), in the actual slab. At a coarse prefix \(S\) chosen as cyclic base, the suffix sum changes to \(z+c_S\), with \[
 c_S=v(S\cap T)\quad(y\notin S),\qquad c_S=-v(T\setminus S)\quad(y\in S).
\] Indeed rotating a prefix before \(y\) appends its transmitted entries to the suffix, and rotating past \(y\) removes the transmitted entries after the cut. The representative at that base is \(\lceil z+c_S-r_S\rceil\) for \textbf{its own} height \(r_S\). Thus all digits of a root row position determined by a full flag are nondecreasing in the very same \(z\). Equal \(z\)'s determine the same position. Distinct row positions have coordinatewise ordered digit tuples, increasing in at least one coordinate.

Let \(D_b\) contain \(y\), with \(T_b=D_b\setminus\{y\}\). Contributions of blocks after \(D_b\) have a fixed sum \(c\). For a raw edge (two compatible inserted directions) constrain the permutation by these prefixes. In \(D_b\) let \(U\) be the largest specified prefix omitting \(y\), default empty, and \(V\) the smallest containing \(y\), default full. The extreme attainable parameters are \[
                      [\,c+v(T_b\setminus V),\ c+v(T_b\setminus U)\,].   \tag{G5}
\] Order the successive differences of the prescribed prefixes. Put \(y\) first or last in its group to realize the two endpoints. Other slots are independent. There can be gaps between subset sums. On the ordered set of all full-flag parameters of the root, extend the row-position function across each gap by its left value. For a given ridge both its endpoint positions occur in its longer chain's lift row. Forgetting its two extra colors is monotone with unit steps or stationary steps. Thus \textbf{every position chosen by this extension on (G5)} has a true bijective lift of that ridge. An exact open point of the lift has all distinct old colors and misses all root seams. This proves the realization needed for continuous height choices, without a density assumption on subset sums.

Choose one height on each expanded raw edge, nondecreasing along both cyclic arcs from a valley to a peak. In Step G5 we establish the choice for each circuit we will use. For a cross-slot square, a constraint in the jumping block repeats on the two edges at its vertex. Choose \(h,h,k,k\) around the square, or one constant when that block is absent. A signed edge going between slots uses their two raw directions directly. Take actual fine ridge points at the chosen row positions by (G5). Within their common old facet use its own row, walking in order between the specified entries. Join in the interiors of its fine facet balls, passing through the exact interiors of the intervening fine ridges. These points have the old colors of that facet, except for the prescribed crossings. Forgetting down to the root row preserves direction and never skips a child. The resulting single physical representative crosses \textbf{each} root seam at most twice, once each way. Its only seam hits are the required exchanges. It represents the original oriented boundary word by the anchor-and-ridge description. The same construction works for a singleton row.

\subsection*{G5. Dimension-independent transfer for a single moving block}\label{dimension-independent-transfer-for-a-single-moving-block}

Fix one child \(W\) of a row in \(V\). For each adjacent seam \(J\) fix a chart \(h:J\to\overline B^{p-1}\). Tietze-extend its coordinates and clip radially to obtain \(u\). Use \[
          p_J(z)=h^{-1}\big(u(z)/(1+\operatorname{dist}(z,J))\big).
                                                                            \tag{G6}
\] It fixes \(J\) and sends all other points into its exact interior. Paste the identity on \(W\) with (G6) on each entire exterior part of the row. These closed pieces meet only on their prescribed seams. This gives an actual \(R_W:V\to W\), taking marked frontier to marked frontier by (G1) (a frontier point in \(W\) must have a further fine representative). An exact seam interior maps only to the root colors, so is disjoint from the full ancestral deletion \(B\). Consequently \textbf{the same map} restricts to \(V\setminus A\to W\setminus A\) for every \(A\subseteq B\cap V\). Fix it before choosing any disk or curve.

First suppose \(x,y\) are in corresponding slots of the child and parent. On that slot the parent transmits everything else and replaces \(x\) by a single monotone bit \(\mu\), with endpoints 0 and 1. All other slots transmit identically. Identify the two bit names for mask notation, let \(D\) be this ground, and let \(Q=D\setminus\{x\}\). A live raw direction uses its canonical lift \(S^*\) (replace \(y\) by \(x\)). For a direction omitting \(y\), this is the least possible lift. If it fails, the old facet is entirely on the earlier side. For a direction containing \(y\), the canonical lift is the greatest and failure puts the old facet entirely on the later side. For the first assertion test at the slot's \textbf{lower} endpoint in (G4). Changing its digit upward cannot restore a missing low bit. For the second, base at its \textbf{upper} endpoint and write the displacement to the inserted vertex as the full cyclic complement of the remaining slot suffix. The greatest candidate fails with bit zero, and cannot work at a smaller upper digit. Every such coarse facet has a full-flag lift somewhere. Pointwise (G1) excludes even an extra lower-dimensional contact with a child on the missing side. Thus the appropriate exterior side and seam exist. In the child the earlier and later seam directions are \(Q,\{x\}\), signed \(-x,+x\). Replacing the upper endpoint by its preceding representative inserts all of its block except \(x\). Replacing the lower by its successor inserts just \(x\).

For a strict raw pair \(S<T\), connect the canonical or folded anchors in their actual facets. Two live lifts are comparable, and two comparable missing directions cannot fold in opposite directions by isotonicity. When just one folds and the anchors are incomparable, the bridge paths are \[
 \begin{array}{c|c}
 S\text{ missing early},\ T\text{ live and containing }y
     &Q,\ T^*\setminus\{x\},\ T^*\\
 S\text{ live and omitting }y,\ T\text{ missing late}
     &S^*,\ S^*\cup\{x\},\ \{x\}.
 \end{array}
\] In the first row \(\mu(S^*)=1\) forces the added lift to map to \(T\). In the second \(\mu(T^*)=0\) forces the added lift to map to \(S\). Otherwise the anchors are comparable or equal. For the physical interpretation choose interior anchors in the live fine facets. At a single fold choose the live lift with \(x\) absent toward the early seam, present toward the late one. It meets the seam at a true fine ridge of the old live facet, the exchange to the adjacent exterior child in that facet's own row. Traverse that row monotonically outside the chosen child until reaching an actual crossing into the missing old facet. Formula (G6) takes this exterior portion into the same contractible partial seam. If the two live lifts differ by \(x\), their common true ridge effects the extra bridge at the start. Two live anchors can use their joint fine ridge, and two folded anchors on the same side can use the seam for the entire image. Any adjustments of an anchor on a seam are made consistently at both incident edges. Each comparison of old paths takes place in a partial facet or its ridge, lower-dimensional balls with deletion only on their boundary. This identifies these specific bridge paths with the \textbf{oriented image under (G6)} of the representative in Step G4. We use the displayed paths themselves in the finite calculation, so no shortest-path choice or unverified carrier replacement is needed.

A circuit in any component of a simplicial complex splits at a repeated vertex or a chord into shorter circuits up to products and basepath conjugacies. Mixed triangles in a slot are filled, by disjointness and their same-sign support. For a chordless mixed circuit of length at least four, each vertex has all opposite-sign neighbors except possibly its namesake, and at most two cyclic neighbors. There are at most three of each sign. Across slots a chordless circuit of length at least four must be a square alternating between two slots because every vertex is joined to every vertex of the other factors. Pure single-slot inputs are polygons of arbitrary length. Write positive names as positive integers and negative names as negative integers. Up to rotation, reversal, relabeling and switching both signs, the complete mixed chordless seeds are \[
 (1,-2,-1,-3),\ (1,-2,-1,2),\ (1,-2,3,-4),\
 (1,-2,-1,2,-3),\ (1,-2,3,-1,2,-3).
\] To see exhaustiveness, place \(P=1,2,3\) positive vertices and \(N=1,2,3\) negative vertices circularly, \(P+N\ge4\). Give positives names \(1,\ldots,P\) in order. Inject the negative names into \(1,\ldots,P+N\). Retain a pair of opposite signed positions as neighbors precisely when cyclically adjacent and differently named, requiring \textbf{equivalence} of these two tests over all opposite positions. Canonicalization gives the five words above. For transfers also use \[
              (1,-2,-3,-4),\ (1,-2,-3,2),\ (1,-2,-3,4),\
              (1,-2,3,-4,2,-3).
\] A surviving word retains its direction at its occurrence. Reversal reverses paths, sign-switch complements all raw masks and replaces \(\mu(S)\) by \(1-\mu(D\setminus S)\). Continuous height intervals reflect about their total before using the actual slab ceilings.

\textbf{Pure polygons.} Expand the positive circuit of distinct names through its successive pair supports. With \(y\) absent all intervals in (G5), after subtracting the constant \(c\), contain zero. With \(y\) present choose \(v(T_b)\) on the two raw edges at its singleton, \(v(T_b)-v_a\) and \(v(T_b)-v_b\) at the respective pair-to-neighbor crossings, and zero elsewhere. Here \(a,b\) are the next and preceding names. These form two rising arcs for every distribution of positive weights, including triangles. For transfer, take the minimal positive ideal generated by the edges (and vertices) and the negative ideal containing just the empty support. When \(\mu(Q)=0\), every raw anchor omitting \(x\) is live. Choose its own name at a singleton and an endpoint at a pair. The short arc through \(y\), when present, can use \(+x\) throughout its \(y\)-containing anchors and late folds. The signed edges from \(+x\) to its two neighbors exist because each positive support \(\{x,a\}\) maps to \(a\) or to \(\{y,a\}\), and likewise at \(b\). Removing repetitions leaves the original oriented polygon, with \(x\) for \(y\). When \(\mu(Q)=1\), \(-x\) is allowed and cones every positive fine face omitting \(x\). Without \(y\) this contracts the whole image. With \(y\), going outwards across the pair to a missing early neighbor \(a\) uses the bridge \(+x,+a,-x\), since the fine singleton now maps to \(\{y,a\}\). A live neighbor uses \(+x,+a\). The identical description holds at \(b\) in reverse. The complementary path between \(a,b\) lies in the cone and can be replaced rel endpoints by \(+a,-x,+b\). The resulting oriented square is \((+x,+a,-x,+b)\). Reflection gives the negative case. The number of names on the complementary arc never enters this proof.

\textbf{Mixed compression.} Keep the used names and the distinguished bit. Replace the remaining transmitted names, if any, by one dummy of their \textbf{summed} weight. Substitution of their whole block for the dummy is a Boolean embedding \(\iota\) preserving intersection, union, complements and endpoints. All old raw masks, their two lifts, poles and bridges belong to its image. The actual bit restricts to \(\mu\iota\), and \(P_\mu\iota=\iota P_{\mu\iota}\), identifying old and new names in their respective cubes. Formula (G5), the outside constant \(c\), and the actual row positions are preserved for these masks. Use the minimal two ideals generated by the signed vertices and same-sign edge supports. No support in either ideal uses an unused atom. Neither can a guaranteed fine positive or negative support use it, since it transmits also under the complemented image. Every used signed edge, triangle and rel-endpoint homotopy in the small cube therefore lifts with its names and orientation. No small substitution or matching algebraic weights are required. The coarse six-positions bound would allow eight atoms. All nine actual word types use at most \textbf{four names}, hence \textbf{six atoms} suffice including a moving bit and a nonempty dummy. The case of no dummy is checked in its native size.

For clarity, the finite lemma uses all monotone assignments to the primary raw masks, with endpoints fixed. A 0 forces its lower ideal and a 1 its upper filter. A conflict is exactly a 1 below a 0, and taking the upper closure of the ones gives an extension otherwise. Build the physical bridge paths above. At a positive signed support test \textbf{all} images against the positive ideal, and at a negative support test all complemented images of its complement against the negative ideal. Choose a contained positive atom or a missing negative atom for every distinct raw anchor. Such an edge path and the raw path are homotopic inside the same signed simplices under separate barycentric subdivision. Reduce by repetitions, backtracks and shortcuts through \textbf{filled} signed triangles, including at the cyclic seam. For every compatible table the finite search found and replayed a reduction to zero or one simple circuit in the stated library (including pure cycles). Thus its witness works for the actual completion and the actual larger ancestral ideals. A larger ideal may make that successor null.

For heights, for each valley/peak try the two arcs and verify every earlier lower-endpoint mask is included in every subsequent upper-endpoint mask on its arc. Taking running maxima of lower weights and the common peak upper endpoint proves feasibility in (G5). The one extra placement is the matched alternating hexagon with the moving bit outside its three names. Each interval is \([v_b,D_0-v_a]\) with \(a\ne b,\ D_0=v(T_b)\). If every used weight is at most \(D_0/2\), use \(D_0/2\). Otherwise take \(v_h\) at the two consecutive edges incident to the negative heavy name and \(D_0-v_h\) elsewhere. Distinctness and positivity give every required inequality. This proves simultaneous lighting on any actual weights.

The table gives the complete native-size mixed verification. ``Conflict'' counts placements where the source ideals require opposite endpoints for the same raw mask. Counts are over placements of the distinguished name, with one outside placement when available. The finite lemma in Appendix~\ref{app:mixed} verifies each of the 1,804 restrictions, using only sets, inclusion and the triangle or backtrack rule.

\begin{center}
\begin{tabular}{rrrr}
\hline
Native atoms & Conflict & Compatible placements & Verified restrictions \\
\hline
1&0&0&0\\
2&2&0&0\\
3&3&12&216\\
4&4&31&474\\
5&0&39&557\\
6&0&39&557\\
\hline
\end{tabular}
\end{center}

This finite lemma concerns the bridge paths on these cubes. The Boolean embedding and the pure-polygon proof are what allow arbitrary order; the enumeration does not sample the coefficients or truncate the depth.

\subsection*{G6. Moving a bit between different blocks}\label{moving-a-bit-between-different-blocks}

Let \(a\) index the fine slot carrying \(x\) and \(b\) the old slot carrying \(y\). Along the fine cyclic root chain every transmitted bit changes once in its assigned slot and the output bit changes once, precisely in slot \(b\). If \(a\ne b\), the new blocks are \(D'_a=D_a\cup\{x\}\), \(D'_b=D_b\setminus\{y\}\), and all others are unchanged. In particular \(D'_b\ne\varnothing\), since distinct coarse endpoints have distinct representatives. At every prefix in the enlarged slot the output bit is constant, by its values at both ends and monotonicity. Both signs there can freely include or omit \(x\) in their supports. Its fine signed complex is the suspension of its old signed complex, with nonadjacent poles \(+x,-x\). For an empty old factor it consists of the poles alone. In the shrinking slot a raw old direction has at most one proper lift, obtained by keeping its transmitted bits. Old facets there can disappear. The lower-base least-candidate and upper-base greatest-candidate tests of Step G5 still apply globally, the latter using the complement of the remaining suffix in the \textbf{entire} cyclic ground. The fine lower displacement for an old prefix omitting \(y\) omits \(x\). Relative to the upper endpoint, the largest lift of an old prefix containing \(y\) contains \(x\), now outside the fine slot suffix. If one equals an endpoint it cannot map to the required strict intermediate old color. These extremal candidates lie between the required fine endpoints in cyclic order. Failure places the whole facet strictly earlier or strictly later by (G4), monotonicity of the corresponding endpoint digit along the row and (G1). The missing facet folds to \(-x\) or \(+x\) in the \textbf{enlarged} slot. Both poles there really insert alternate representatives of an endpoint with the same old color. These facts use just the two blocks, independently of the intervening blocks or their order.

The following join argument controls the physical path in this case. A loop contained in a factor of a join with another nonempty factor already cones off. A join of three nonempty finite complexes is simply connected. The join of a connected finite complex and a nonempty one is also simply connected. For instance edge paths split at chords into single-factor loops and two-factor rectangles. The former cone off, while a path joining the two vertices in one factor fills the rectangle by its two cones. This proof allows disconnected factors.

\begin{itemize}
\tightlist
\item
  A single-slot word in an unchanged block projects using its identical lifts. If it is in the enlarged block, use equatorial lifts, positive omitting \(x\) and negative containing \(x\) in raw coordinates. Both versions of any proper old direction there are live and comparable. The projected equatorial word cones to a pole.
\item
  For a word in the shrinking block use the single simultaneously light representative. While in the specified child away from exterior excursions it stays in the union of the partial fine facets from \(D'_b\). Indeed each such point belongs to an old facet with a strict inserted color in \(D_b\). By (G1) some fine vertex gives that color, and only a strict \(D'_b\) prefix can do so in the child's chain. This also holds at the endpoints of these portions. Each exterior side occupies at most one excursion and folds to its partial seam. To read the resulting path, cover each retained arc by its fine \(D'_b\) facets, or use the simultaneous dual-flag retraction of Step G4 on their union. In the latter description, on flags of simplices meeting the selected directions restrict each simplex to its selected vertices. This order map is pointwise below the identity and fixes the selected subcomplex, so its order homotopy gives the required edge paths. At an arc endpoint the fine facet giving the inserted color meets the seam. Equivalently, insert a path to a joint ridge anchor inside that partial intersection and the reverse path on the next arc. All seam paths between the adjusted endpoints can use the single pole because the partial seam is contractible. This gives arcs in the shrinking factor joined by at most one occurrence of each pole. With at most one pole the image lies in a cone (if no pole occurs, cone the arc or loop to either pole). With both poles, each of the two arcs between them uses a single component of the shrinking factor. Cone a path in that component to each pole to replace the arc rel endpoints by two edges through any one of its vertices. This gives zero or one oriented cross-slot rectangle. If the projected loop lies entirely in one seam it contracts there.
\item
  For a cross-slot rectangle with the moving bits in the same slot, take an anchor lift or folded pole in that slot and keep the other slot fixed. If neither slot moves both factors transmit. A live cross edge crosses the joint fine ridge. At a folded end the unchanged anchor meets the required seam. Follow its own facet row on the exterior side to the old ridge as in Step G5. Thus the image is the rectangle on the new anchors or a backtrack. The same argument applies to a rectangle involving a shrinking slot and an unchanged slot, with folded anchors now in the enlarged slot. If both shrinking-slot anchors are live, they still form a rectangle with the unchanged anchors. If just one is live, that live anchor and the pole have a join edge. Coning it to each unchanged anchor fills the rectangle by two triangles. If both fold to one pole it backtracks, and opposite poles give another cross-slot rectangle.
\item
  Suppose the enlarged slot participates in a rectangle. Its old factor is nonempty, hence its suspension is connected. If any other fine factor is nonempty the target join is simply connected. If it is the only fine factor, the other participating slot had to shrink. Its two old anchors both fold. A proper equatorial old anchor in the enlarged slot has both \(x\)-variants. To reach the early seam use the one omitting \(x\). To reach the late seam use the one containing \(x\). The ridge connecting the two variants stays over that old anchor. Both can be assigned the same signed equatorial atom. The exterior part of the path then uses the true seam as above. Equal poles cancel, and opposite ones give \((+x,\alpha,-x,\delta)\). If the equatorial vertices coincide the loop backtracks. Distinct equatorial vertices give, up to the symmetries of Step G5, \((1,-2,-3,2)\), \((1,-2,-1,-3)\), or \((1,-2,-1,2)\). A rectangle involving neither changed slot may use the two transmitted factors.
\end{itemize}

When a transmitted pair acquires a chord, the square rule lets one keep the literal square or fill it if it already contracts. These cases exhaust all locations of the active slots. They prove the following transfer statement at \textbf{each} designated child. The free homotopy class of the actual retraction of a library curve in the partially deleted frontier is zero or has a \textbf{single oriented} library representative there, and that representative admits the simultaneous crossing bound on the next row. A component of a frontier with trivial fundamental group needs no generator. No word bound depends on the number of child tiles.

\subsection*{G7. Disks and return to the physical open stratum}\label{disks-and-return-to-the-physical-open-stratum}

Fix an original \(p\)-root with full mark \(B\), a bijective descendant \(V\), and one of its generator curves \(\gamma\subset B_V\setminus B\). The intrinsic sphere \(B_V\cong S^{p-1}\) comes from the lower-dimensional induction. Cover its compact \(D=B\cap V\) by finitely many intrinsic open round balls with closures missing \(\gamma\). By the Lebesgue number on \(D\) in its physical metric and the uniform physical mesh, at one finite depth every leaf \(W\) has \(A_W=W\cap B\) empty or contained in one such open ball. In the latter case the complementary closed \((p-1)\)-disk contains \(\gamma\) and fills it. In the former case use simple connectivity of \(S^{p-1}\), since \(p\ge3\). This disk can depend on \(W\). Compose the fixed maps (G6) on the branch to \(W\), deleting just \(A_W\) throughout. The disk now lies in \(W\setminus A_W=W\setminus B\). Its boundary is literally the iterated retraction of the original \(\gamma\) computed with the full ancestor mark. This establishes terminal nullity.

To return one row, suppose every child projection of a light curve is null in its partial child. If confined to one child, that retraction fixes it. Otherwise take a visited end of the visited subrow. Its one excursion \(\alpha\) has endpoints on the same surviving seam. The rest \(\delta\) retracts there to a seam path. Nullity of \(\alpha R(\delta)\) gives a homotopy in the end child rel both endpoints from \(\alpha\) to \(R(\delta)^{-1}\). Replace that excursion. The other projections keep their classes by continuity of the original retractions. The replacement cannot add a crossing of another seam, because different seams are disjoint. Remove visited ends successively. At deeper nodes Steps G5--G6 allow one to choose a light representative in the actual projected free class. All further projections preserve this change by homotopy. Backwards induction on the finite tree now fills \(\gamma\) in \(V\setminus B\). Without the crossing bound the inference fails for a commutator from two free factors, which projects trivially to both.

At any finite depth consider the union of the leaf frontiers after deleting \(B\). Before deletion it is a finite face complex, by the actual lower charts, and all earlier marked faces and seams are unions of its closed faces by (G1). In the face-poset subdivision erase weights of the faces in the closed deletion and normalize. This simultaneously retracts all pieces and intersections to subcomplexes. Grouping skeleton pieces by a parent row, consecutive groups intersect along the entire nonempty partial seam, a lower ball minus a compact part of its boundary. Nonadjacent groups are disjoint. Splitting each group into components leaves a forest, since each edge of the original path gives at most its one connecting edge. Subcomplex van Kampen therefore generates the group of a skeleton component by the leaf-frontier groups with basepath conjugacies. Their images vanish by the preceding paragraph.

Finally take any physical loop in \(U_s\). At sufficiently fine depth every closed leaf meeting it misses the full mark, by positive distance. Subdivide the parameter into short-oscillation arcs. For each endpoint choose a boundary point of one leaf containing its value, using that same choice on both incident arcs. All leaves meeting one arc have connected intersection graph by the connected-image finite-closed-cover argument. Their boundaries are path connected, and intersections of distinct leaves belong to both boundaries. Thus join the chosen endpoints in this union of boundaries. The resulting skeleton loop can be made uniformly as close as desired, within the mesh plus the oscillation. Both loops are in \(U_s\). A neighborhood retraction onto this open ENR gives a homotopy. This proves \(\pi_1(U_s)=1\) at every root of this dimension. Equation (G3) gives contractibility with \textbf{arbitrary compact boundary deletion}. For a descendant, its ancestor's boundary meets it only in its own mark by (G1). Rerooting gives the same result for an arbitrary closed subset of that inherited set. Arbitrary closed deletions need not be subcomplexes. Only the full ancestral mark was used for the signed words.

\subsection*{G8. Recognition in the correct physical spaces}\label{recognition-in-the-correct-physical-spaces}

We give the induction explicitly because a resolution of a homology sphere alone does not identify its target.

\textbf{Starting dimensions.} A zero-face is a point by Step G3, and different maximal simplices give different points by the incidence bound. For a one-face there are two distinct marked endpoints. Order the compact connected fibers of the resolution interval from left to right. Strict order rays have open inverse images, giving the quotient the topology of a compact connected metrizable ordered continuum. A countable order-dense set identifies its order completion with an ordinary interval. For a two-face the lower charts give a marked embedded circle. Double its resolution across the mark. The source is \(S^2\), and the compact Hausdorff target is the two copies of \(C_s\) joined along \(B_s\) (realize them as the graphs at heights \(\pm\operatorname{dist}(z,B_s)\)). Over a mark point two balls in (G2) double along their standard boundary caps, giving a ball. All other point fibers are balls. They are compact connected nonseparating subsets of \(S^2\) by Alexander duality. There is more than one class. Moore's sphere decomposition theorem gives \(S^2\) for the double. The two connected exact strata are dense in their designated halves, so planar Jordan--Schönflies gives both marked disks. \href{https://doi.org/10.1090/S0002-9947-1925-1501320-8}{Moore, 1925}

\textbf{A marked side inside a possibly generalized manifold.} For \(3\le p<d\), assume lower charts and apply Steps G4--G7 in dimension \(p\). Fix a \((p+1)\)-root and let \(X\) be its boundary marking. Step G3 gives a proper cellular \(f:S^p\to X\) and a compact ENR target. Lacher on \(X\) and \(X\setminus\{z\}\), followed by local Alexander duality in the source, gives local integral homology \(\mathbb Z\) in degree \(p\) alone. The point fiber is compact acyclic. For each closed \(D\subset X\) Vietoris--Begle and the pair sequence identify relative Čech cohomology with that of \((S^p,f^{-1}D)\). It vanishes above \(p\) and is nonzero in degree \(p\) for \(D=\varnothing\). The finite-dimensional compact metric integral cohomological dimension theorem gives \(\dim X=p\). These are the hypotheses of a resolvable generalized \(p\)-manifold.

Select one top \(p\)-leaf \(C\) of this boundary at any finite level, with its own mark \(T\). Lower charts make \(T\) an embedded \(S^{p-1}\). We claim that \(C\setminus T\) and \(X\setminus C\) are the two contractible components of \(X\setminus T\). At every \(z\in T\), there are cofinal relatively open stars whose portions on each of those two sides are nonempty and contractible.

At a common finer level, the PL model of \(X\) is \(\partial A_j\cong_{\rm PL}S^p\). The selected \(C\) corresponds to the full inverse dual of its leaf simplex, a PL \(p\)-ball by Step G3 applied from that level as root. Its full boundary models \(T\) there. All pieces are unions of the ordinary fine dual blocks. The closed complement of this \textbf{given PL ball} in the PL sphere is a PL ball by Newman's theorem in Rourke--Sanderson. At a boundary point the link of the given ball is a PL ball in a PL sphere, so its complementary link is a PL ball by the same theorem, including when the link has dimension four. This gives local collars on both sides. \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/rsplx.pdf\#page=43}{Rourke--Sanderson, Corollaries 3.12--3.14}

For a local star discard every fine \(p\)-leaf of \(X\) missing \(z\). In the PL model take \(b_0\) in the relative interior of \(D(I_j(z))\), incident to exactly the kept leaves. For a simultaneous convex realization of the dual cells, with \(n\)-th coordinate fixed zero, give the integer quotient the form \(Q(v)=\sum v_i^2-(\sum v_i)^2/n\). For the circumcenter \(c\) of the standard simplex \(0,e_1,e_1+e_2,\ldots,\mathbf1\) in the first \(n-1\) coordinates, \[
 n(Q(v)-2\langle c,v\rangle_Q)=\sum_{i<j}(v_i-v_j)(v_i-v_j-1).
\] The homogeneous quadratic parts agree, and the difference of the affine linear parts vanishes on all \(n\) simplex vertices. All summands are nonnegative on lattice points. Zeros require \(1\ge v_1\ge\cdots\ge v_{n-1}\ge0\), exactly the simplex vertices. Translate and permute to obtain the whole strict Delaunay triangulation, and use its convex Voronoi dual. Flag subdivision identifies its face system with the barycentric dual. Every retained top cell contains \(b_0\). On its segment from \(b_0\) to a surviving \(y\), every point with parameter \(0<t\le1\) survives the removed closed subcomplex including \(T\). Indeed, if an interior point lay in a removed face, the common face with that convex cell would contain both endpoints. Scaling all segments by one small positive \(t\) takes the finite star into a conical link neighborhood of \(b_0\), preserving the two side portions and this comparison inside that neighborhood. There the two link sides are open balls times a radial interval. This proves contractibility on each model side, locally as well as globally.

To transport the computation, cover by the same finitely many closed top pieces relative to the surviving open set. Each intersection before deletion is given by the union of its labels. Deletion of a closed fine face meeting its exact stratum deletes the entire intersection. Otherwise its footprint is a compact part of the intersection's mark. The nonempty intersections therefore have exactly the same flags in the physical and PL systems, by exact-stratum existence and (G1). Singles are contractible by Step G7 and lower intersections by their charts. For precision about a \textbf{closed} cover \(V_i\), take the incidence space \(\bigcup V_J\times\Delta^J\) for all nonempty intersections \(V_J\). Before deletion this and the base are finite closed unions of compact ENRs with ENR intersections; Hanner's closed-union theorem gives ENRs, and restriction to the open complement preserves the property. Projection to the base is proper with simplex fibers, hence a homotopy equivalence by Lacher. Projection to the nerve is a homotopy equivalence by attaching \(V_J\times(\Delta^J,\partial\Delta^J)\) in order, using the product cofibration and homotopy gluing. This argument also applies separately to the two specified top-leaf families. In the model the two sides each have a leaf through \(b_0\). Exact strata are dense in their physical counterparts. Thus both specified physical sides approach every \(z\in T\), and the local star diameters tend to zero. \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/hanner.pdf\#page=5}{Hanner, pp.~392--393} · \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/lacher3.pdf}{Lacher, Theorem 1.2}

\textbf{Making one prescribed interface injective.} For \(p=3\), triangulate \(T=S^2\). Its embedding is 1-LCC by the small-side result. This is a finite connected two-complex with no local separating points in a generalized three-manifold. Daverman--Repovš Proposition 1.2 makes each closed triangle 1-LCC. Their Corollary 2.2 approximates the fixed cellular resolution arbitrarily closely by a cellular resolution one-to-one over one specified triangle. \href{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/B5628741E8EF51EEE5D0D24970664DE8/S0008414X0001049Xa.pdf/general_position_properties_that_characterize_3manifolds.pdf}{Daverman--Repovš, Proposition 1.2 and Corollary 2.2}

For \(p\ge4\), collapse the fibers of \(f\) over \(T\) alone. This factors \(f=r u\), \(S^p\xrightarrow{u}Y\xrightarrow r X\), where \(N=r^{-1}T\cong T\). The equivalence relation is closed. Off \(N\), \(Y\) is an open \(p\)-manifold. This open set has a countable compact exhaustion and \(N\) has dimension \(p-1\), giving \(\dim Y=p\). Lacher and the local homology computation give an ANR homology \(p\)-manifold \(Y\). The map \(u\) is cellular. \(r\) is proper cell-like, cellular off \(N\) using neighborhoods in that open manifold. Closedness of \(r\) and its singleton fibers over \(T\) make the inverse images of the stars cofinal at \(N\). On all their open side portions Lacher gives the same contractibility. Both sides accumulate at \(N\), also by cofinality.

\begin{itemize}
\tightlist
\item
  For \(p=4\), Freedman--Quinn's normal bundle theorem requires a closed \(N\), a normal bundle specified near a closed set containing \(\partial N\) (take the empty set), \(Y\) an ANR homology four-manifold, \(Y\setminus N\) a manifold, \(N\times\mathbb R\) a manifold, and the local complement group condition. The 2013 erratum flags local \(\pi_2\) as well. Here \(N=S^3\) and both \(\pi_1\) and \(\pi_2\) vanish in each cofinal open side. The normal line bundle is trivial, hence \(Y\) is a genuine four-manifold. Now Quinn's Corollary 2.6.2 approximates \(u\) by homeomorphisms \textbf{between four-manifolds}. \href{https://archive.mpim-bonn.mpg.de/id/eprint/4789/2/FreedmanQuinn-TopologyOf4Manifolds-Reformatted2013.pdf\#page=159}{Freedman--Quinn, 2013 Theorem 9.7 and footnote 1, pp.~144--145} · \href{https://www.maths.gla.ac.uk/~mpowell/1982_Ends\%20of\%20maps\%20III.pdf\#page=10}{Quinn, \emph{Ends of maps III}, Corollary 2.6.2}
\item
  For \(p\ge5\), let \(M\) be either open side in \(Y\setminus N\) and \(W=M\cup N\). To give this closed set an ENR neighborhood, retract a neighborhood of the ANR \(N\) in \(Y\) to \(N\) and paste this retraction on the other side to the identity on \(W\). On the open domain consisting of \(W\) and that neighborhood, the two pieces are relatively closed. The dense open \(M\) is a manifold, and \(W\) has cofinal neighborhoods whose intersections with \(M\) are contractible. For each relatively open \(O\subset W\), the inclusion \(O\cap M\to O\) is a weak equivalence. To check it, approximate a map of a compact polyhedral pair into \((O,O\cap M)\) rel its specified subpolyhedron by one in \(O\cap M\). Near the compact image use arbitrarily small side neighborhoods at boundary points and balls at interior points. For a prescribed scale choose a finite cover of the compact image by smaller neighborhoods whose enlargements have that scale and have contractible \(M\)-parts. A Lebesgue number, after shrinking the cover, allows a uniform perturbation margin. Choose these scales backwards for the dimension of the polyhedron plus one. Subdivide to the smallest scale, move vertices to the dense side, and fill the boundary of each successive simplex in the corresponding larger \(M\)-part, including paths for pairs of vertices. Keep the prescribed subpolyhedron fixed. ENR closeness gives an endpoint-relative homotopy in \(O\). Applied to spheres and disks this proves the claim. For \(O=W,W\setminus\{z\}\) at \(z\in N\), the two interior portions are both \(M\). Thus \(H_*(W,W\setminus\{z\})=0\). At interior points the local homology is Euclidean. This verifies the homology-manifold-with-boundary hypothesis with ANR boundary \(N\), 1-LC from \(M\).
\item
  Quinn's Theorem 3.4.2 for dimension \(\ge6\) gives a collar precisely when \(N\times\mathbb R\) is a manifold, as it is here. For \textbf{dimension 5}, use the explicit extension of 3.4.2 to dimensions \(\ge4\) in \emph{Ends III}, §2.5. The two collars give a bicollar in \(Y\). Hence \(Y\) is a manifold. Siebenmann's Approximation Theorem A now applies to the proper CE map \(u\) between true closed \(p\)-manifolds. In dimension 5 the boundary-homeomorphism clause holds because both boundaries are empty. \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/ends1.pdf\#page=19}{Quinn, \emph{Ends I}, Theorem 3.4.2, p.~292} · \href{https://www.maths.gla.ac.uk/~mpowell/1982_Ends\%20of\%20maps\%20III.pdf\#page=8}{Quinn, \emph{Ends III}, §2.5, p.~510} · \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/siebappr.pdf\#page=1}{Siebenmann, Approximation Theorem A, p.~271}
\end{itemize}

In each \(p\ge4\), composing \(r\) with a homeomorphic approximation to \(u\) makes a cellular map arbitrarily close to the \textbf{original} \(f\) and one-to-one over the specified \(T\). For \(p=3\) the corresponding sets were its individual triangles.

\textbf{Simultaneous shrinking.} Enumerate all these closed interfaces at all depths in this fixed \(X\), using triangles in dimension 3. The approximation principle for countably many closed sets, applied to the one proper cellular \(f\) on a manifold, gives a cellular \(F:S^p\to X\) one-to-one over their union. For every interface \(T\), \(F^{-1}T\) is now an embedded \(S^{p-1}\) in the true \(S^p\). Open restrictions over the cofinal physical sides and the singleton fibers at \(T\) give the local complement condition on both source sides, as well as the prescribed two global sides. For \(p=3\) this gives Bing's 1-ULC condition by compactness of the surface (away from it take small Euclidean balls). For \(p=4\) apply Quinn 2.5.1 to a 1-LC embedded three-manifold in the interior of a four-manifold. For \(p>4\) apply Černavskiĭ's codimension-one local simple-connectivity criterion in genuine manifolds. Brown's Theorem 4 unknots the resulting locally flat sphere. In particular \(F^{-1}C\) is its entire designated closed ball. The other side approaches every point of the interface as well. \href{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/B5628741E8EF51EEE5D0D24970664DE8/S0008414X0001049Xa.pdf/general_position_properties_that_characterize_3manifolds.pdf\#page=4}{Daverman--Repovš, Proposition 1.1} · \href{https://doi.org/10.1090/S0002-9947-1961-0131265-1}{Bing, 1961} · \href{https://www.maths.gla.ac.uk/~mpowell/1982_Ends\%20of\%20maps\%20III.pdf\#page=8}{Quinn, Theorem 2.5.1} · \href{https://www.mathnet.ru/eng/sm3117}{Černavskiĭ, 1973} · \href{https://www.maths.gla.ac.uk/~mpowell/Brown\%20collars.pdf\#page=10}{Brown, Theorem 4}

For a closed equivalence relation on a round ball with every boundary point a singleton class, fix an error \(\epsilon\) and choose \(2/m+\gamma<\epsilon\). By compactness choose \(r_0>1/2\) so close to 1 that every class touching radius \(\ge r_0\) lies outside radius \(1/2\) and has unit directions of diameter \(<\gamma\). The saturation of a closed inner ball is compact and disjoint from the unit sphere. Choose \(r_{j+1}<1\) strictly above the maximum radius of the saturation of the \(r_j\)-ball, up to \(r_{m-2}\). A radial homeomorphism, fixed at the boundary, sends \(r_j\) to \((j+1)/m\). Classes wholly within \(r_0\) have new diameter at most \(2/m\). For an outer class its minimum radius shell and the saturation bound give new radial span at most \(2/m\) (use 0 and 1 for the end shells). Its directions differ by less than \(\gamma\). This shrinks every class to diameter \(<\epsilon\).

Choose a depth with physical target leaves smaller than the desired target error. In each of their finitely many preimage balls apply the preceding operation in ball coordinates to the fibers of \(F\), taking account of uniform continuity of the charts for the source error. These homeomorphisms fix the boundaries and glue. Each point and its image project into the same target leaf. This verifies both estimates of the compact metric Bing shrinking criterion, giving a near-homeomorphism and \(X\cong S^p\). In that \textbf{physical} sphere apply the same local flatness criteria and Brown again to each \(T\). Its specified closed side \(C\) is the required \(p\)-ball. Every proper \(p\)-root is a boundary top cell of some \((p+1)\)-root, by removing one vertex of its simplex. Extend its boundary chart in a ball chart by the Alexander trick, compatibly on the shared lower strata. This completes the proper-face induction. \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/daverman.pdf\#page=41}{Bing shrinking criterion, compact metric formulation and proof}

\subsection*{G9. Ambient recognition of the whole tile}\label{ambient-recognition-of-the-whole-tile}

For \(d\ge3\) the proper induction supplies all lower charts, so apply Steps G4--G7 once more with one \(n\)-atom block. For \(d=1,2\) the marked ball charts already follow from the starting dimensions. For each top tile \(D\), points with a unique incident label have an interior neighborhood by local finiteness. At a point with another label, that tile has interior approaching the point by regular closedness and disjoint interiors. The full mark is consequently the ambient frontier, and the marked sphere is embedded in the original \(E^s\).

At \(z\in\partial D\) and depth \(j\) take \(I=I_j(z)\). Divide it into the nonempty set \(J\) of labels with ancestor \(D\) and the nonempty rest \(J'\), using (G1). Put \(O(A)=E^s\setminus\bigcup_{v\notin A}T_v^j\). Then \[
 O(I)\cap\operatorname{int}D=O(J),\qquad O(I)\setminus D=O(J').
\] The neighborhood \(O(I)\) has diameter at most twice the mesh. For either \(A=J,J'\) cover \(O(A)\) by its surviving tile portions. Every nonempty subfamily \(L\subset A\) has a surviving exact-stratum point with labels precisely \(L\), since \(I\) is a simplex. The common intersection removes a compact part of its own mark. For singletons use the arbitrary-deletion result, for proper faces use the ball chart. The closed-cover argument in Step G8 therefore gives the homotopy type of a full simplex for each side portion. This proves the cofinal two-sided assertion directly in the original tiling. Apply Bing for \(d=3\), Quinn for \(d=4\), Černavskiĭ for \(d\ge5\) and then Brown in the compactification \(S^d\). For \(d=2\) use planar Schönflies and for \(d=1\) the order on the real line. The regular closed \(D\) is the closure of its bounded component. Adjust the infinity point inside the exterior ball by a homeomorphism fixing its boundary. The resulting equivalence restricts to \((E^s,D)\cong(\mathbb R^d,\overline B^d)\), proving Theorem A.

\subsection*{G10. Unsafe contacts, central sources and the converse}\label{unsafe-contacts-central-sources-and-the-converse}

All results in this section assume only the substitution hypotheses. In particular the incidence at a point can exceed \(n\).

\textbf{Ambient connectivity.} At any depth \(k\), put the Kuhn edges on \(I_k(z)\). To connect two specified labels, take one incident descendant of each at a large common depth \(m\). Define \(L(u)=(-\tau u,u)\in E^s\). Then \(\pi w=L(u)+(\ell w)\pi e_1\). The affine Kuhn mesh realized by \(u\mapsto H^m L(u)\) has diameter \(O(\|H^m\|)\), and the proxy position of each of the two descendants is within \(O(\|H^m\|)\) of \(z\). Join their proxies by a straight segment. The finite succession of fine simplices meeting it has connected one-skeleton and all its vertices are still within \(O(\|H^m\|)\) of \(z\). Each corresponding fine tile contains its true center \(H^m\pi w\), within the same enlarged bound. At fixed level \(k\), a neighborhood of \(z\) avoids every nonincident tile by local finiteness. For large \(m\) the ancestors of \textbf{all} the vertices on this path therefore belong to \(I_k(z)\). Applying the simplicial parent to the path gives an actual path of safe edges there, deleting repetitions. In particular every unsafe pair has an additional incident ambient label at the same point. A full incidence set consisting of two labels always has a safe edge.

For \(z\in K\) the central family at depth \(k\) is \[
                    J_k(z)=\{w\in I_k(z):G^k w=0\}.
\] If its induced safe graph is disconnected, \(z\in\partial K\). At an interior point every incident fine label has central ancestor by regular closedness and disjoint interiors, and the preceding graph is connected. In a sufficiently small neighborhood of \(z\) all incident depth-\(k\) labels already belong to \(I_k(z)\). At any point of that neighborhood in \(\operatorname{int}K\) they form a connected subgraph of \(J_k(z)\), hence belong to just one component. The finite unions of tiles indexed by the different components divide the nearby interior into relatively closed and open pieces. Every component approaches \(z\) through interiors of its own tiles. If \(K\) had a manifold-with-boundary chart at \(z\), a smaller ball or half-ball chart would have connected nonempty intrinsic interior. This interior agrees locally with ambient interior by invariance of domain at intrinsic interior points and the local homology distinction at intrinsic boundary points. The relatively open pieces just exhibited contradict the chart. This criterion quantifies over all the actual central sources at the point.

\textbf{Exact finite test at a fixed tuple.} The following test characterizes existence of a \emph{disconnected central incidence graph}, including the quantifiers over points, cuts, and competing infinite words. Let \(D_0=\sum_{j\ge0}a_1\|H^jv\|\), or use any certified larger bound. If two addresses from zero give the same point, their inverse-label differences at every step satisfy \(|\ell q|<1\) and \(\|\pi q\|\le2D_0\), by subtracting the two remaining digit tails in unscaled coordinates. Choose a finite integral box \(\mathcal Q\) containing this set. One can compute the box by isolating the roots of the monic polynomial, using rational upper bounds \(<1\) on their stable moduli and upper bounds on the change of basis and its inverse, and summing a geometric series. A computable larger integer box works unchanged. Conversely any two true addresses from zero with all carries in this box coincide physically by telescoping \(H^j\pi q_j\to0\).

For reference digit \(r\), competitor digit \(s\) and current \(q\), the update is \[
 q'=(q_2,\ldots,q_n,u),\qquad
 r-s=u-q_1+\sum_{h=1}^{n-1} b_hq_{h+1}.                               \tag{G7}
\] Store \((q,\text{competitor letter})\), require \(q'\in\mathcal Q\), and use exactly the original low-to-high occurrence edges for \(s\). Start with every low letter at \(q=0\). Simultaneously choose a legal reference occurrence at each step from any initial low letter. The following finite reachability test is one way to implement the quantifiers.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Before the cut propagate the \textbf{full} set of competitor states by (G7) for the chosen reference digit. Nondeterministically mark a cut. Tag every surviving state by its cut carry. For the fixed reference prefix the fine cut label is uniquely \(w_{\rm ref}-q\), independent of the terminal letter. In particular safe adjacency of two such labels is computed from their tag difference alone.
\item
  Guess the exact live set \(S\) of cut tags, including zero, and require its induced graph to be disconnected. For each tag of \(S\) choose a single state at the cut and keep a live witness path for it. For all tags outside \(S\) keep and update their \textbf{entire} tagged state sets. All these updates read the same future reference digits. Require the entire outside set to become empty at a common finite time, while all chosen witnesses continue. From there require an infinite joint continuation of the reference and those witnesses, equivalently reach a directed cycle of their finite product graph.
\item
  Acceptance gives true infinite addresses for the reference and every retained cut label. Bounded carry gives equality of points. A discarded cut label cannot represent that point, since any such actual continuation would stay within the box and survive the extinction test. Conversely, given a disconnected \(J_k(z)\), choose a reference at \(z\), its true live cut tags, and witnesses for each. For a dead tag, arbitrarily long permitted bounded continuations along that same reference would give an infinite one by finite branching. Thus each dead tag dies at finite time. Taking the maximum over the finitely many dead tags gives a common extinction time. The resulting finite prefix and infinite product path pass the test. Repeating a recurrent product segment yields an ultimately periodic witness with the same cut graph, even if the starting witness was aperiodic.
\end{enumerate}

All subsets, tags and products here are finite for a fixed tuple. This proves decidability of the stated obstruction without a bound on where a cut must be tried. To obtain an ultimately periodic witness of fixed-parameter unsafe contact, centralize the pair by Step G2, mark its unsafe cut and pump just the two bounded true continuations. That smaller product omits the competing sources in steps 1--3. The distinction between a single unsafe pair and a disconnected complete central incidence graph is essential; the subsequent arithmetic argument establishes the existential implication for the specified parameter family.

\section{From local charts to the intrinsic ball}\label{app:global}

This last step concerns a particular embedded compactum. Neither a spherical boundary nor convergence in the Hausdorff metric to a limit of balls, taken separately, would suffice.

\paragraph{The lattice parent as a limit of homeomorphisms.}
Write \(d=n-1\), \(\ell=(1,\tau)\), \(H=M|_{\ker\ell}\), and \(J(u)=(-\tau u,u)\) for \(u\in\mathbb R^d\). Index homogeneous entries from \(0\) through \(d\) in this section. A slab label has the form
\(w=(-\lfloor\tau u\rfloor,u)\), \(u\in\mathbb Z^d\).
The closed tiles \(T_w\) are regular closed, have disjoint interiors, and \(T_0=K_b\). The address construction gives, with \(G(w)=Mw-\lfloor\beta\ell w\rfloor e_0\),
\[
 c_j(w)=H^j\pi w\in H^jT_w\subseteq T_{G^jw}.
\]
Indeed zero digits give the first inclusion; reversing the actual parent digits gives the second.

Transport the unit-chain triangulation of \(\mathbb R^n/\mathbb R{\bf1}\) to \(\mathbb R^d\) by
\([R]\mapsto(R_1-R_0,\ldots,R_d-R_{d-1})\). The transported triangulation, not the one obtained by sorting the raw tail coordinates, is required here. The parent in homogeneous coordinates is
\[
 B(R)=(\lfloor\textstyle\sum_{i=0}^d\omega_iR_i\rfloor,R_0,\ldots,R_{d-1}),
 \qquad \omega_i=\ell_i-\ell_{i+1}>0,\quad \ell_n=0,\quad\sum_i\omega_i=1.
\]
It preserves the product order and commutes with integral constant translations. Thus a unit chain maps to a weak unit chain: after repeated vertices are removed this is a face. Its affine realization \(f=|G|\) consequently satisfies \(f^j=|G^j|\); in tail coordinates \(f(u)=(F(u),u_1,\ldots,u_{d-1})\), where \(F(u)=-\lfloor\tau u\rfloor\) on lattice points. Each full simplex has an edge parallel to the last tail axis: increasing the last homogeneous coordinate increases only this tail coordinate. Since \(0<\tau_d=\beta^{-1}<1\), the increment of \(F\) on that edge in the positive direction is zero or minus one. Hence \(F\) is nonincreasing along each such line. Affine interpolation gives \(|F(u)+\tau u|\le1\); the finiteness of edge directions and shapes gives a global Lipschitz bound \(C\) for \(f\).

Replace \(F\) by \((1-\eta)F-\eta\tau u\), \(0<\eta<1\), and call the new map \(f_\eta\). For fixed \(u_1,\ldots,u_{d-1}\) the first image coordinate now decreases strictly from \(+\infty\) to \(-\infty\); the remaining image coordinates are precisely the fixed ones. Thus \(f_\eta\) is bijective. Its distance from the invertible linear map with first row \(-\tau\) is bounded, so it is proper and hence a homeomorphism. Since \(\|f_\eta-f\|_\infty\le\eta\),
\[
 \|f_\eta^j-f^j\|_\infty\le\eta(1+C+\cdots+C^{j-1}).
\]
For a prescribed error and each \(j\), choose \(h_j=f_{\eta_j}^j\) accordingly; compatibility between different \(h_j\)'s is unnecessary.

\paragraph{Two-sided control of the approximating spheres.}
Let \(D\) be the closed barycentric dual of the zero vertex, a PL \(d\)-ball. The union \(Y\) of original simplices not containing zero is closed and disjoint from \(D\): on the dual cell the original barycentric coordinate at zero is maximal and positive. Choose \(\delta>0\) less than half both \(\operatorname{dist}(D,Y)\) and \(\operatorname{dist}(0,\partial D)\), and the maps \(h_j\) with error \(<\delta\). Set
\[
 D_j^*=H^jJ(h_j^{-1}D),\qquad S_j=H^jJ(h_j^{-1}\partial D)=\partial D_j^* .
\]
For \(x=H^jJ(u)\) and any vertex \(w\) of an original simplex containing \(u\),
\[
 \|x-c_j(w)\|\le C_0\|H^j\|=:\rho_j\longrightarrow0.
\]
Indeed the simplices have bounded mesh and \(\pi w=J(u_w)+(\ell w)\pi e_0\). If \(x\in D_j^*\), its coarse simplex contains zero since \(f^j(u)\) is within \(\delta\) of \(D\). A fine center is therefore in \(K_b\). If \(x\in S_j\), the coarse simplex has an exterior color as well: \(f^j(u)\) cannot be the vertex zero. The corresponding fine center is in an exterior tile and outside \(\operatorname{int}K_b\), by regular closedness and disjoint interiors. Joining the two centers inside \(\overline B(x,\rho_j)\) shows \(\operatorname{dist}(x,\partial K_b)\le\rho_j\).

Conversely, for \(y\in\operatorname{int}K_b\), take \(u=(H^jJ)^{-1}y\). When \(\rho_j<\operatorname{dist}(y,\partial K_b)\) all fine centers are interior, so their coarse colors are zero; then \(f^j(u)=0\), \(y\in\operatorname{int}D_j^*\). For \(y\notin K_b\), eventually the coarse simplex has no zero and \(y\notin D_j^*\). Use a finite \(\varepsilon\)-net of interior points for the regular closed compactum \(K_b\). For a finite net on \(\partial K_b\), choose an interior and an exterior point within \(\varepsilon\) of each net point: their segment eventually meets \(S_j\). Together with the uniform estimates this proves
\[
 d_H(D_j^*,K_b)\longrightarrow0,\qquad d_H(S_j,\partial K_b)\longrightarrow0.
\]
In particular \(K_b\) is connected, and for \(d\ge2\) its physical boundary is connected, by connectedness of Hausdorff limits of nonempty connected compacta.

\paragraph{Degree and the collar.}
Suppose now every point has an intrinsic ball or half-ball chart. Invariance of domain puts the intrinsic interior in the ambient interior, and nonzero top local homology at an ambient interior point excludes its being a manifold boundary point. Thus the manifold boundary is \(N=\partial K_b\). It is nonempty. The case \(d=1\) gives an interval directly; take \(d\ge2\) and \(m=d-1\). The manifold interior inherits the ambient orientation, so \(N\) is a closed connected orientable \(m\)-manifold. It is an ANR by Hanner's local theorem \cite{Hanner}; let \(r:O\to N\) retract an ambient neighborhood onto it. Eventually \(S_j\subset O\) and \(\sup_{x\in S_j}\|r(x)-x\|\to0\), by compactness and continuity. Fix \(y\in\operatorname{int}K_b\). On \(S_j\), radial projection from \(y\) is homotopic to its composite with \(r\), by the straight-line homotopy avoiding \(y\). Since \(y\) is in \(\operatorname{int}D_j^*\), the sphere has linking degree \(\pm1\) there by the local fundamental class. Multiplication of degrees gives \(\deg(r|_{S_j}:S_j\to N)=\pm1\).

For \(m=1\) the conclusion \(N\cong S^1\) is immediate. For \(m\ge2\) lift the degree-one (up to sign) map \(S^m\to N\) to the universal cover. An infinite-sheeted cover is noncompact and has zero top ordinary homology. For a finite cover the number of sheets divides the degree. Thus \(N\) is simply connected. Naturality of cap product and Poincaré duality show that the degree-one map is surjective on all integral homology groups; in degrees zero and \(m\) it is an isomorphism and the other source groups vanish. Both spaces have CW homotopy type. The homological Whitehead theorem gives a homotopy equivalence \cite{Hatcher}. The classification of closed surfaces, the three-dimensional Poincaré theorem \cite{MT}, Freedman's four-dimensional result \cite{Freedman}, and the high-dimensional topological theorem of Newman \cite{Newman} give \(N\cong S^m\).

Use an intrinsic collar \(c:N\times[0,2]\hookrightarrow K_b\) \cite{BrownCollar}. Deleting \(c(N\times[0,1))\) does not change the homeomorphism type (reparametrize the collar). The pushed-in sphere \(c(N\times\{1\})\) has a bicollar in the Euclidean open interior. Generalized Schönflies \cite{Brown} identifies its bounded closed side as a \(d\)-ball. The remaining compactum is exactly that side: its interior is a connected open set, relatively closed in the complementary component since its boundary is the pushed-in sphere; compactness selects the bounded component, and regular closedness recovers its closure. This proves the intrinsic ball assertion without assuming a collar on the exterior of the original physical boundary.

\noindent For the separation arguments below set \(w_j=b_j-b_{j+1}\) for \(j<n\), \(w_n=1\), and \(a=b_1\); thus \(b_j=\sum_{h=j}^n w_h\). The signed difference operator is the one defined in the recognition theorem.
\section{The full-width minimum-mass principle}\label{neg:mass}
The following argument uses the actual address-finiteness, bounded
cumulative widths, monotone interpolation preserving a fixed address,
and periodic-centralization lemmas proved above. It does not assume
connectivity of a source graph. We retain all actual widths until
the minimization is complete.

Fix the parameters and an integer \(C_0\) bounding actual
same-point cumulative widths. Let \(\mathscr P\) consist of legal
periodic integer histories, modulo addition of a constant, with
minimum 0 and maximum \(W\) in every \(n\)-window,
\(2\le W\le C_0\). Legality means that both pure streams
\(r=(\Delta D)^+\), \(s=(-\Delta D)^+\) satisfy every
original reverse-reading condition. The genuine period-realization
lemma gives unsafe contacts for these words and permits their
centralization. Conversely, an actual eventually periodic unsafe
pair gives such a history on its stable tail; deleting common
digits preserves its difference and legality.
For a period of length \(L\), let
\[
 \mathcal M(D)=L^{-1}\sum_i(\Delta_iD)^+
  =L^{-1}\sum_i(-\Delta_iD)^+
  =(2L)^{-1}\sum_i|\Delta_iD|.
\]
The equalities use the zero sum of the periodic differences.

\paragraph{Existence and positivity.}
If an unsafe contact exists, the three-valued periodicity criterion
shows that \(\mathscr P\ne\varnothing\).
For each allowed \(W\), form a finite directed block graph with
sufficiently long overlapping windows in \(\{0,\ldots,W\}\)
and the two original reverse-reading states, requiring 0 and \(W\)
in every \(n\)-window. Edges check the current two pure digits
and their actual thresholds; their weight is \((\Delta_iD)^+\).
Equivalently one may use the finite forbidden-word description
of reverse reading. Closed walks are exactly legal cyclic histories,
with mean weight \(\mathcal M\). A minimum cycle mean in
a finite graph is attained on a simple directed cycle (decompose
a closed walk into such cycles). Thus the full-width minimum
\(T=\min_{D\in\mathscr P}\mathcal M(D)\) is attained.
If a legal cycle had zero mass, its zero-sum differences would
force \(\Delta D=0\). At a minimum \(D_i=m\), the equation
\[
 0=(D_{i-1}-m)+\sum_{j=1}^nw_j(D_{i+j}-m)
\]
is a sum of nonnegative terms. Its predecessor must equal \(m\);
iteration around the period makes the history constant, contrary
to \(W\ge2\). The finite set of simple-cycle minima therefore
gives \(T>0\).

\paragraph{Same-point averages.}
If one actual source has digit average \(T\), every actual
central or environment source at the same point has that average.
The actual difference history is bounded, by nesting of the real
strip windows and the width bound, not merely by bounded
successive differences. If \(|D_i|\le M_0\), then
\[
 \left|\sum_{i=u}^{u+L-1}\Delta_iD\right|
 \le2M_0\left(1+\sum_{j=1}^njw_j\right).
\]
Indeed, write \(\Delta_iD=(D_{i-1}-D_i)
+\sum_jw_j(D_{i+j}-D_i)\); summing leaves only endpoint
terms of lengths at most \(n\).
Divide by \(L\) and pass to the Cesaro limit. This proof does
not require periodicity of the competing source.

\paragraph{Simultaneous eventual periodicity.}
For a fixed actual eventually periodic reference at a point,
every actual source there is eventually periodic.
Here mere finiteness of the state graph is insufficient;
finiteness of the actual complete address fibre is essential.
After the initial segment of the reference, include its phase,
the bounded integer carry, and the determinized reverse-reading
mask in the state. An allowed competitor digit determines the
next state. Each complete path from an actual initial state
represents a unique actual competing digit stream: the mask
gives every finite original legality check, finite branching
gives an infinite decoration, and bounded carries give physical
equality by stable telescoping. Different digit streams cannot be
identified by choosing different decorations.

If an infinite path is not eventually periodic, choose a recurring
state and a nonempty return word \(c\) such that the suffix
there is not \(c^\infty\). Repeating that return word an
arbitrary number of times before the original suffix produces
infinitely many different digit streams; if two coincide then the
original suffix has a period which is a positive power of \(c\),
hence is \(c^\infty\). The included phase preserves compatibility
with the reference, the bounded carry remains bounded, and the
initial state and original reverse-reading constraints are unchanged.
Thus these are actual sources of the same point, contradicting
finite fibre cardinality. For environment sources, use a common
zero ancestor to centralize or apply the argument separately to
the finitely many actual initial environment labels.
The finitely many streams have a common eventual period, obtained
by taking the maximum preperiod and the least common multiple of
their periods. Move beyond the finite stabilization depth too.
For fixed periodic digits the carry recurrence is deterministic
and bounded, hence the carry is eventually periodic. The cumulative
history has no periodic drift by its own boundedness.

\paragraph{Width two attains the full-width minimum.}
Choose a minimizing full-width period and its two actual realized
paths, with pure digit streams \(r,s\) of common average \(T\).
Write their homogeneous histories \(X,Z\), adding a constant
so \(0\le Z-X\le W\) with both extremes in every late
\(n\)-window. Monotone interpolation for the original parent
constructs a genuine history \(Y\) satisfying
\[
 \max(X,Z-(W-2))\le Y\le\min(X+2,Z).
\]
Importantly, the first path \(X\), with the original digits
\(r\), is not changed. The new actual mate has digits \(t_i\);
the histories \(Y-X\) have both 0 and 2 in each late window
and are at the same physical tail point. On deleting common
digits, the new pure positive stream is
\((r_i-t_i)^+\le r_i\).
By simultaneous eventual periodicity the width-two mate shares
a common tail period with the reference \(r\); after deleting
common positive digits this yields an actual legal width-two
period of mass at most \(T\). Since it is in the full optimization
domain, its mass is exactly \(T\).
Equivalently a finite graph mean-weight lower bound applied to
the legal width-two infinite path yields a cycle of mass at most
\(T\); the pointwise comparison must still keep \(r\) unchanged.
This proves that a minimum among three-valued periods also
minimizes over \emph{all} actual widths.

\paragraph{No positive overlap for unsafe pairs.}
Fix a central or environment fibre with a reference pure tail
attaining \(T\), allowing an arbitrary original legal finite
head. All its actual sources have average \(T\) and a common
late period. If \(u,v\) are any unsafe pair in that fibre, then
their periodic cumulative history has width at least two, and
deleting common digits gives a legal unsafe period in
\(\mathscr P\). For the common period of length \(L\),
\[
 T\le L^{-1}\sum_i(u_i-v_i)^+
 =T-L^{-1}\sum_i\min(u_i,v_i).
\]
Consequently \(\min(u_i,v_i)=0\) at every common late phase.
This statement is uniform over all actual sources of the chosen
fibre, including unanticipated competitors. It has no implication
about finite-head overlap: a finite collection of changes is
invisible to the average. That is why the subsequent proof uses
a genuine fixed central head and an independent full-history
mask argument.

\section{The negative bridge: from an unsafe contact to a disconnected central source graph}\label{neg:main}

We prove the following statement: for every \(n\ge5\) and every sequence of
integers \(b_1\ge\cdots\ge b_n=1\), if the central tile of
\(\sigma(i)=1^{b_i}(i+1)\ (i<n),\ \sigma(n)=1\)
has a genuine unsafe same-level contact, then for those very
parameters there is a point of the central tile whose complete stable
central source graph is disconnected. The point need not be the
original contact point. Conversely, if all genuine same-level contacts
are safe, the complete stable graph at every point is a clique.
The high-order proof below works directly for \(n\ge10\), and
Sections~\ref{neg:loworders}--\ref{neg:order6} check the lower-order
endpoints; no bounded-period simplification is used.

Put
\[
 a=b_1,\quad w_j=b_j-b_{j+1}\ (j<n),\quad w_n=1,\qquad
 b_j=\sum_{h=j}^n w_h .
\]
Call \(d\) an interior symmetric hole if \(2\le d\le n-2\) and
\(w_d=w_{n-d}=0\); the midpoint is included. When there are no such
holes we choose a mass-minimizing unsafe period, use a shortest path
to reduce possible connectivity to a common safe neighbour, and
then eliminate every such neighbour with the same finite address head.
When there is a hole, we construct directly a complete central graph
with an isolated source and a second source. The latter construction
does not assume a pre-existing unsafe contact.

\subsection{Address, width, and mass conventions}\label{neg:inputs}
Use the substitution matrix \(M\) with first row \(b\) and ones on
the subdiagonal, Perron root \(\beta\), left Perron eigenfunctional
\(\ell M=\beta\ell\), \(\ell e_1=1\), projection \(\pi\)
along the Perron line onto the stable space, and restriction \(H\)
of \(M\) to that space. The original strip and parent operation are
\[
 \Gamma=\{z\in\mathbb Z^n:0\le\ell z<1\},\qquad
 \mathcal G z=Mz-\lfloor\beta\ell z\rfloor e_1.
\]
Indices increase from low powers to high powers. A central address
beginning at \(t_0\) has \(z_{t_0}=0\),
\(Mz_{i+1}=z_i+r_ie_1\), \(z_i\in\Gamma\), and represents
\(\sum_{i\ge t_0}H^{i-t_0}r_i\pi e_1\).
Writing \(T_z\) for \(\pi z\) plus the tails of all actual
strip addresses beginning at \(z\), one has \(T_0=K\).
The complete central incidence labels at depth \(m\) are
\[
 J_m(x)=\{z\in\Gamma:\mathcal G^m z=0,\ x\in H^mT_z\}.
\]
This parent condition excludes external environment sources.

We use the address and mass lemmas proved in the preceding parts
of the paper in precisely the following forms.
\begin{enumerate}
\item In reverse reading, beginning at letter 1 at any higher
position, a digit \(0\le r_i<b_h\) in letter \(h\) resets the
letter to 1; equality \(r_i=b_h\) is allowed only for \(h<n\)
and moves to \(h+1\). Legality of every finite segment gives an actual
infinite address; coordinatewise lowering preserves legality.
All points of \(K\) are given by these central addresses.
\item A point has finitely many actual digit streams, and distinct
finite heads give distinct central labels. Taking the parent of a
safe edge gives a safe edge or equality. The complete stable graph
is the stabilized central incidence graph. A difference \(q\) is safe
when the amplitude of \((0,q_1,q_1+q_2,\ldots,\sum q_i)\)
is at most one, equivalently its nonzero coordinates are alternating
unit signs. Actual strip differences exclude \(\pm e_1\).
\item Cumulative widths of actual differences at a point have a
finite bound depending only on the parameters. The window nesting and
telescoping formulas used below retain the actual initial windows.
\end{enumerate}

For any integer sequence \(X\) define
\[
 N_i(X)=X_{i-1}+\sum_{j=1}^n w_jX_{i+j},\qquad
 \Delta_iX=N_i(X)-(a+1)X_i .
\]
For a periodic integer table \(D\), the pure streams are
\(r=(\Delta D)^+\), \(s=(-\Delta D)^+\), where \(x^+=\max(x,0)\).
It is legal if both pure streams satisfy the reverse reading
rule on all finite segments. An overbar denotes periodic average.
The arithmetic periodicity criterion asserts the existence of an
unsafe contact if and only if there is a legal three-valued period
\(D\in\{-1,0,1\}^{\mathbb Z}\) with both signs in every
\(n\)-window.

When there is no interior symmetric hole the full-width mass lemma
gives a strictly positive minimum \(T\) of
\(\overline{(\Delta D)^+}=\overline{(-\Delta D)^+}\)
over all legal integer periods of width at least two, with the same
two extremes in every \(n\)-window, modulo additive integer
constants, and within the actual width bound. A width-two period
attains \(T\), by monotone interpolation retaining a genuine path.
For a point with a reference pure tail attaining \(T\), all actual
sources have a common eventual period and average \(T\), even after
the attachment of any legal finite central head. Every unsafe pair
has disjoint positive digit supports on this common late period:
otherwise remove their common part coordinatewise; their original
unsafe difference and legality persist and contradict the full-width
minimum, whether or not their width is two.
Here the eventual common period is a statement about actual sources,
not arbitrary paths in a finite graph: finiteness of the address
fibre allows the periods to be synchronized. The recurrence of a
difference is deterministic and bounded for fixed eventual digits.
Its label recurrence is therefore eventually periodic, and
a nonzero cumulative drift is excluded by bounded width.
All these conclusions apply only to the common late tail.

We also use the sparse-support constructions for
\(b_1=\cdots=b_{n-1}=m\) and
\(b_2=\cdots=b_{n-1}=1\), including the all-one family.
These give disconnected complete central graphs (not merely
unsafe pairs); for the all-one family at \(n\ge10\) the specified
point has two sources and two isolated vertices at depth \(n+7\).
The lower-order interfaces and the remaining sparse constructions
are detailed in Section~\ref{neg:loworders}.

\subsection{Full-history binary differences and common filling}\label{neg:filling}
Put
\[
 \nabla_iX=(X_i-X_{i-1},\ldots,X_{i+n-1}-X_{i+n-2}).
\]
Then \(M\nabla_{i+1}X=\nabla_iX+(\Delta_iX)e_1\).
For legal central streams \(r,s\) with \(r_i-s_i=\Delta_iD^*\)
and \(D^*=0\) on \([t_0-1,t_0+n-1]\), their actual label
difference at depth \(i-t_0\) is \(\nabla_iD^*\).
If \(D^*\) is bounded, telescoping gives
\[
 \sum_{i=t_0}^{m-1}H^{i-t_0}(r_i-s_i)\pi e_1
 =H^{m-t_0}\pi\nabla_mD^*\longrightarrow0 .
\]
Hence these two actual central sources represent the same point.
An eventual width of two makes them distinct and unsafe.

Conversely, every actual difference determines such a cumulative
history, uniquely up to an additive constant, and obeys
\[
 \rho_j=\sum_{t=j}^n w_t\beta^{j-1-t},\qquad
 \sum_j\rho_j=1,\qquad
 \left|\sum_{j=1}^n\rho_jX_{i+j}-X_i\right|<1.
 \tag{N1}\label{neg:rho}
\]
Indeed the last expression is the strict difference of the two
actual half-open strip heights. We have \(\rho_j>0\),
\(\rho_n=1/\beta\), and if \(w_j>0\) then
\(\rho_j\ge1/\beta\). Integrality shows that \(X_i\) lies in
the closed interval between the extremes of the next \(n\) terms.
Thus successive \(n\)-window intervals are nested and nondecreasing,
and deletion of the first position of an \((n+1)\)-window does
not change its extremes. A legal period realized by true addresses
also satisfies \eqref{neg:rho}.

An arbitrary different actual central safe neighbour \(v\) of a
reference \(r\) can be written
\[
 v=r-\Delta E,\qquad E_i\in\{0,1\},\qquad
 E|_{[t_0-1,t_0+n-1]}\equiv c\in\{0,1\}.
 \tag{N2}\label{neg:mask}
\]
This is a restriction on its full history, because the eventual
width one bounds all early values. A final constant history implies
equal late labels, and original parents then imply the same source.
Thus a different source has both values in every sufficiently late
\(n\)-window. At actual digit positions,
\[
 \begin{split}
 r_i=0,\ E_i=0&\implies E_{i-1}=E_{i+j}=0\quad(w_j>0),\\
 r_i=a,\ E_i=1&\implies E_{i-1}=E_{i+j}=1\quad(w_j>0).
 \end{split}
 \tag{N3}\label{neg:propagation}
\]
These follow from \(0\le v_i\le a\).
Complementation gives corresponding rules for \(v=s+\Delta E\).
For \(r-s=\Delta D^*\), with both extremes of \([-1,1]\) attained,
a common safe neighbour is necessarily
\[
 v=s+\Delta E,\quad E_i\in\{0,1\},\quad
 D_i^*-E_i\in\{-1,0\}.
 \tag{N4}\label{neg:commonmask}
\]
Indeed the latter difference has width one and the two extreme
values of \(D^*\) force its interval to equal \([-1,0]\).
Consequently actual positive extremes force \(E=1\), and
negative extremes force \(E=0\).

\paragraph{Cutting a period.}
Let \(D\) be a legal three-valued period, with
\(D_{k-1}=0\) or \(D_{k-1}\ne D_k\). Set \(D_i^*=0\) for
\(i<k\) and retain \(D\) subsequently. The pure tails
beginning at \(k\) remain legal. Only the digit at \(k\) can
change. If \(D_k=1\), the old predecessor was zero or negative;
the new \(\Delta_kD^*\le0\) has no larger magnitude.
Use sign reversal for the negative case. If \(D_k=0\), it
suffices to consider changing its predecessor from negative to zero.
The negative part decreases. If the positive part enters letter \(h\),
the preceding \(h-1\) positive equalities imply
\(D_{k+1},\ldots,D_{k+h-1}\le0\).
One has \(h<n\), since otherwise the window at \(k\) lacks
a positive extreme. The new positive digit is at most
\(\sum_{j=h}^nw_j=b_h\); equality is legal.

\paragraph{Maximum common filling.}
For a head position \(i<k\) put
\[
 P_i=\sum_{i+j\ge k,\ D_{i+j}=1}w_j,\quad
 Q_i=\sum_{i+j\ge k,\ D_{i+j}=-1}w_j,\quad L_i=P_i-Q_i .
\]
Default head digits are \(L_i^+,(-L_i)^+\). Suppose a default
row \(l<k\) strictly resets both streams for every reverse reading
crossing it. For \(k-n\le u<l\), read downwards from \(l-1\)
to \(u\) and choose the same largest permissible addition
\[
 d_i=\min\{b_{h_r(i)}-L_i^+,\ b_{h_s(i)}-(-L_i)^+\},
 \qquad
 (r_i,s_i)=(L_i^++d_i,(-L_i)^++d_i).
 \tag{N5}\label{neg:maxfill}
\]
Here \(h_r,h_s\) are the actual incoming letters.
The incoming indices are at most \(l-i<k-i\le n\);
\(|L_i|\le b_{k-i}\), so the addition is nonnegative and
equality never occurs at terminal letter \(n\).
Below \(u\) the defaults are legal by the same bound.
Reading from an intervening position with letter 1 can only widen
the allowed threshold and cannot give larger later letter indices.

\emph{Filling lemma.} If an actual competitor satisfies \(v_i\ge
r_i,s_i\) throughout these rows, and strictly exceeds each anchor at
least once (possibly at the same row), then \(b_{l-u}=a\).
For each row at least one anchor reaches its own threshold, so
\(v_i\ge b_{l-i}\). Reading \(v\) from \(l-1\) forces
equality at each row. Let \(p=\min\{j:w_j>0\}\); then
\(b_1=\cdots=b_p=a\). In the read order \(t=l-i\),
if an anchor is first strictly exceeded at \(t_0\), it resets
there. For \(t_0\le p\), at \(p+1\) the anchor digit is at most
\(b_{p+1}<a\), while its incoming letter is at most \(p\);
it strictly resets and continues to do so. For \(t_0>p\), the
same persistence begins at \(t_0\). If \(l-u\ge p+1\),
both anchors are strictly below their own thresholds at the last
row, contradicting \eqref{neg:maxfill}. The same argument applies
when the reset is at \(l=k\) and the fill has length less than
\(n\), provided that any following default row is separately
checked for forbidden terminal equality. In every application the
anchor head is fixed before any competitor is considered.

\subsection{The no-hole case: shortest paths}\label{neg:shortpath}
Assume
\[
 w_d+w_{n-d}>0\quad(2\le d\le n-2).
 \tag{N6}\label{neg:nohole}
\]
Among legal three-valued periods \(D=1_A-1_B\), both signs
present in each \(n\)-window, minimize lexicographically
\((\bar r,\overline{1_A+1_B})\), for \(r=(\Delta D)^+\).
Finite reverse-reading memory and the window condition give
a finite block graph. A closed walk's mean vector is a convex
combination of mean vectors of its simple cycles, so these
successive minima are attained. The first equals the full-width
minimum \(T\). Rotation, repetition, and exchanging signs
preserve both objectives.

\emph{Claim.} At any phase of any minimizer, for any two actual
central anchors with these pure late tails, connectivity in the
complete stable graph implies a common central safe neighbour.
The cumulative difference of the late streams agrees with \(D\)
up to a constant, since a periodic solution of \(\Delta Z=0\)
is constant: a maximal value forces its unit predecessor maximal.
All further computations take place on the common late period.
Every unsafe pair has disjoint positive digit supports by the
full-width minimum. Every safe edge is a binary periodic difference
with both values in each \(n\)-window.
Write
\[
 L=\{-1,0\}\cup\{j:w_j>0\}.
\]
At any row, a binary difference \(E\) has \(\Delta_iE=0\)
if and only if \(E\) is constant on \(i+L\).
By \eqref{neg:nohole},
\([-(n-2),n-2]\subset L-L\):
use \(-1,0\) for distance one, and for distance \(d\) use
either \(d,0\) or \(n,n-d\). Therefore any row intersects a
row centred in any set meeting every \(n\)-window; use a centre
in \([i-1,i+n-2]\).

A shortest path of at least four edges is impossible. Let \(E,F\)
be its first and last edge differences. All four cross-pairs
between the two edges are unsafe, so on every row at least one
of the bits is constant (otherwise each pair has a positive digit,
contradicting disjointness). Thus both bits cannot change on two
positions at distance at most \(n-2\). Take an adjacent change
\(t-1,t\) of \(E\). Every position in
\([t-(n-2),t-1+(n-2)]\) has an \(E\)-value differing from
one of these two and is within \(n-2\) of both. This forces
constant \(F\) on an interval of \(2(n-2)\ge n\) positions,
a contradiction.

Suppose the shortest path has three edges, \(r,v,u,s\).
Take its bits \(E,G,F\) so that
\[
 \Delta E=r-v,\quad\Delta G=v-u,\quad\Delta F=u-s,
 \qquad E+G+F=D+c .
\]
The constant \(c\) is 1 or 2, since both extremes of \(D\)
occur. Reverse the path and use the complementary bits if necessary,
so \(c=1\). On \(B\) all bits vanish, on \(A\) exactly two
are one. Let \(X=A\cap\{E=0\}\), \(Y=A\cap\{F=0\}\).
They are disjoint and meet every \(n\)-window: the unsafe
differences \(D-E,D-F\), of the pairs \(v,s\) and \(r,u\),
are within \([-1,1]\), hence must attain both extremes in every
window, and their positive extremes are \(X,Y\), respectively.
For \(x\in X\), \(r_x=E_x=0\) gives
\(0\le\Delta_xE=-v_x\le0\), so the entire row of \(E\) is zero.
For \(b\in B\), \(F_b=s_b=0\). If \(r_b>0\),
unsafety of \(r,u\) gives \(u_b=0\), hence \(\Delta_bF=0\);
if \(r_b=0\), then \(\Delta_bD=0\) at a negative extreme,
so the entire row consists of negative extremes. In either case
the row of \(F\) is zero.

Three consequences of row intersection are:
\begin{enumerate}
\item At \(s_i>0\), unsafety gives \(r_i=v_i=0\),
so the \(E\)-row is constant and intersects a zero \(X\)-row;
it is zero.
\item If \(F_i=1\) then \(s_i>0\), for otherwise
\(0\ge\Delta_iF=u_i\ge0\) would give a constant-one row
intersecting a zero \(B\)-row.
\item At \(y\in Y\), \(E_y=1\); by (1), \(s_y=0\),
and \(r_y=0\) too. Thus its whole \(D\)-row consists of
positive extremes.
\end{enumerate}
If \(D_i=0,F_i=1\), then \(E_i=G_i=0\). By (2),
\(s_i>0\), hence \(v_i=0\), and by (1) its \(E\)-row
vanishes. Also \(0\le\Delta_iG=-u_i\le0\), so its
\(G\)-row vanishes. Thus \(D=E+G+F-1\le0\) on this
row, contrary to its intersection with a \(Y\)-row.
Consequently the ones of \(F\) lie only in \(A\).
Now \(D-F=1_Y-1_B\) is a legal three-valued period with both
extremes in each window; its pure streams are \(r,u\),
by positivity disjointness, and its mass is \(T\).
Since the nonempty \(X\subset A\setminus Y\), its extreme
density is strictly smaller, a contradiction. This proves the claim.

\subsection{The no-hole case: one common head}\label{neg:noholehead}
Suppose all complete stable central graphs are connected and choose
a minimizer as above. Let \(p=\min\{j:w_j>0\}\le n-2\).
Call \(l\) cuttable when \(D_l=0\) or
\(D_{l+1}\ne D_l\). Put \(k=l+1\), retain \(D\) from
\(k\) on and zero its earlier values, denoting the result \(D^*\).
At \(i\ge k\) use \(R=(\Delta D^*)^+\),
\(U=(-\Delta D^*)^+\). Start the head at \(k-n\), so its
initial window through \(l\) is zero. At \(l\) keep the pure
digits. Consider:
\begin{enumerate}
\item the positive-weight forward steps of \(l\) see both extremes;
\item \(z=l+n\) is a zero centre and its unit predecessor and
positive-weight forward steps see both extremes.
\end{enumerate}
Each condition forces both extremes in \([l+1,l+n-1]\).
For (2), use the \(n\)-window ending at \(z\).
For (1), a missing sign must equal the nonzero \(D_l\), and its
only occurrence in \([l+1,l+n]\) is at the last position.
The opposite sign occurs at a positive-weight forward step.
Both weights in \eqref{neg:rho} are at least \(1/\beta\),
the former exactly that value, contradicting its strict inequality.

Both streams strictly reset at row \(l\). For \(R\) entering
letter \(e+1\), the previous \(e\) positive equalities imply
\(D_{l+1},\ldots,D_{l+e}\le0\); here \(e\le n-2\).
Thus \(\sum_{j=1}^nw_jD_{l+j}\le b_{e+1}\), strictly so
by the negative target in (1) or the zero last target in (2).
Use the sign reversal for \(U\). Fill all the remaining
\(n-1\) rows \(l-1,\ldots,k-n\) by \eqref{neg:maxfill}.
The legal anchors have a zero initial difference window and bounded
history, so give one actual point with the prescribed minimizing tails.

Any common safe central neighbour has \eqref{neg:commonmask}
with initial constant \(c\). At an unfilled zero centre let
\(P,Q\) denote the total weights (including the unit predecessor)
of its positive and negative targets and \(Z_0\) the weight of
zero targets with \(E=0\). If \(E_i=1\), then
\(v_i=-\min(P,Q)-Z_0\). In (1) this at \(l\) forces
\(c=0\); in (2) it forces \(E_z=0\), and the terminal
step from \(l\) then forces \(c=0\).
With this initial value, on each fill row
\[
 v_i-R_i=Q_i+Z_1,\qquad v_i-U_i=P_i+Z_1
\]
where \(Z_1\) is the weight of zero targets with \(E=1\).
Terminal steps see both extremes in the relevant interval, giving a
strict inequality for each anchor. Since \(n-1>p\), the filling
lemma excludes the competitor. Thus neither condition is possible at
a cuttable position.

In particular a row whose positive-weight forward steps see both
extremes must have \(D_l=D_{l+1}\ne0\). Also the last position
of any same-sign run cannot have an opposite-sign positive-weight
forward target. Indeed its digit bound \(a\) requires a strictly
larger weight of same-sign neighbours than of opposite ones;
the unit predecessor alone cannot outweigh even one opposite weight.
There would have to be a same-sign forward target too, making this
cuttable row mixed.

Let \(f\) be the largest length of a same-sign consecutive
nonzero run. Consider a negative run \([y,e]\) of that length,
and let \(x\) be the last positive extreme before \(y\).
For \(y'\in[y,e]\), \(1\le d=y'-x\le n-1\) by the window
condition. Since \(x\) is a run end, \(w_d=0\).
For \(2\le d\le n-2\) the complementary step is positive:
at \(l=y'-n\), the steps \(+n\), \(+(n-d)\) see opposite
extremes. Hence
\[
 D_{y'-n}=D_{y'-n+1}\ne0 .
 \tag{N7}\label{neg:run}
\]
If \(y-x\ge2,e-x\le n-2\), these equalities give a run of
length \(f+1\). Thus \(y-x=1\) or \(e-x=n-1\), not both
(since all internal weights would vanish).
Suppose \(f\ge2\). In the second case \(y-x\ge2\), and
applying \eqref{neg:run} for \(y'\in[y,e-1]\)
gives a run \([x-f,x-1]\) of length \(f\). It cannot be positive
or it extends through \(x\). Thus \(D_{x-1}=-1\), while
there is no positive target through \(x+n-1=e\); the possible
single terminal weight cannot strictly outweigh the negative
predecessor. This is impossible.
In the first case \(e-x=f\le n-2\). Applying
\eqref{neg:run} for \(y'\in[y+1,e]\) gives a run of length
\(f\) on \([y+1-n,e+1-n]\). Its last position points to \(y\)
by positive step \(n-f\) (by \(w_f=0\)).
It must therefore be negative. Applying the first-case conclusion
again to this run, \(y-n\) is a positive run end, but its terminal
step points to the negative \(y\). This contradicts the run-end
restriction. Thus \(f=1\).

Every position is now cuttable. An opposite-sign distance \(d<n\)
forces \(w_d=0\) by the earlier run end, and \(w_{n-d}=0\)
by the mixed row at the later position minus \(n\).
Hence such distances are only 1 and \(n-1\). There must be
adjacent opposite signs: otherwise leaving a sign and returning
to it costs at least \(2(n-1)>n\), violating the window condition
after its last occurrence before a sign change.
Let \(D_x=1,D_{x+1}=-1\). The negative position sees a positive
predecessor, so it must see total negative forward weight at least
two. Some internal positive step \(j\) points to a negative
extreme at \(x+1+j\). Its distance to \(x\) is necessarily
\(n-1\), so \(w_{n-2}>0,D_{x+n-1}=-1\).
The negative extremes at \(x+1,x+n-1\) exclude positive
extremes at \([x+3,x+n-1]\) and at \(x+2\), respectively.
Thus \(D_{x+n}=1\) by the window condition. The position
\(z=x+2\) is zero (it cannot be negative since \(f=1\)).
It sees an opposite-sign predecessor and a positive target by
step \(n-2\). Therefore \(l=z-n\), which is cuttable,
satisfies condition (2). This contradiction proves the bridge in
the no-hole case.

\subsection{Interior holes: three difference constructions}\label{neg:holes}
From now on we do not use mass minimization or assume a specified
period for an unknown competing source. In \(G=\mathbb Z/n\mathbb Z\)
put
\[
 f_0=0,\quad f_j=w_j+\mathbf1_{j=n-1}\ (1\le j<n),\quad
 S=\{j:f_j>0\},\quad P=S\cup\{0\},\quad L=P\cup(-P).
 \tag{N8}\label{neg:support}
\]
Then \(L\ne G\) expresses an interior symmetric hole.
Always \(-1\in S\) because of the unit predecessor; it is an
actual positive step \(n-1\) only if \(w_{n-1}>0\).
The three constructions below imply a restriction on \(P-P\).

\paragraph{Two actual internal steps.}\label{neg:twosteps}
Suppose \(n\ge5\), and
\[
 2\le d\le n-2,\quad w_d=w_{n-d}=0,\qquad
 2\le j\le n-d,\quad w_jw_{j+d}>0.
 \tag{N9}\label{neg:diffsteps}
\]
The equality \(j+d=n\) is excluded by \(w_{n-d}=0\);
hence \(2\le j\le n-2\). We may also test the complementary
hole before choosing \(d\).
We construct an isolated source and a second source at one point.

Use the \(n\)-period \(D=\mathbf1_0-\mathbf1_d\), cut it to
zero at negative indices, and start digits at \(-n\).
As the former \(D_{-1}=0\), use pure periodic streams
\(r=(\Delta D)^+,s=(-\Delta D)^+\) on nonnegative indices:
\[
 \Delta_iD=f_{-i}-f_{d-i}-aD_i .
\]
In particular \(r_0=s_d=0,r_d=s_0=a\).
All other digits are strictly less than \(a\), since
\(|S|\ge2\). The two digits immediately below a top equality are
\[
 r_{d-1}=(f_{1-d}-f_1)^+,\qquad
 s_{-1\bmod n}=(f_{d+1}-f_1)^+ .
\]
Their positive subscripts lie in \([2,n-1]\) and have
\(f_t<b_2=1+\sum_{h=2}^{n-1}w_h\) (for \(t=n-1\)
use the additional internal weight \(w_j>0\)). Thus the tails
are legal.

On head row \(i=-h,1\le h\le n\), define
\(P_i=w_h,Q_i=w_{h+d}\) with out-of-range weights zero, and
\(L_i=P_i-Q_i\). Use the default pure pairs except at
\[
 r_{-j}=a-(-L_{-j})^+,\qquad s_{-j}=a-L_{-j}^+ .
 \tag{N10}\label{neg:singlefill}
\]
At row \(-1\), \(r\) has just read zero and \(s\) has just
read \(a\); \(r_{-1}<a,s_{-1}\le w_{1+d}<b_2\) both
reset. Before the modified row all defaults are less than \(a\).
After it the digit at row \(-h\) is at most
\(b_h\le b_{h-j+1}\), and the total read length \(n-j+1<n\)
avoids a forbidden terminal equality. Reading from intervening
positions is again legal. The zero initial difference window
\([-n-1,-1]\) and bounded history prove actual equality of the
two physical values; late width two proves distinctness.

Let any different actual safe central neighbour of \(r\) be
\(v=r-\Delta E\) as in \eqref{neg:mask}, with binary full
history initially \(c\). Its mask cannot become constant.
First, every actual position of phase \(d\) has mask zero.
Otherwise phase \(d\) and \(d+S\) become one at all sufficiently
late positions by \eqref{neg:propagation}, and phase 0 cannot
ever have a zero, since \(j+d\in S\cap(d+S)\).
With phase 0 all one, at a late zero-valued centre \(x\ne0,d\)
the neighbours in phase 0 already contribute \(f_{-x}\),
whereas \(r_x=(f_{-x}-f_{d-x})^+\le f_{-x}\).
All other neighbours must be zero, in particular the terminal
step propagates zero forever in its phase. The predecessor shows
that the nonempty eventually zero classes, if any, form
\([1,b]\) with \(b<d\). Set \(x=\max(1,b+1-j)\);
then \(x\in[1,b]\), \(b+1\le x+j\le n-1\), and the
genuine step \(j\) contradicts this propagation. If there are no
zero classes, the mask becomes identically one. Either is impossible.

If \(c=1\), at \eqref{neg:singlefill} the negative target has
mask zero and
\(v_{-j}\ge r_{-j}+Q_{-j}=a+\min(P_{-j},Q_{-j})>a\).
Hence \(c=0\). Suppose some actual phase-zero position has
mask zero. Phases \(0\) and \(S\) are then eventually zero.
Let \(C\) be the set of phases with infinitely many ones; it
is nonempty and avoids \(S\cup\{0\}\).
The fixed head shows \(C\subset(-S)\cup\{d\}\): if
\(x\in[1,n-1]\) is outside the right side, then
\(w_{n-x}=0\); at the unmodified row \(x-n\) there is
no positive target, and its zero digit forces \(E_x=0\).
The periodic digit \(r_x=0\) propagates this along \(+n\).
For any \(y\in-C\) and \(t\in S\), the centre
\(x=-y-t\) sees infinitely many ones by step \(t\)
(the predecessor is valid for \(-1\)). If \(x\notin C\),
its eventual zeros force \(r_x>0\), hence
\(x\in(-S)\cup\{d\}\); if \(x\in C\) use the head
constraint. Including \(y\) itself yields
\[
 P+y\subseteq S\cup\{-d\}.
 \tag{N11}\label{neg:translate}
\]
Both sets have size \(|S|+1\), hence equality. Two distinct
\(y\)'s would stabilize both sets, and therefore their relative
difference \(\{0\}\), impossible. Thus \(C=\{-y\}\).
At any sufficiently late one of this phase, only the terminal
step can contribute a one, so \(v_i\ge r_i+a\) requires
\(r_{-y}=0\). Since \(-y\ne d\), this implies
\(y\in S,f_{d+y}\ge f_y>0\). But \eqref{neg:translate}
would then give \(d\in P\), a contradiction. All actual
phase-zero positions consequently have mask one.

Let \(u=n-j>d\), with \(u+1\le n-1\).
If \(E_u=0\), the phase-zero neighbours contribute
\(f_j\), whereas \(r_u=(f_j-f_{d+j})^+<f_j\).
Thus \(E_u=1\). At \(u+1\) the additional unit predecessor
contributes this one separately from the phase-zero neighbours,
forcing \(E_{u+1}=1\) similarly. All these required targets are
actual nonnegative positions. At the unmodified head row \(1-j\),
the phase-zero targets and the terminal step to \(u+1\)
give \(v_{1-j}\le r_{1-j}-P_{1-j}-1<0\).
This excludes every different actual safe neighbour at the same
point, and proves the construction.

\paragraph{A pair including the first actual step.}\label{neg:firststep}
Suppose \(w_1>0\) and a hole \(d\in[2,n-2]\) satisfies
\(w_{d+1}>0\). If no actual weight in \([2,n-2]\)
is positive, then \(d=n-2,w_{n-1}>0\); see
Section~\ref{neg:sparsefirst}. Otherwise use the above pulse
with its negative phase now \(b=n-d\), start at \(-n\), and
take pure streams on nonnegative indices. The two top digits have
strictly resetting lower neighbours as above, using the additional
internal positive weight; all other digits are less than \(a\).
On row \(-h\) use the default difference \(w_h-w_{b+h}\)
with out-of-range weights zero, except at the adjacent rows
\[
 (r_{-d},s_{-d})=(a-1,a),\quad
 (r_{-d-1},s_{-d-1})=(M_0,M_0-w_{d+1}),\quad
 M_0=\min(a,b_2+w_{d+1}).
 \tag{N12}\label{neg:firstpair}
\]
The former row sees only the negative terminal target of weight 1,
the latter only the positive target of weight \(w_{d+1}\).
At \(-1\) both streams reset
(\(r_{-1}<a,s_{-1}\le w_{b+1}<b_2\)); intervening
defaults are less than \(a\). The first modified row resets
\(r\) and advances \(s\) to letter 2; the second exactly
respects their thresholds. The remaining defaults at \(-h\)
are at most \(b_h\); the read length from the first modified
row is \(n-d+1<n\). The anchors are therefore legal and
give the same point, with late width two.

For \(v=r-\Delta E\), if any actual phase \(b\) has mask one,
\(b+S\) is eventually one. Phase 0 cannot have a zero, since
\(1=b+(d+1)\in S\cap(b+S)\). With phase 0 all one, the
same weight bound \(r_x\le f_{-x}\) makes any eventual zero
class propagate to all other neighbours, and the predecessor gives
only an initial interval \([1,t]\), \(t<b\). The actual
step 1 crosses its endpoint, contradiction. Thus phase \(b\)
is all zero. If the initial mask is one,
\(v_{-d}\ge a\), followed by \(v_{-d-1}\ge M_0>b_2\),
which is illegal. If the initial mask is zero, the proof of
\eqref{neg:translate} applies unchanged with \(b\) in place of
\(d\): both modified head phases, \(b,b-1\), belong to
\((-S)\cup\{b\}\), so the only initial-mask restriction
used in that proof remains true. Hence phase zero is all one.

At \(x=b-1\) the periodic digit
\((f_{d+1}-f_1)^+<f_{d+1}\) forces mask one from its
phase-zero neighbours. If \(x\ge2\), the step 1 from \(x-1\)
forces another one in addition to its phase-zero contributions;
the unmodified row \(x-1-n\) then sees an extra terminal one
and makes \(v<0\). If \(x=1\), choose any actual positive
step \(2\le t\le n-2\), and take \(z=n+1-t\in[3,n-1]\).
Its positive step \(t\) gives the extra one and forces
\(E_z=1\); the unmodified head row \(z-n\) gives the
same impossibility. In both cases all the positive head targets,
if present, are phase-zero ones. This proves the second construction.

\paragraph{The unit predecessor.}
If for some \(2\le g\le n-3\)
\[
 w_g>0,\qquad w_{g+1}=w_{n-1-g}=0 ,
 \tag{N13}\label{neg:A2}
\]
there is again an isolated source and a second source.
Section~\ref{neg:predecessor} proves this without assuming
\(w_{n-1}>0\).

\paragraph{An exact support difference set.}\label{neg:diffset}
If the same parameters have no point with disconnected complete
central graph, then
\[
 P-P=L .
 \tag{N14}\label{neg:PP}
\]
Indeed inclusion from right to left is automatic. If distinct
\(x,y\in S\), with \(1\le x<y<n\), have difference
\(d=y-x\notin L\), it is an interior symmetric hole.
For \(x\ge2\) and both steps genuine use
\eqref{neg:diffsteps}; for \(x=1\) and genuine \(y\) use
the first-step construction. For \(x\ge2,y=n-1,w_{n-1}=0\),
use \eqref{neg:A2} with \(g=x\), since \(g+1=n-d\) and
\(n-1-g=d\). The only remaining case is \(x=1,y=n-1\)
with \(w_{n-1}=0\), so the exceptional missing differences
can only be \(\pm2\).
Here \(1,-1\in S\). Any element of \(L\) between 3
and \(n-3\) can be stepped down to 3 and then 2, contradicting
that exception: for a representative \(t\) use \(t-1\) if
\(t\in S\), and \((-1)-(-t)\) otherwise. These differences
are not the exceptional pair. If no such element exists,
\(S=\{1,-1\}\) in this case, and the first-weight-only
sparse construction excludes it. This proves \eqref{neg:PP}.
Moreover if \(w_1>0\) then \(1,-1\in S\), so
\(t\in L\implies t+1\in L\) by \eqref{neg:PP}, using
\(t-(-1)\) or \(1-(-t)\), according to the sign in \(P\).
Thus \(L=G\). In the remaining case \(w_1=0,L\ne G\),
each missing \(d\) has \((P+d)\cap P=\varnothing\),
so \(2|P|\le n\). This is only a restriction on supports.

\subsection{Classification in the cyclic quotient}\label{neg:quotient}
Suppose \(T=R-R=R\cup(-R)\ne G\), \(-1\in R\),
writing \(R,T\) for the preceding \(P,L\). Define
\[
 H=\{u:T+u=T\},\quad Q=G/H,\quad P'=\bar R,\quad V=\bar T.
\]
Then \(V=P'-P'=P'\cup(-P')\) has trivial translation
stabilizer and \(P'\) generates \(Q\).
If \(u,-u\in P'\), then \(P'+u\subseteq V\) and
\((-P')+u\subseteq V\), forcing \(V+u=V\), hence \(u=0\).
Therefore \(P'\cap(-P')=\{0\}\), and every nonzero quotient
class in \(P'\) lifts to a full coset contained in \(R\);
in the zero class \((R\cap H)\cup-(R\cap H)=H\).
Two (possibly overlapping) quotient structures exhaust all cases:
\begin{enumerate}
\item \(P'=\{0,g,\ldots,kg\}\), where \(g\) generates
\(Q\) and \(1\le k\le\lfloor(|Q|-2)/2\rfloor\);
\(V=\{-kg,\ldots,kg\}\).
\item \(|Q|\) is even, \(Q\setminus V=\{|Q|/2\}\),
and \(P'\setminus\{0\}\) is invariant under
\(u\mapsto |Q|/2-u\).
\end{enumerate}
Here quotient classification is solely a device for selecting
actual steps in the original ordering, not a change in address order.

To prove this, put \(S'=P'\setminus\{0\}\).
On distinct vertices \(a,b\in S'\) direct the edge from
\(a\) to \(b\) if \(b-a\in S'\). This is a tournament.
Its strongly connected components are linearly ordered; let \(C\)
be the first. It generates \(Q\): if \(J=\langle C\rangle\)
and \(s\in S'\setminus J\), repeated subtraction of
elements of \(C\) stays in \(S'\setminus J\), so \(s+J\)
is contained in \(S'\). Existence of such a coset gives
\(J\subseteq S'-S'\subseteq V\) and implies that all of
\(V\) is a union of \(J\)-cosets, contrary to its trivial
stabilizer. Thus \(S'\subset J\) and \(J=Q\).
If \(C=\{g\}\), then \(g\) generates and all other elements
of \(S'\) have their predecessor by \(g\) in \(S'\).
This gives a nonempty initial segment; disjointness from its
negative and \(V\ne Q\) give \(2k+1<|Q|\).
If it misses only one element, that element is the antipode and
reflection in it also preserves the segment.

If \(|C|>1\), for \(x\notin V\) let
\(B_x=\{a\in S':x-a\in S'\}\).
If \(a\in B_x\) and \(a\to b\), then
\(x-b=(x-a)-(b-a)\in V\), but \(x-b\) cannot be zero or
in \(-S'\), since either gives \(x\in V\).
Thus \(b\in B_x\). Any \(B_x\) meeting \(C\) equals \(S'\).
For each \(a\in C\), trivial stabilizer gives some
\(x\in(V+a)\setminus V\). Since \((-P')+a\subset V\),
one has \(a\in B_x\), hence \(x-S'=S'\).
This missing element is unique across all \(a\in C\): another
\(x'\) would give a nonzero period of \(S'\), and of
\(V=(S'-S')\cup S'\cup(-S')\).
Reflection \(u\mapsto a-u\) exchanges \(V,V+a\);
therefore
\[
 (V+a)\setminus V=\{x\},\qquad
 V\setminus(V+a)=\{a-x\}.
\]
For distinct \(a,b\in C\), commute the differences of
translations in \((\tau_a-I)1_V=\delta_x-\delta_{a-x}\).
This gives
\(\delta_{x+b}+\delta_{a-x}=\delta_{x+a}+\delta_{b-x}\),
so \(2x=0\) because \(a\ne b\).
The nonzero \(x\) is the unique antipode.
Now \(V\cup\{x\}\) is invariant under translation by each
\(a\in C\), so equals \(Q\). Also \(x-S'=S'\) gives
the asserted reflection. This proves the classification.

\subsection{The two-step pulse in original coordinates}\label{neg:pulse}
Return to \eqref{neg:support} and assume
\(w_1=0,P-P=L\ne G\). Let \(H\) be the stabilizer of
\(L\), \(h=|H|,q=n/h\), and use bars for quotient classes.
Choose actual positive steps \(s,t\), possibly equal, such that
\[
 \begin{gathered}
 2\le s\le n-1,\quad 2\le t\le n-2,\quad w_sw_t>0,\quad
 \bar s,\bar t\ne0,\quad d=(s+t)\bmod n\notin L,\\
 b=n-s,\quad c=s+t,\quad
 c\ge b+2\quad\text{or}\quad (b\ge c+2,\ w_{b-c}=0).
 \end{gathered}
 \tag{N15}\label{neg:pulsecond}
\]
The position \(b\) is not a threshold \(b_j\).
We prove the required isolated source construction under these
conditions; below we select such steps or give explicit alternatives.

Set
\[
 A=\{t\}\cup\{c+rn:r\ge0\},\quad
 B=\{b\}\cup\{n+rn:r\ge0\},\quad D=1_A-1_B.
\]
Start at \(1-n\), with zero initial window \([-n,0]\).
For \(i\ge1\) use \(R=(\Delta D)^+,U=(-\Delta D)^+\),
adding \(w_s-1\) to both at \(b\).
Here \(2\le d\le n-2\), the negative of either step is
outside \(P\) by quotient disjointness, and \(d+s\notin P\)
because \(d\notin P-P\). The positions in each column have
initial gap \(s\), then gaps \(n\). No opposite-sign pair
is adjacent or joined by an actual positive step: the periodic
columns and \(t,b\) have differences modulo \(n\) equal to
\(\pm d\); the step from \(t\) to \(n\) would be
\(n-t\notin P\), and from \(b\) towards the positive
periodic column would have class \(d+s\notin P\).
The extra possibility \(c<b\) is excluded by \eqref{neg:pulsecond},
which also prevents adjacency, together with \(c+n-b\ge2\).
Hence
\[
 (R_t,U_t)=(0,a+1-w_s),\quad (R_b,U_b)=(a,w_s-1),
\]
and the subsequent extrema have digit pairs \((0,a),(a,0)\).

Every nonextreme position \(i\ge1\) has both digits below \(a\).
For the weight directed at either column: if neither the predecessor
nor \(+n\) hits, the total is at most \(a-1\).
If the predecessor hits, there can be at most one further hit by
step \(s-1\) or \(n-1\); the missing weights include
\(w_s,w_n\) or \(w_t,w_n\), respectively, so including the
predecessor still gives at most \(a-1\).
A terminal hit can only be \(i=c-n>0\) at the first positive
periodic position \(c\); then the possible step to \(t\)
is \(n-s\) of zero weight, so the total positive weight is 1.
Since \(b_2=a\) (\(w_1=0\)), \(a\ge2\), and extremes
are nonadjacent, the tails obey reverse-reading legality.

Row 0 sees just the weighted targets \(t,n\):
\(w_b=0\) and, if \(c\le n\), \(w_c=0\).
Use \((R_0,U_0)=(w_t-1,0)\), strictly resetting both.
Fill the remaining \(n-1\) head rows by \eqref{neg:maxfill}
on their actual default differences. The default bound
\(b_{1-i}\) and incoming indices at most \(-i<n\)
ensure legal reads, including any read starting within the head.
Bounded difference and the zero window prove actual equality of
the physical points, with distinctness from late width two.

\paragraph{All actual competing masks.}\label{neg:pulsemask}
Let a different actual safe neighbour satisfy
\(v=R-\Delta E\) with binary full history initially
\(e\in\{0,1\}\) on \([-n,0]\). On the late tail
move the phase origin to \(c\), put \(z=-d\bmod n\).
Then
\[
 R(0)=0,\quad R(z)=a,\quad
 R(x)=(f_{-x}-f_{z-x})^+\quad(x\notin\{0,z\}).
 \tag{N16}\label{neg:phase}
\]
Both propagation rules \eqref{neg:propagation} include
the terminal step.

Every actual positive periodic position has mask one.
Otherwise phases 0 and \(S\) become eventually zero and
every phase outside \(-S\), other than \(z\), has
zero reference digit and can propagate onward. This reaches all
of \(G\setminus(-S)\) without using \(z\) as a zero centre:
in the zero quotient class the required phases already belong
to \(P\); if the quotient misses only the antipode, the classes
\(\bar s,\bar t\) are wholly zero, and their sum reaches the
missing class. For an initial segment \(\{0,g,\ldots,kg\}\),
the first \(k\) classes are wholly zero; propagate by \(g\)
through the remaining classes up to \((q-k-1)g\),
using step \(2g\) from the preceding second class if necessary
to jump over the class containing \(z\) when \(k\ge2\).
For \(k=1\), \(\bar z=-2g=(q-2)g\) is the last required
class and need not be a propagation centre. These uses of quotient
classes are legitimate because every nonzero support class is full.
If \(C\) is the set of phases with infinitely many ones,
it is nonempty, in \(-S\), and avoids \(z\). For \(y\in-C\)
and \(j\in S\), the centre at \(x=-y-j\) sees infinitely
many ones by the designated step. If \(x\notin C\),
its eventual zeros force \(R(x)>0\); otherwise use
\(C\subseteq-S\). Thus \(x\in(-S)\cup\{z\}\),
and \(P+y=S\cup\{-z\}\) follows by equal cardinalities.
As in \eqref{neg:translate}, there can be only one such \(y\).
Since \(z\notin P\), this equality shows \(z+y\notin S\),
so \(R(-y)=f_y>0\). At a sufficiently late one of this sole
phase, only \(+n\) can contribute a one, and \(v_i>a\).
This contradiction proves the claim for every actual positive
periodic position, not just eventual phases.

Every actual negative periodic position has mask zero.
If one has mask one, phase \(z\) becomes eventually one.
All phase-zero neighbours are one; at any sufficiently late
zero-valued centre \(x\ne0,z\), they contribute \(f_{-x}\)
already, while \(R(x)\le f_{-x}\). All other neighbours are
therefore zero, and the terminal step makes that phase eventually
zero. Each phase becomes constant. If there are zero classes,
the unit predecessor forces an initial interval \([1,y]\)
with \(y<z\) in representatives \(1,\ldots,n-1\).
The actual step \(t\) from \(\max(1,y+1-t)\) crosses its
endpoint to a nonzero one phase, a contradiction; otherwise the
mask is eventually one. Therefore all actual negative periodic
positions have mask zero. In particular \(E_c=1,E_n=0\).
At \(t\), step \(s\) points to \(c\) while \(R_t=0\),
so \(E_t=1\). At \(b\), step \(s\) points to \(n\)
while \(R_b=a\), so \(E_b=0\).

If \(e=0\), row 0 gives \(v_0\le w_t-1-w_t<0\).
If \(e=1\), at each filled row \(i<0\)
\[
 v_i-R_i\ge\sum_{j:i+j\in B}w_j,qquad
 v_i-U_i\ge\sum_{j:i+j\in A}w_j .
\]
The inequalities follow by the initial-one mask and the proved
values at actual extrema; they are strict at \(b-n,t-n\),
respectively. The filling length \(n-1\) exceeds
\(\min\{j:w_j>0\}\le t\le n-2\), so the filling lemma
excludes this competitor. Thus \(R\) is isolated in the
complete central graph, and \(U\) is a distinct source.

\subsection{A single added positive position}\label{neg:extra}
Assume \(w_1=0,P-P=L\ne G\), with trivial stabilizer, and
suppose
\[
 4\le d\le n-2,\quad d\notin L,\quad w_{d-1}=w_{n-2}=0,
 \quad w_{d-2}w_{n-d+1}>0 .
 \tag{N17}\label{neg:extracond}
\]
Take \(A=\{1\}\cup\{kn:k\ge0\}\),
\(B=\{d+kn:k\ge0\}\), \(D=1_A-1_B\).
Start pure streams at \(-n\) with zero initial window.
Before adding the extra positive position 1 the nonnegative digits
are periodic, with pairs \((0,a),(a,0)\) at phases 0 and
\(d\), and all others below \(a\) (there is a positive
weight besides the predecessor class). The addition can only
change digits 1 and 2 among the nonnegative positions,
because \(w_1=0\). The actual pairs are
\[
 (R_0,U_0)=(0,a),\quad (R_1,U_1)=(0,a-w_{n-1}),\quad
 (R_2,U_2)=(0,w_{d-2}-1).
\]
At 1 the positive predecessor and positive step \(n-1\)
support the centre without a negative target; at 2 the negative
weight \(w_{d-2}\) is offset by one positive predecessor.
Only at 1 and 0 can top equalities be adjacent, and \(b_2=a\).
For head row \(-j\) put \(P_j=w_j+w_{j+1}\),
\(Q_j=w_{j+d}\), out-of-range weights zero.
With \(u=n-d\), modify just
\[
 R_{-u}=a,\qquad U_{-u}=a+1-w_{u+1}.
\]
This common fill is correct since \(w_u=0,w_{u+1}>0,Q_u=1\).
Row \(-1\) strictly resets both even after two equalities,
because \(R_{-1}\le w_2<a\) and
\(U_{-1}\le w_{d+1}<b_3=a-w_2\).
Before the modified row the defaults are below \(a\);
after it at row \(-j\) they are at most \(b_j\), adequate
since the incoming letter is at most \(j-u+1<n\).
The zero initial window and bounded history again give distinct
central sources at the same point.

For any different safe neighbour the full binary mask has the
late phase digits \eqref{neg:phase} with positive phase 0,
negative phase \(z=d\). Every actual positive periodic
position has digit zero, every negative periodic position digit
\(a\). The argument in Section~\ref{neg:pulsemask} applies:
in the antipode case the reflection gives two support steps
reaching the missing class; in the initial-segment case the length
\(k\ge2\) (there is a genuine positive weight beyond the
predecessor class) permits bypassing the missing phase by \(2g\).
For the eventual zero interval in the negative-phase argument use
any actual step in \([2,n-2]\). Consequently
\(E_{kn}=1,E_{d+kn}=0\) at all the actual indicated positions.
The zero digits at 1 and 2 then give \(E_1=E_2=1\) by
predecessor propagation. If the initial mask is zero, default
head row \(2-n\) sees all its positive targets and the extra
terminal one, giving \(v_{2-n}\le R_{2-n}-P_{n-2}-1<0\).
If it is one, row \(-u\) has \(v_{-u}\ge a+1\)
because its terminal step sees \(E_d=0\). Both are impossible.

\subsection{Selecting genuine steps in every quotient case}\label{neg:selection}
Suppose there is an interior symmetric hole and no disconnected
complete graph. We obtained \(w_1=0,P-P=L\ne G\).
Let \(h=|H|,q=n/h,b=n-s,c=s+t\).

If \(h\ge2\), choose two nonzero classes in \(\bar P\)
whose sum is missing: \(g,kg\) for an initial segment or
two reflection partners in the antipode case.
They have full support cosets, \(q\ge4\), and
\(1\notin\bar P\) by disjointness and \(-1\in\bar P\).
If one chosen class is not \(-1\), take its largest representative
as \(s\), the other's least positive representative as \(t\).
Then \(n/2<s\le n-2\), \(2\le t\le q-1\le n-2\)
and \(c-b=t+2s-n\ge2\), so both are genuine steps satisfying
\eqref{neg:pulsecond}. If both are \(-1\), take
\(s=t=(h-1)q-1\) in \([2,n-2]\).
Then \(c-b=(2h-3)q-3\ge2\): for \(h=2\) the
high-order range gives \(q\ge5\), for \(h\ge3\) use
\(q\ge4\).

If \(h=1\) and only the antipode is missing, write \(n=2N\),
\(N\ge5\). If \(w_2>0\), then \(2\in S,n-2\notin S\).
Reflection gives \(N-2,N+1\in S\) (the latter from \(n-1\));
hence \(N-1\notin S\). Use \eqref{neg:extracond} with
\(d=N\). If \(w_2=0\), then \(n-2\in S\) and
reflection gives \(N+2\in S\).
Choose \(s=N+2,t=2N-2\); both are genuine, their sum
has missing class \(N\), and \(t+2s-n\ge2\).
Lower-order exceptions are treated below.

Finally let \(h=1,P=\{0,g,\ldots,kg\}\), not missing
only an antipode. Then \(n\ge2k+3\).
Write \(rg=-1\bmod n\), \(1\le r\le k\).
For \(k=1\) use the diagonal sparse case; for \(k=2\),
if \(g=-1\) the only possible positive weights are
\(n-2,n-1,n\), with \(w_{n-2}>0\), covered by
Section~\ref{neg:sparsetail}; otherwise
\(2g=-1\), \(n\) odd, \(g=(n-1)/2\), covered by
Section~\ref{neg:resonance}.
Both permit \(w_{n-1}=0\).

For \(k\ge3\), choose
\[
 s=[ig]_n,\qquad t=[(k+1-i)g]_n,
 \qquad 1\le i\le k,\ i\ne r,\ k+1-i\ne r .
 \tag{N18}\label{neg:pick}
\]
These representatives are in \([2,n-2]\), genuine, with
sum class \((k+1)g\notin L\). If \(r=1\) take \(i=2\),
giving \(s=n-2\). Otherwise write \(rg=un-1\), with
\(\gcd(u,r)=\gcd(n,r)=1\); for \(1\le i<r\),
\[
 [ig]_n=\frac{[ui]_r n-i}{r}.
\]
Whenever \([ui]_r>r/2\), this exceeds \(n/2\) since
\(i<r<n/2\); thus \(c-b\ge2\). There are
\(\lfloor(r-1)/2\rfloor\) such indices and at most one
is excluded by \(k+1-i=r\), settling \(r\ge5\).
For \(r=2\), choose \(i=1\), so \(s=(n-1)/2\).
If \(t=2\), then \(k\equiv-4\pmod n\), hence \(k=n-4\),
contrary to \(n\ge2k+3,n\ge10\); therefore \(t\ge3\).
For \(r=3\), only exclusion of the unique strict-half candidate
needs attention. If \(u=2\), exclusion of \(i=1\)
gives \(k=3\); choose \(i=2\), with \(s=t=(n-2)/3\).
If \(u=1\), exclusion of \(i=2\) gives \(k=4\);
choose \(i=1\), with \(s=(n-1)/3,t=(n-4)/3\).
In both, \(b-c=2\). The corresponding congruences and high-order
range are \(n\equiv2\pmod3,n\ge11\) and
\(n\equiv1\pmod3,n\ge13\); listing the segment gives minimum
representatives \((n-2)/3,(n-4)/3\), respectively, each at
least three, so \(w_2=0\) as required by the second alternative
of \eqref{neg:pulsecond}.
For \(r=4\), the unique strict-half candidate is 1 or 3.
If excluded, \(k=4\) or 6; choose \(i=2\) with
\(s=(n-1)/2\). If \(t\ge3\) we are done; if \(t=2\),
then \(k-1\equiv-8\pmod n\), so \(n=k+7\), leaving
only \(k=4,n=11\) by \(n\ge2k+3\).
Here \(S=\{2,5,8,10\}\); take \(d=4\) in
\eqref{neg:extracond}, since 4,7 are missing,
\(w_3=w_9=0,w_2w_8>0\), without a hypothesis on \(w_{10}\).

Every quotient case thus returns to actual steps or an explicit
sparse construction. This contradicts the assumption of no
disconnected graph. Together with the no-hole argument and the
low-order endpoints this proves the negative bridge. Notice that
the no-hole proof controls all possible detours via shortest paths,
then uses one fixed legal head to exclude all common neighbours,
whereas the hole proof directly excludes all different actual
infinite safe neighbours of one source. Neither proof requires a
correspondence of other sources after replacing a head.

\section{Compressed signed graph}\label{sec:graph}

A valid window is \(w=(w_0,\ldots,w_n)\in\{-1,0,1\}^{n+1}\) whose two length-\(n\) subwindows contain both extrema. Let \(r_+(w)\) be the number of initial entries of \(w_1,\ldots,w_n\) before its first \(+1\), and define \(r_-(w)\) analogously. The graph vertices are \((w,m)\) with

\[
m=0,\quad1\le m\le r_+(w),\quad\text{or}\quad-r_-(w)\le m\le-1.
\tag{10}
\]

Mark zero means both streams are ready at high letter \(1\). A positive mark means positive high letter \(m+1\) and negative letter \(1\); a negative mark means the converse at letter \(1-m\).

Choose \(x\in\{-1,0,1\}\), require \(w'=(x,w_0,\ldots,w_{n-1})\) valid, and compute

\[
\delta=x+w_n-(b_1+1)w_0+\sum_{j=1}^{n-1}g_jw_j.
\tag{11}
\]

If \(\delta=0\), the next mark is zero. Otherwise put \(s=\operatorname{sign}(\delta)\), \(h=1+\max(sm,0)\), \(d=|\delta|\). Reject if \(d>b_h\), or if \(d=b_h\) and \(h=n\). If \(d<b_h\), the next mark is zero; if \(d=b_h\) and \(h<n\), it is \(sh\). These integer rules define \(\mathcal G_n(g)\).

\textbf{Lemma 2.} This graph has a directed cycle exactly when an admissible periodic word exists.

\textbf{Proof.} At least one pure digit is zero at each step, so at most one high letter exceeds one. A center \(D_i=1\) forces \(\Delta_iD\le0\), since \(\sum g_j=b_1-1\); the reflected assertion holds at \(-1\). A positive high letter \(h>1\) requires \(h-1\) positive equalities in the previously read positions, whose centers therefore avoid \(+1\). These are exactly the restrictions (10), and updates preserve them. A legal word supplies arbitrarily long paths and hence a cycle. Conversely overlapping windows of a cycle determine a periodic word. Its recurrent marks give legal reads. Replacing an initial high letter by \(1\) enlarges the legal language under monotonicity of \(b\), so (2) holds from every phase. \(\square\)

\section{Exact state count, nilpotence, and certificates}

Write \(m=n-1\) only in this paragraph. There are \(C_n=9\,3^m-16\,2^m+7\) valid windows: if the middle \(m\) entries contain both extrema the endpoints have nine choices; if they contain exactly one extreme both endpoints must be the other extreme; if they contain neither no completion is possible. For \(1\le k\le m\), inclusion-exclusion gives

\[
\#\{w:r_+(w)\ge k\}=9\,2^k3^{m-k}-8\,2^m-8\,2^{m-k}+7.
\]

Summing gives \(\sum_wr_+(w)=18\,3^m-(8m+26)2^m+7m+8\). Reflection gives the same sum for \(r_-\). Thus \(|V_n|=\sum_w(1+r_+(w)+r_-(w))=P_n\). A simple cycle has length at most \(P_n\), proving the improved bound. It changes the historical \(O(n3^n)\) bound to \(O(3^n)\); no optimality is claimed.

\begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
Order & New bound \(P_n\) & Previous bound \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
5 & 1,612 & 6,561 \\
6 & 6,292 & 24,057 \\
7 & 22,416 & 85,293 \\
8 & 75,496 & 295,245 \\
9 & 245,204 & 1,003,833 \\
10 & 777,340 & 3,365,793 \\
\end{longtable}

Let \(A_n(g)\) be the nonnegative integer adjacency matrix. Finite graph theory gives

\[
\neg U(b)\iff A_n(g)^{P_n}=0
\iff\exists\rho:V_n\to\{1,\ldots,P_n\}\ \forall(v\to w),\ \rho(v)>\rho(w).
\tag{12}
\]

On an acyclic graph take one plus the longest outgoing path length. A cycle forbids a decreasing rank and prevents nilpotence. Equivalently, \(\det(I-tA_n(g))\equiv1\). The low-order comparison below completes (5). Consequently (5) and (12) give

\[
K_b\cong\overline B^{n-1}\iff b\in\mathcal E\ \text{or}\ A_n(g)^{P_n}=0.
\tag{13}
\]

There are at most \(3P_n\) proposed edges. One evaluation uses \(O(n)\) integer operations on numbers of bit length \(O(\log(b_1+1)+\log n)\). Fixed order gives a decision procedure polynomial in coefficient bit length; dependence on order remains exponential. For a decision one may iteratively remove states without a surviving successor; no matrix powering is needed.

Negative certificates are explicit words checked by (1)--(2). Positive certificates rank \textbf{every} template state and verify every enabled edge. A negative word certifies unsafe contact. Its conversion to a genuine singular point uses the complete-source theorem and may change the point.

\paragraph{Completion of Theorem 1 in orders at least five.}
Section~\ref{sec:occ} gives the equivalence between unsafe contact and an admissible periodic word. Sections~\ref{sec:geom} and~\ref{app:global} identify the tile as an intrinsic closed ball when no such word exists. Sections~\ref{neg:mass} and~\ref{neg:main}, with the explicit constructions in Appendix~\ref{neg:sparse}, give a disconnected complete central source graph at another point if necessary; the local obstruction of Section~\ref{sec:geom} rules out a manifold-with-boundary point there. Lemma 2 and the exact state count reduce the periodic-word test to periods at most \(P_n\). This proves (4); the low-order comparison below proves (5).

\section{A direct symmetric-hole obstruction}

\textbf{Lemma 3.} If \(n\ge4\) and \(g_d=g_{n-d}=0\) for some \(2\le d\le n-2\), the \(n\)-periodic word \(D=\delta_0-\delta_d\) is admissible.

\textbf{Proof.} Put \(f_j=g_j+\mathbf1_{j=n-1}\) and \(a=b_1\), so \(\sum f_j=a\). On an \(n\)-periodic word,

\[
\Delta_iD=-aD_i+\sum_{j=1}^{n-1}f_jD_{i+j}.
\]

The extrema have digits \(a\) in opposite streams. If \(f\) is not concentrated at \(n-1\), all other absolute digits are strictly less than \(a\): they are differences of weights and \(f_{n-1}\ge1\). The next digit after either equality in backward order is bounded by \(\max(0,f_{d+1}-f_1)\) or \(\max(0,f_{n-d+1}-f_1)\), strictly less than \(b_2=a-g_1\). If the target index is not \(n-1\), the mandatory weight there supplies strictness. If it is \(n-1\), either \(g_1>0\) or another positive weight supplies strictness. Every equality resets next. If all weight is at \(n-1\), then \(\Delta_iD=a(D_{i-1}-D_i)\). Each stream has two digits \(a\), with consecutive runs of length at most two. Since \(b_1=\cdots=b_{n-1}=a\) and \(n\ge4\), a zero resets before terminal equality. Every \(n\)-window contains both extrema. \(\square\)

For \(n\ge5\), the full criterion yields

\[
g_d+g_{n-d}>0\quad(2\le d\le n-2),\qquad
b_2\ge\lfloor n/2\rfloor,\quad n\le2b_2+1.
\tag{14}
\]

There must be at least \(\lfloor(n-2)/2\rfloor\) strict internal descents, each costing one in \(b_2-1\). Increasing only \(b_1\) cannot remove this obstruction. These are necessary conditions, not a substitute for the full criterion.

\section{Seven-value signatures and sharp ray stabilization}

The signed comparison below shows that admissibility of every fixed word, hence \(U\), is determined by

\[
\chi(g)=\bigl(\operatorname{clip}_{[-3,3]}(\varepsilon\cdot g)\bigr)
_{\varepsilon\in\{-1,0,1\}^{n-1}}.
\tag{15}
\]

Its subtle endpoint compares a constant \(3\) with linear values \(-3\) and less than \(-3\). These give equality and strict inequality, but equality forces the next relevant digit to be zero. Both full words pass. This does not assert that all intermediate reading states coincide. At a zero center only individual gap values \(0\), \(1\), and at least \(2\) are needed. Here is the calculation. Test the positive digit at index \(i\) after \(h-1\) consecutive equalities in the reverse read. Their centers \(D_{i+j}\) for \(1\le j<h\) cannot be positive. A center \(+1\) gives an immediate zero digit. At a center \(-1\) the comparison with \(b_h\) has signed difference \[
1+D_{i-1}+D_{i+n}+\sum_{j<h}(1+D_{i+j})g_j
                         +\sum_{j\ge h}D_{i+j}g_j ,
\] where in both sums \(1\le j<n\). Its coefficient vector is ternary. Only constant \(3\) can leave the distinction between a zero and a negative answer unresolved by clipping. In that case \(D_{i-1}=D_{i+n}=1\) and \(h<n\), since otherwise a required window would have no positive center. Equality thus leads immediately to a zero digit at \(i-1\) and a strict reset. A center zero gives instead \[
D_{i-1}+D_{i+n}-1+\sum_{j<h}D_{i+j}g_j+
                             \sum_{j\ge h}(D_{i+j}-1)g_j.
\] All coefficients are \(0,-1,-2\) and the constant is at most \(1\). It suffices to distinguish \(g_j=0,1,\ge2\), which the signature does. Apply the same calculation to \(-D\). This proves the asserted equality of whole-word tests, including all equality cases.

The recognition theorem transfers (15) to ballity. The low-order exceptions are separated by the same signature. For fixed integer \(g\ge0\) and \(b_i(t)=1+t\sum_{j=i}^{n-1}g_j\), ballity is constant for integer \(t\ge3\), because \(\chi(tg)\) is then constant.

The threshold is sharp. In order five take \(g=(0,1,0,0)\), giving \(b(t)=(t+1,t+1,1,1,1)\). At \(t=1,2\) the graph has decreasing ranks with maxima \(7,8\). For every \(t\ge3\) the period \((1,-1)\) has pure digits alternating \(4,0\) and is legal. These are opposite outcomes along one integer ray, so an earlier stabilization threshold cannot hold uniformly.

\paragraph{Checking the low-order bridge.}
Compare the graph with the independent geometric classifications
\cite{Loridant,Quartic}. In degree three the disk condition is
\(g_2-g_1\le2\). In degree four the ball conditions are
\[
 \max(g_1,g_2)-g_3\ge-1,\qquad g_2-g_1-g_3\le0,\qquad
 g_1=0\ \text{or}\ g_2>0.
\]
These predicates and both exceptional vectors are constant on the
signature fibres. For \(n=2\) use gap representatives \(0,1,2,3\).
For \(n=3\) order the gaps as \(x,x+u\), clip \(x,u\) at 3 and
restore either permutation. For \(n=4\) write the sorted gaps as
\(x,x+u,x+u+v\). Every ternary linear form in these three
quantities is, up to sign, nonnegative in \(x,u,v\), with the sole
mixed case \(x-v\). Thus it suffices to preserve the clipped values of
\(x,u,v,x-v\). Replace \(u\) by \(\min(u,3)\); clip the smaller of
\(x,v\) at 3 and set the larger to this new smaller value plus
\(\min(|x-v|,3)\). Restore the original order of the gaps.
One may therefore check all permutations with \(0\le x,v\le6\),
\(0\le u\le3\). The following counts use distinct tuples in these
ranges, not distinct signatures:
\[
\begin{array}{c|rrrr}
 n&\text{tuples}&\text{geometric balls}&\text{cyclic graphs}&
 \text{balls with a cycle}\\ \hline
 2&4&4&0&0\\3&28&24&4&0\\4&952&530&424&2 .
\end{array}
\]
Generate the permutations, discard duplicate tuples, test the
inequalities, and delete zero-outdegree vertices until the graph
stabilizes. The two balls with a surviving vertex give precisely
\((0,0,0)\) and \((0,0,1)\); for every other tuple ballity
is equivalent to acyclicity. Signature invariance completes the comparison.

\section{Counting consequences in every fixed order}

Let \(\mathcal B_n\subseteq\mathbb Z_{\ge0}^m\) be the ball gap set, \(m=n-1\). Each signature fibre is an intersection of \(g\ge0\) with conditions

\[
\varepsilon\cdot g=c\ (c=-2,-1,0,1,2),\qquad
\varepsilon\cdot g\le-3,\qquad\varepsilon\cdot g\ge3.
\]

Thus \(\mathcal B_n\) is an effective finite union of integer points in rational polyhedra. Comparison coefficients have magnitudes at most one and thresholds independent of \(n\); the number of comparisons grows with \(n\).

\textbf{Corollary 4.} For each fixed \(n\), the multivariate generating function \(\sum_{g\in\mathcal B_n}x_1^{g_1}\cdots x_m^{g_m}\) is rational. The cumulative count

\[
C_n(N)=\#\{g\in\mathcal B_n:1+\textstyle\sum_jg_j\le N\}
\]

is eventually quasipolynomial of degree at most \(m\), and

\[
C_n(N)=\frac{\delta_n}{m!}N^m+O(N^{m-1}),\qquad
\lim_{N\to\infty}\frac{C_n(N)}{\binom{N+m-1}{m}}=\delta_n\in\mathbb Q.
\tag{16}
\]

The first two conclusions follow from rational polyhedral generating functions or Woods\textquotesingle s Presburger counting theorem \cite{Woods}. A direct proof also establishes a constant leading coefficient. Remove the finitely many slabs \(|\varepsilon\cdot g|\le2\) for nonzero \(\varepsilon\). Each has \(O(N^{m-1})\) integer points under \(\sum g_j\le N-1\): solve for a coordinate of coefficient \(\pm1\) and choose the others freely. Off these slabs, the signature depends only on signs of homogeneous forms. Accepted full-dimensional chambers form a union \(\Omega_n\) of rational polyhedral cones. With \(\Delta_m=\{x\ge0:\sum x_j\le1\}\), rational polytope lattice-point asymptotics give

\[
\delta_n=m!\operatorname{vol}_m(\Omega_n\cap\Delta_m)\in\mathbb Q.
\tag{17}
\]

The quartic exceptions do not affect the leading coefficient. This proves existence and rationality in each fixed order; it does not evaluate all those volumes.

The nonincreasing-gap lemma in Section~\ref{sec:occ} excludes unsafe cycles on \(g_1\ge g_2\ge\cdots\ge g_m\ge1\). Its proof uses summation by parts at a cyclic minimum of the running sum of the ternary word, forcing a hypothetical legal read into \(n\) forbidden equalities. The cone has relative volume \(1/m!\) in the parameter simplex; requiring \(g_j\ge1\) changes only lower-order terms. Hence

\[
\delta_n\ge\frac1{(n-1)!}>0.
\tag{18}
\]

The alternating period is legal exactly when

\[
\sum_{j\ \mathrm{even}}g_j-\sum_{j\ \mathrm{odd}}g_j\ge2-(-1)^n,
\tag{19}
\]

by direct substitution in (1). For odd \(n\ge3\), the two groups have equal size and the unsafe region has relative volume \(1/2\). For even \(n=2k\), they have \(k-1\) and \(k\) coordinates. Grouping simplex coordinates gives

\[
\Pr(\mathrm{Beta}(k-1,k)\ge1/2)
=\frac12-\frac{\binom{2k-2}{k-1}}{2^{2k-1}}\quad(k\ge2).
\]

Therefore

\[
\delta_n\le\begin{cases}
1/2,&n\text{ odd},\\
1/2+2^{-(n-1)}\binom{n-2}{(n-2)/2},&n\text{ even}.
\end{cases}
\tag{20}
\]

At \(n=2\) the even expression is \(1\), also correct. The quartic exceptions have zero volume. These bounds are not claimed sharp beyond elementary low-order cases. Exact densities in orders six and higher are not computed here.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.
\par\smallskip\noindent When using a result from this paper, please cite the relevant theorem and the version of the paper used.

\appendix
\section{The complete finite mixed-word verification (Step G11)}\label{app:mixed}

The following exhaustive rule, expressed in terms of finite sets and cyclic words, supplies the numerical table of Step G5. None of its tests uses a coefficient, a geometric approximation, or an archived list of witnesses.

\textbf{Generation of seeds and placements.} For positive and negative counts \(u,v\in\{1,2,3\}\) with \(u+v\ge4\), enumerate circular placements of the positive positions containing the initial position. Label them \(1,\ldots,u\) in order. Label negative positions by an injection into \(\{1,\ldots,u+v\}\), with a minus sign. Keep a word if, for every opposite-signed pair of positions, their names differ exactly when the positions are cyclic neighbors. Canonicalize by cyclic rotation, reversal, simultaneous sign switch, and renaming absolute names by order of first appearance. This gives the five mixed seeds of Step G5. Adjoin its four specified successor templates. Each placement of each of these nine words in a set \(D=\{1,\ldots,m\}\), \(1\le m\le6\), marks either one used name or one outside name (when an outside name exists). Relabel the marked name as \(x=m\).

\textbf{The raw word and the source ideals.} For each cyclic edge \((a,b)\) of a placed signed word, append first its signed singleton support \(\{|a|\}\). If \(a,b\) share a sign, append also \(\{|a|,|b|\}\). Replace a negative support by its complement in \(D\) when forming the raw word. Let \(K_+,K_-\) be the two lower ideals generated by the respective signed singleton and same-sign edge supports and containing the empty set. Reject a conflicting placement if \(A\in K_+\) and \(D\setminus A\in K_-\) for some \(A\). For each raw edge, let \(U\) be its largest endpoint omitting \(x\), default empty, and \(V\) its smallest endpoint containing \(x\), default \(D\). The height bounds on the transmitted universe \(Q=D\setminus\{x\}\) are the masks \(Q\setminus V,Q\setminus U\). Try every valley and peak in both circular directions: the union of the lower masks already met on each arc must be contained in the current upper mask. The bounds at the common peak hold for the union from both arcs. In the only exceptional placement the word is the alternating matched hexagon with three names, \(x\) outside, and each bound is of the form \([v_b,v(Q)-v_a]\), \(a\ne b\). The heavy-name rule in Step G5 gives the required heights. Thus the height test can be made on masks alone.

\textbf{All monotone restrictions.} For every assignment of zeros and ones to the \emph{distinct} raw masks, include \(\varnothing\) among the zeros and \(D\) among the ones. Discard precisely the assignments with a one below a zero. For every mask \(A\subseteq D\), define the set of all possible images \(\mathcal I(A)\) by the following three mutually exclusive rules: \[
\mathcal I(A)=
\begin{cases}
\{A\cup\{x\}\},&\text{a pinned one is contained in } A,\\
\{A\setminus\{x\}\},&\text{a pinned zero contains }A,\\
\{A\setminus\{x\},A\cup\{x\}\},&\text{otherwise}.
\end{cases}
\] Every pinned restriction has at least one monotone completion, and this set gives exactly both possible images over all completions: the upward closure of the pinned ones is the minimal completion, while the complement of the downward closure of the pinned zeros is the maximal one.

\textbf{The bridge path, with its orientation.} At a pinned raw mask \(A\), use the anchor \(A\) if \(\mathcal I(A)=\{A\}\); otherwise use \(\{x\}\) when \(x\in A\), and \(Q\) otherwise. For a strict pair of raw masks, reverse the following segment if necessary to treat \(S\subset T\). If the two anchors are comparable, the segment consists of those two anchors. Otherwise, for an early missing \(S\), the segment consists of its anchor, \(T\setminus\{x\}\), and the live anchor \(T\). Verify \(\mathcal I(T\setminus\{x\})=\{T\}\). In the other incomparable case the segment consists of the live anchor \(S\), \(S\cup\{x\}\), and the late pole, and verify \(\mathcal I(S\cup\{x\})=\{S\}\). The comparabilities on both new edges are tested. Concatenate these segments in cyclic order, omitting the repeated last vertex of each segment. These are exactly the physical paths proved in Step G5.

\textbf{Signed labeling and the finite contraction test.} For each distinct mask \(A\) in this concatenated path, test the predicates \[
\mathcal I(A)\subseteq K_+,\qquad
\{D\setminus B:B\in\mathcal I(A)\}\subseteq K_- .
\] Exactly one holds. In the first case choose any positive name supported in \(A\); in the second choose a negative name supported in \(D\setminus A\). Enumerate their Cartesian product, using the same choice for repeated occurrences of a mask. For a tuple of signed names \(w\), let \(P_w,N_w\) be its positive and absolute negative supports. Test whether it is a filled simplex by \[
P_w\cap N_w=\varnothing,\qquad
\mathcal I(P_w)\subseteq K_+,\qquad
\{D\setminus B:B\in\mathcal I(D\setminus N_w)\}\subseteq K_- .
\] For each signed labeling require this test at every cyclic edge and then apply the following terminating decision rule to its signed cyclic word \(q\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Accept if the length is at most two.
\item
  Accept a word of distinct signed names if it is pure (all signs the same), or if its canonical class belongs to the nine-word library.
\item
  Otherwise, for every cyclic vertex \(b\) with predecessor \(a\) and successor \(c\), try deleting \(b\) if \(a=b\), \(b=c\), \(a=c\), or the triple \((a,b,c)\) passes the filled-simplex test. Accept if at least one shorter word accepts; reject if no such branch does.
\end{enumerate}

A restriction is verified when at least one signed labeling passes this test. Each branch strictly decreases the length. An accepted two-vertex word is a backtrack along an actual edge; accepted pure polygons and mixed library words are the allowed oriented successors. All performed shortcuts are an edge repetition, a backtrack, or a homotopy across a filled triangle, so each accepted branch is an oriented homotopy and not an abstract graph simplification.

Enumerating these rules gives the six rows of the table in Step G5: the numbers of compatible placements are \(0,0,12,31,39,39\), and the numbers of verified monotone restrictions are \(0,0,216,474,557,557\), respectively. Every compatible restriction verifies. The underlying Boolean embedding of Step G5 identifies all masks involved and preserves their complements, their actual height bounds, and the signed simplices used in these contractions. Hence the finite calculation applies to every dimension without a bound on the row length or the number of coefficient values.

\section{Explicit exceptional support constructions}\label{neg:sparse}

The constructions in this section use the actual address, initial
window, and full-history binary mask rules from
Section~\ref{neg:filling}. When an index of a periodic word is
written modulo its period, an assertion at an actual position is
distinguished from an eventual assertion about its residue class.
In each construction the same anchor head is used for every
possible competitor.

\subsection{First and last internal jumps}\label{neg:sparsefirst}
Let \(n\ge5\), \(w_1=x\ge1,w_{n-1}=z\ge1,w_n=1\)
and all other weights zero. Put \(p=n-1,a=x+z+1,b=z+1\).
The thresholds are \(a,b,\ldots,b,1\).
Take the \(p\)-periodic difference \(D_0=-1,D_1=D_{p-1}=0\),
\(D_i=1\) for \(2\le i\le p-2\). On this period
\[
 \Delta_tD=(x+1)D_{t+1}+D_{t-1}-(x+2)D_t.
\]
Writing \(\delta_j\) for a phase indicator, use
\[
 r=a\delta_0+x\delta_1,\qquad
 s=(z-1)\delta_0+\delta_2+(x+1)\delta_{p-2}+x\delta_{p-1}.
\]
For \(p=4\) the two contributions at 2 are added.
These differ by \(\Delta D\), the common addition at zero being
\(z-1\). For \(r\) its top digit is followed in reverse reading
by a zero; all other digits are below \(a\).
For \(s\) the only possible top digit is at 2 when \(p=4,z=1\),
also followed by zero. Thus the tails are legal.

Truncate \(D\) to zero at negative indices and begin at \(-n\)
with the zero initial window. Since \(D_{-1}=0\), the tail
digital differences are unchanged. On head row \(-j\) the
differences are
\[
 L_1=-x-1,\quad L_2=z,\quad L_j=z+1\ (3\le j\le p-2),
 \quad L_{p-1}=1,\ L_p=-z,\ L_{p+1}=-1 .
\]
Use the fixed head
\[
\begin{array}{c|cc}
 j&r_{-j}&s_{-j}\\ \hline
 1&0&x+1\\
 2&a&x+1\\
 3,\ldots,p-2&b&0\\
 p-1&b&z\\
 p&\min(b,x+1)&\min(b,x+1)+z\\
 p+1&0&1
\end{array}
\]
(the middle interval may be empty).
The row differences are exactly \(L_j\).
Both streams reset at the first head row; \(r\) reads
\(a,b,\ldots,b\) from row 2, with row \(p\) at most \(b\)
and row \(p+1\) zero, avoiding terminal equality.
In \(s\), the first two digits are \(x+1<a\), the middle
digits zero, then \(z<a\); at row \(p\) the digit is at most
\(a\), followed by \(1<b\). The anchors are legal, hence
the zero window and bounded difference give distinct sources at
one actual central point.

For a different actual safe neighbour \(v=r-\Delta E\) with
initial mask \(c\), the propagation rules are those of
\[
 v_t=r_t+(a+1)E_t-E_{t-1}-xE_{t+1}-zE_{t+p}-E_{t+p+1}.
\]
A phase-zero one in the actual tail would give eventual ones in
that phase by step \(p\), then in phase 1 by step 1;
all remaining phases have zero reference digit and cannot have
zero with a one predecessor. Thus the mask would become one
everywhere. Therefore phase zero is always zero.
A zero at any actual phase \(2,\ldots,p-1\) propagates at
zero digits by step \(p\), and then by predecessor and step 1,
to eventual zero in all phases \(1,\ldots,p-1\); with phase
zero this contradicts distinctness. Hence these phases are always
one. At phase 1, if the mask is zero the two positive targets
in phase 2 give \(v_t\le x-x-1<0\).
Thus \(E_t=1_{t\not\equiv0\pmod p}\) on every actual
nonnegative position.
If \(c=0\), at head row \(-1\) the step \(p\) sees
a one, while the other non-initial-window targets are phase zero:
\(v_{-1}=-z<0\). If \(c=1\), rows
\(j=2,\ldots,p-1\) have \(v_{-j}=r_{-j}\), since all
their tail targets are ones. Reading from row 2 forces
\(a,b,\ldots,b\) and the incoming threshold at row \(p\)
is \(b\). The step \(p\) sees a zero there, giving
\(v_{-p}=\min(b,x+1)+z\ge z+2>b\).
Both constants are impossible, proving isolation.

\subsection{Only the last two internal steps}\label{neg:sparsetail}
Let \(n\ge7\), \(w_{n-2}=x\ge1,w_{n-1}=z\ge0,w_n=1\),
others zero. Put \(p=n-1,a=x+z+1\).
On a \(p\)-period, \(\Delta_tD=(x+1)D_{t-1}-(x+2)D_t+D_{t+1}\).
Set \(h=1\) if \(z>0\), \(h=2\) otherwise. Use
negative values at \(0,\ldots,h-1\), zeros at \(h,p-1\),
and positive values at \(h+1,\ldots,p-2\).
The nonnegative digit streams have the listed nonzero digits
(indices modulo \(p\)):
\[
\begin{array}{c|l|l}
 &r&s\\\hline
 z>0&r_0=a,\ r_{p-1}=x&
 s_0=z-1,\ s_1=x,\ s_2=x+1,\ s_{p-2}=1\\
 z=0&r_0=a,\ r_1=1,\ r_{p-1}=x&
 s_2=x,\ s_3=a,\ s_{p-2}=1
\end{array}
\]
These are the pure differences with a common addition \(z-1\)
at zero in the first case. Since \(p\ge6\), listed same-stream
phases are distinct; any digit at the top has a lower neighbour
strictly below \(b_2=a\). Truncate at zero and start at \(-n\).
For row \(-j\) put
\[
 L_j=xD^*_{p-1-j}+zD^*_{p-j}+D^*_{p+1-j}.
\]
Then \(L_1=x-1,L_{j_*}=1-x\), where \(j_*=p-h\)
(the targets are respectively phases \(p-2,p-1,0\)
and \(h-1,h,h+1\)).
Use default pairs except at \(j_*\), where
\((r_{-j_*},s_{-j_*})=(a-x+1,a)\).
At \(-1\) both streams reset; until the modified row
the incoming letter is at most \(j_*-1\le n-3\) and
still admits \(a\). Remaining defaults are bounded by \(b_j\),
with incoming letter at most \(n-1\).
This gives two genuine central sources at one point.

Let \(v=r-\Delta E\) be a different actual safe neighbour.
In the propagation formula its neighbour weights are the
predecessor, \(x\) at step \(p-1\), \(z\) at \(p\),
and 1 at \(p+1\). For every actual nonnegative phase
\([h,p-2]\), the zero reference digit forces the mask to
be one. Indeed a zero there propagates by \(+p\) if \(z>0\).
If \(z=0\), propagate by \(+p+1\) then predecessor for
a phase below \(p-2\), or by predecessor then \(+p+1\)
at \(p-2\). Intermediate zero-digit phases stay in
\([2,p-2]\). Repetition gives an eventual zero class and
propagation left and right gives eventual zeros throughout
\([h,p-2]\) and neighbouring phases \(h-1,p-1\).
For \(h=1\) this is ultimate zero everywhere; for \(h=2\)
the remaining phase zero cannot have a one since its top digit
would force a one predecessor. Both contradict distinctness.
At phase \(p-1\), the predecessor and step \(p-1\) contribute
ones of total weight \(1+x>x=r_{p-1}\), forcing a one there.

If \(z>0\), a phase-zero one propagates by \(+p\) to eventual
one everywhere, so every actual phase-zero mask is zero.
If \(z=0\), put \(U_j=E_{jp},V_j=E_{jp+1}\), \(j\ge0\).
For \(j\ge1\), the digit formulas and bounds give
\[
 v_{jp}=(a+1)U_j-V_{j+1},\quad U_j=V_{j+1}.
\]
For \(j\ge0\), they give
\[
 v_{jp+1}=(a+1)V_j-U_j-xU_{j+1},\quad
 V_j=U_j\lor U_{j+1}.
\]
Thus \(U_j=U_{j+1}\lor U_{j+2}\) for \(j\ge1\).
This nonincreasing binary sequence ultimately vanishes (ultimate
one would make all phases one). Backward substitution gives
\(U_j=V_j=0\) for \(j\ge1\); \(U_0=1\) would force
\(V_1=1\) at the top digit, so \(U_0=V_0=0\).
We have proved that every actual tail mask is zero on
\(0,\ldots,h-1\) and one on \(h,\ldots,p-1\).
Initial zero gives \(v_{-1}\le x-1-x<0\), by step \(p-1\);
initial one gives \(v_{-j_*}\ge a-x+1+x>a\), by the
same step hitting phase \(h-1\). Thus the reference is isolated.

\subsection{The resonant support of order \(2d+1\)}\label{neg:resonance}
Let \(d\ge4,n=2d+1\), with weights
\(w_d=x\ge1,w_{n-1}=z\ge0,w_n=1\) and no others.
Write \(a=x+z+1,b=z+1\).
Use the \(d\)-period with \(D_0=-1,D_1=D_{d-1}=0\),
others one. Truncate negative positions and start at \(-n\).
The tail difference is \(\Delta_tD=D_{t-1}-2D_t+D_{t+1}\);
take
\[
 r=a\delta_0,\qquad s=(a-2)\delta_0+\delta_2+\delta_{d-2}
 \quad(\bmod d).
\]
The contributions at 2 add if \(d=4\).
Any top digit has a zero immediately below, giving legal tails.
For head row \(-j\), put
\(L_j=xD^*_{d-j}+zD^*_{2d-j}+D^*_{2d+1-j}\). Take
\[
 (r_{-j},s_{-j})=
 \begin{cases}
 (a-(-L_j)^+,a-L_j^+) &1\le j\le d+1,\\
 (L_j^+,(-L_j)^+) &d+2\le j\le n.
 \end{cases}
\]
Here \(L_1=-1,L_d=-(x+z),L_{d+1}=-1\), and
\(L_j>0\) for \(2\le j\le d-1\) (the consecutive positive
segment supplies one of the indicated targets).
The first head row resets \(r\) after its top digit and
\(s\) after its below-top digit, since \(b_2=a\).
The runs of \(a\)'s have length less than \(d\):
for \(r\) only rows \(2,\ldots,d-1\), for \(s\)
only rows \(1,d,d+1\). Thus they stay within the first
plateau. The rest use digits at most \(z+1<a\).
The anchors are legal and telescope to a single central point
with width-two late difference.

For a distinct actual safe neighbour of \(r\), any zero mask
at a nonzero tail class propagates along \(+d\) and then from
each nonzero class by predecessor and \(+2d+1\), eventually
making all classes zero, a contradiction. Hence all those masks
are one. A one at any zero class propagates by \(+d\) from
a top digit, making the whole mask eventually one; hence all
zero-class masks are zero. Initial zero yields \(v_{-2d}<0\):
there \(L_{2d}=-z,r_{-2d}=0\), and the terminal step sees
the one at 1. Initial one gives \(v_t\ge r_t\) on the head.
In the first \(d+1\) head rows it is at least \(a\):
if \(L_j\ge0\) this is immediate, otherwise every negative
target is a zero-mask phase and its weight is at least \(-L_j\).
Thus \(d+1\) consecutive top digits violate the threshold
\(b<a\) at letter \(d+1\). This proves isolation.

\subsection{The unit-predecessor construction}\label{neg:predecessor}
Assume the witness condition \eqref{neg:A2}, with
\(d=n-1-g\ge2\). Write in the cyclic group
\[
 c_0=0,\quad c_j=w_j+1_{j=n-1},\quad
 C=\{j:c_j>0\},\quad m=\min C .
\]
In particular \(c_{n-1}>0,\sum c_j=a\).
This construction covers true cyclic periods of \(c\) as well
as the case of largest internal positive step
\(2\le g\le(n-2)/2\): in the former take the witness
\(g=n-d-1\) for a proper period \(d\mid n\) (necessarily
\(2\le d\le n/2\)); in the latter the two required
missing weights follow from maximality.
In this subsection first take the competitor of the \emph{second}
anchor, \(v=s+\Delta E\), initial constant \(e\).
The corresponding rules are
\[
 s_i=0,E_i=1\implies E_{i-1}=E_{i+j}=1,\qquad
 s_i=a,E_i=0\implies E_{i-1}=E_{i+j}=0
 \quad(w_j>0).
 \tag{N19}\label{neg:revprop}
\]

\paragraph{A genuine period of the cyclic weights.}
Suppose \(c\) has period \(d\mid n,d<n\).
Take \(D=\delta_0-\delta_d\) modulo \(n\),
truncate below zero and begin at \(-n\).
The cyclic period gives \(\Delta D=-aD\), so the tails
\(r=a\delta_d,s=a\delta_0\) are legal. At head row \(-j\)
the difference is \(L=w_j-w_{j+d}\) (out of range zero).
At \(-1\) both defaults are zero, since \(w_1=w_{d+1}\).
Fill rows \(-2,\ldots,-g-2\) maximally and jointly; leave the
rest default. Incoming letter indices at most \(j-1<n\)
and default bound \(b_j\) ensure legality, including the last
filled row \(g+2\le n-1\). The anchors telescope at their
zero initial window.

If there is any nonzero tail class with mask one, \(+n\)
makes it eventually one and the predecessor and step \(g\)
propagate through all classes: descend to 1, add \(g\) to
\(n-d\), descend to \(d\), add \(g\) to \(n-1\),
then descend to zero. These propagations start at zero-digit
nonzero classes. This would force ultimate one everywhere.
Hence all actual nonzero tail classes are zero and late
\(E=\delta_0\). Since \(D^*-E\) is actually a difference
history and late has values \(-1,0\), nesting also gives
\(E_0=1,E_d=0\).
Initial one gives \(v_{-1}\le s_{-1}-(1-E_{n-1})=-1\).
For initial zero, write \(P_i,Q_i\) for the positive and
negative target weights on a fill row. All positive targets
are ones and negative targets zeros, so
\[
 v_i\ge s_i+P_i=r_i+Q_i
 =\min(b_{h_r}+Q_i,b_{h_s}+P_i).
 \tag{N20}\label{neg:fillreverse}
\]
From row \(-2\), the competitor must read consecutively
at the thresholds, because each anchor's incoming letter
is at most the read index. Row \(-g\) sees \(P>0\), causing
a strict reset of \(s\), and row \(-g-1\) sees \(Q>0\),
resetting \(r\). At the final row \(-g-2\) both incoming
letters are at most 2, and \(v\ge b_2>b_{g+1}\)
since \(g\ge2,w_g>0\). Contradiction.

\paragraph{General pulse and required actual phases.}
Do not require a cyclic period of the weights now.
Take \(D=\delta_0-\delta_d\), with cut either at 0 or
at \(d\), as specified below. Both cuts have zero former
predecessor. Since \(c_d=c_{-d}=0\), the pure tail digits are
\[
 r_d=s_0=a,\quad r_0=s_d=0,\qquad
 r_t=(c_{-t}-c_{d-t})^+,\quad s_t=(c_{d-t}-c_{-t})^+
 \quad(t\not\equiv0,d).
 \tag{N21}\label{neg:A2digits}
\]
The other digits are below \(a\), since \(C\) contains
\(g,n-1\). At \(d-1\), \(r_{d-1}\le c_{g+2}<b_2\)
by the additional internal weight \(c_g\); at \(n-1\),
\(s_{n-1}\le c_{d+1}<b_2\) by the additional predecessor
class. The pure tails are legal.
For either cut every actual phase-zero mask is one.
More precisely, if phase \(d\) never has a one, then every
actual phase in \(d,\ldots,n-1\) is zero; if phase \(d\)
ever has a one then \(d,d-1,n-1\) are eventually one.
For the second statement apply \eqref{neg:revprop} at
\(s_d=0\) with \(+n\), predecessor and \(+g\).
If phase zero ever has a zero, the analogous top rule gives
eventual zeros at 0 and \(n-1\), incompatible with that case.
In the first case, a one at \(d+1\) loses total weight
\(c_{n-1}\) from predecessor and possible step \(n-1\),
greater than \(s_{d+1}=(c_{n-1}-c_g)^+\).
At any other one with phase different from \(0,d,d+1\),
the loss to phase \(d\) alone is at least its reference digit;
its predecessor, whose phase differs from \(d\), must also
be one. This forces the stated zeros at \(d,\ldots,n-1\)
and any one in \([1,d-1]\) extends back to phase zero.
Ultimate zeros at phase zero would force the entire late mask
zero. All predecessor uses at \(d+1\) lie after the cut,
not at a discarded position. These prove the assertions.

\paragraph{A translation identity for real zero classes.}
In the case where \(d\) becomes one, let \(Z\) be the set of
phases having infinitely many zero masks and put \(B=d-Z\).
It is nonempty and \(0,d,d-1,n-1\notin Z\). We have
\[
 C+B\subseteq C\cup B\cup\{d\},\qquad B\cap(-C)=\varnothing.
 \tag{N22}\label{neg:CB}
\]
Indeed for \(b\in B,h\in C\), the centre \(i=d-b-h\)
sees infinitely many zeros by a genuine directed step (for the
predecessor residue \(h=n-1\) use the predecessor). If
\(i=0\) or \(i\in Z\), then \(b+h=d\) or \(b+h\in B\).
Otherwise eventual ones seeing infinitely many zeros imply
\(s_i>0\) by \eqref{neg:revprop}, hence \(d-i\in C\).
The disjointness follows from propagation of ones from phase \(d\).

If \(B\subseteq C\), then for each \(b\in B\)
\[
 (C\cup\{0\})+b=C\cup\{d\}.
 \tag{N23}\label{neg:Ctranslate}
\]
For \(C+b\) is contained in that target, omits \(b\in C\)
and adding \(b\) makes equal cardinalities. Distinct choices
of \(b\) would stabilize both sets and their relative difference
\(\{0\}\), impossible. Thus \(Z=\{t\}\).
At a sufficiently late zero in this class, all neighbours other
than the terminal step are one; their weight is \(a\).
The upper digit bound forces \(s_t=0\).

\paragraph{A common head rule.}
For a cut \(k\in\{0,d\}\), put earlier values of \(D\)
to zero, start at \(k-n\), and use zero initial window
\([k-n-1,k-1]\). Head row \(j=k-i\) sees total positive
and negative weights \(P_i,Q_i\), difference \(L_i=P_i-Q_i\).
Use defaults except for a designated contiguous maximum common
fill. Since the fills start after both anchors reset and
\(|L_i|\le b_j\), the incoming letter bound by the read
index \(\le j\) makes each fill nonnegative and legal when
that index is below \(n\). In the constructions below the fill
starts at \(j\ge2\) and subsequent incoming letters stay
at most \(j-1\). Default rows and intermediate reads are legal.

For initial zero, phase-zero masks one give \eqref{neg:fillreverse}
on every filled row, with
\(v_i\ge s_i+P_i=r_i+Q_i\), even if some negative masks
are one. A fill of length \(m+1\) with, among its first \(m\)
rows, a positive-target row and a negative-target row, forces
strict resets of \(s,r\) respectively and consecutive threshold
equalities of \(v\). At the last row,
\(v_i\ge b_m>b_{m+1}\), contradiction.
When \(m=1\), a first positive-target row resets \(s\)
and a second negative-target row makes both terms of
\eqref{neg:fillreverse} exceed \(b_2\), also impossible.
For initial one, on a default row
\[
 v_i=s_i-\sum_{j:i+j\ge k}w_j(1-E_{i+j}).
 \tag{N24}\label{neg:defaultreverse}
\]
In particular \(s_i=0\) forces the \emph{actual} terminal
target mask \(E_{i+n}=1\); if its periodic digit \(s_{i+n}=0\)
this propagates forward by \(+n\). For either cut, a phase
\(t\ne0,d\) with \(c_{d-t}=0\) is seen by exactly one head
row's terminal step; if that row is default its second digit
is zero (it cannot have a negative target), and \(s_t=0\).
Consequently such a late zero phase with \(d-t\notin C\)
can only originate from the fill. The common head is always chosen
first, and works for all different neighbours.

\paragraph{Early first weight: \(m\le d\).}
Cut at 0 and fill \(j=g,\ldots,g+m\), ending by row \(n-1\).
Here \(L_{-j}=w_j-w_{j+d}\).
At row \(-1\), the first digit is at most \(w_1<a\),
the second at most \(w_{d+1}<b_2\), so both reset.
Until the fill defaults stay below \(a\).
Row \(g\) sees positive phase zero, row \(g+1\) sees
the negative terminal target \(d\). Thus the common-head rule
excludes initial zero, including \(m=1\).
For initial one, if phase \(d\) never has a one, the actual
terminal target at \(n-1\) is also zero and step \(d+1\)
sees the zero at \(d\). Hence by \eqref{neg:defaultreverse}
\[
 v_{-1}\le(w_{d+1}-w_1)^+-1-w_{d+1}<0 .
\]
Otherwise use \eqref{neg:CB}. Terminal targets of the fill
are in \([d+1-m,d+1]\). From phase \(d\) descend by
predecessors to \(d+1-m\); the starting digits \(s\) are
zero because \(1,\ldots,m-1\notin C\). These phases are
eventually one. The remaining phase \(d+1\) has
\(d-(d+1)=-1\in C\), so the default-row rule gives
\(B\subseteq C\).
Now \(Z=\{t\},s_t=0\) by the translation identity.
If its head row \(-j\) is default and \(t=n-j>d\),
then \(s_{-j}=(w_{j+d}-w_j)^+\le
(c_{j+d}-c_j)^+=s_t=0\); if \(t<d\) the row
cannot see a negative extreme. In either case
\eqref{neg:defaultreverse} excludes this phase. Only \(t=d+1\)
is still possible, giving \(B=\{-1\}\). But
\eqref{neg:Ctranslate} would imply \(C-1\subset C\cup\{d\}\),
which omits \(m-1\). Contradiction.

\paragraph{Late first weight: \(m>d\).}
Cut at \(d\), so the first negative extreme is \(d\), the
first positive one \(n\), and fill row numbers
\(j=2,\ldots,m+2\), that is, positions \(d-2\) through
\(d-m-2\). The first default row at \(d-1\) has no
negative target and positive weight \(w_{g+2}<b_2=a\)
after the top digit \(r_d\); both reset. The fill ends by
\(j=n-1\) since \(m\le g\le n-3\), and has a positive
target at \(i=0\) (step \(n\)) and negative target at
\(i=d-m\) (step \(m\)), before its last row.
Thus initial zero is impossible. With initial one, if phase \(d\)
never has a one, the default row \(d-1\) has \(s=0\)
but by step \(g\) sees the zero at \(n-2>d\), contradiction.
Otherwise use \eqref{neg:CB}.

For \(b=d-t\pmod n\) in \([1,n-1]\), head row number
\(j=b\) sees phase \(t\), row \(n\) separately sees \(d\).
If \(b\notin C\), the default rule forces \(2\le b\le m+2\)
for a zero phase. Descend by predecessor from \(d\) and \(n-1\):
all phases corresponding to \(1\le b<m\) become one
(the earlier interval \(b<d\), later interval \(d<b<m\)
have zero starting digits; \(b=d\) is phase zero already).
As \(m\in C\), we obtain
\[
 B\setminus C\subseteq\{m+1,m+2\}.
 \tag{N25}\label{neg:blocked}
\]
In fact \(B\subseteq C\) is impossible for either cut:
then the translation identity gives \(B=\{b\}\),
\(s_{d-b}=0\), and \(d-b\ne0,d\).
By \eqref{neg:A2digits}, \(c_b\le c_{b-d}\), so
\(b-d\in C\), whereas \eqref{neg:Ctranslate} would give
\(-d\in C\cup\{0\}\), impossible. This also gives an
alternative ending to the early-weight case.

Take \(b\in B\setminus C\). In \eqref{neg:CB} use
\(g=n-1-d\): \(b+g\equiv b-1-d\in
\{m-d,m+1-d\}\subseteq[1,m-1]\).
This cannot belong to \(C\), nor to \(B\) by
\eqref{neg:blocked}; hence it equals \(d\). Thus
\[
 B\setminus C=\{2d+1\},\qquad m=2d\text{ or }2d-1 .
 \tag{N26}\label{neg:resonantbound}
\]
The argument uses any witness \(g\), not just the largest one.
For \(b=2d+1\), the phase \(g=d-b\pmod n\) has
infinitely many zeros, so \eqref{neg:CB} gives \(g-d\notin C\).
Adding \(n-1\in C\) to \(b\) gives
\(2d\in C\cup B\cup\{d\}\); hence \(2d\in C\).
If \(g>2d\), choose the new witness
\(g'=2d,d'=g-d>d\); both \(g'+1,d'\) lack weight.
For \(m\le d'\) use the early construction, otherwise
\eqref{neg:resonantbound} cannot hold for this witness because
\(m\le2d<2d'-1\). This changes the point but not the
parameters, and never imports the former fibre's competitor list.
The remaining case \(m\le g\le2d\) forces \(g=2d\)
(otherwise \(g+1=2d\in C\)), \(n=3d+1\).
If \(m=2d-1\), then \(m+b\equiv d-1\), violating
\eqref{neg:CB} and \eqref{neg:blocked}, so \(m=2d\).
For any \(2d<h<3d\), likewise
\(h+b\equiv h-d\in[d+1,2d-1]\) excludes \(h\in C\).
Only the support
\[
 n=3d+1,\quad C=\{2d,3d\},\quad
 w_{2d}=x\ge1,\quad w_{3d}=y\ge0,\quad w_n=1
 \tag{N27}\label{neg:resonant}
\]
remains. We explicitly change the negative pulse below.

\paragraph{The reverse pulse for the remaining resonance.}
Write \(b=y+1,a=x+b,B_*=2d+1,Y_*=d+1\), take
\(D=\delta_0-\delta_{B_*}\) with cut \(k=d\).
Then the periodic operator is
\(bD_{i-1}+xD_{i+2d}-aD_i\), with pure nonzero digits
\[
\begin{array}{c|ccc}
 & B_* &Y_*&1\\\hline
 r&a&x&(b-x)^+
\end{array}\qquad
\begin{array}{c|ccc}
 &0&B_*+1&1\\\hline
 s&a&b&(x-b)^+
\end{array}.
\]
The cut predecessor is zero; top digits strictly reset at
their next lower digit (\(b_2=a\)), including \(d=2\) and
\(s_{n-1}=b\). At the cut \(d\) both digits are zero;
fill from \(d-1\) to \(-d-1\) maximally. The length
\(2d+1<n\) and bound by the read index give legal digits;
all lower default rows see no retained extreme, since
\(i+n<2d=B_*-1\), and so are zero.
The initial window \([d-n-1,d-1]\) and bounded history
give actual same-point distinct anchors.

Here take competitors of \emph{the first} anchor, \(v=r-\Delta E\).
If any actual phase-zero mask is zero, propagate eventual zeros
from 0 by the predecessor to \([B_*,n-1]\), from 0 by step
\(2d\) then predecessor to \([Y_*,2d]\), and from
\([d+2,2d]\) by step \(2d\) to \([1,d-1]\). All
starting phases in these propagations have zero reference digit.
Only phase \(d\) might remain; if \(E_d=0\) then its zero
digit propagates along \(+n\), forcing ultimate zero everywhere.
If phase zero has only ones, then at \(n+1\) the predecessor
and step \(3d\) contribute at least \(b>(b-x)^+\),
forcing a one; successive zero reference digits through \(n+d\)
propagate that one, so \(E_d=0\) would contradict its own
terminal propagation. Thus in either case \(E_d=1\).
If any actual \(B_*\)-phase mask is one, its top digit
propagates eventual ones there, contradicting the preceding
propagation from a phase-zero zero. Hence phase zero is all one.
The same inequality at phase 1 and successive predecessors
make phases 1 through \(d\) eventually one. At \(Y_*\)
the predecessor and step \(3d\) see phase \(d\), and step
\(2d\) sees phase zero; their weight \(b+x>x\) forces
ones. The rest propagate along predecessor through zero digits,
with the top phase already one, yielding ultimate one everywhere.
Thus all actual \(B_*\)-phase masks are zero.
Initial zero now gives \(v_{d-n}\le-1\), at the lowest
default row's terminal target \(E_d=1\).
If initial one, on every filled row
\(v_i\ge r_i+Q_i=s_i+P_i\), since every retained
negative target has zero mask. Reading from \(d-1\) forces
consecutive threshold equalities. Position 1 sees negative
\(B_*\) by step \(2d\), resetting \(r\); position 0
sees positive \(n\) by the terminal step, resetting \(s\).
Both precede the last row; there both incoming letters are at
most \(2d\), so \(v_{-d-1}\ge b_{2d}=a>b_{2d+1}\).
This excludes all competitors and proves \eqref{neg:A2}
in every case.

\subsection{The diagonal and the first-weight-only families}\label{neg:old-sparse}
For the diagonal family \(b=(m_0,\ldots,m_0,1)\),
assume first \(m_0\ge2\), and put \(p=n-1\ge4\).
Only \(w_p=m_0-1,w_n=1\) are positive.
Use \(D_t=0\) at negative positions, and repeating
\((1,1,(-1)^{p-2})\) subsequently, where exponents on words
denote repetition. Choose
\[
\begin{aligned}
 r_{-n}\cdots r_{-1}&=(1,m_0,m_0,0^{p-2}),&
 (r_t)_{t\ge0}&=(0,0,m_0^{p-2})^\infty,\\
 s_{-n}\cdots s_{-1}&=(0,0,2,m_0^{p-3},m_0-2),&
 s_0&=1,\\
 (s_t)_{t\ge1}&=(2,m_0-2,m_0^{p-4},m_0-2,2)^\infty.
\end{aligned}
\]
Their differences are \(\Delta_tD\) by direct substitution:
on the periodic part the operator is the ordinary second
difference, with the altered predecessor at the cut. Reverse
reading forbids \(p\) successive \(m_0\)'s followed by a
positive digit. Both sequences have shorter runs of top digits,
including the seam \(m_0=2,p=4\).
Thus they give distinct actual sources at the same point.
For \(v=r-\Delta E\) with initial zero, the zero at row
\(-1\) forces \(E_p=0\) by the terminal step; then steps
\(p,p+1\) make classes 0 and 1 eventually zero. Any sufficiently
late one in a high phase \(2,\ldots,p-1\) propagates from
its top digit by \(p+1\), ultimately reaching phase zero,
impossible. With initial one, the top at \(-p+1\) forces
\(E_2=1\) by the terminal step. Propagation by \(p,p+1\)
fills the late high phases with ones; any zero in the low phases
would pass by predecessors to the high phases. Both initial
values contradict nonconstancy. This proves isolation.

We need also the first-weight-only family, \(w_1=x>0,w_n=1\),
others zero. We give the construction in the slightly more
general form where \(T=\{j\ge2:w_j>0\}\),
\(p=\gcd T\ge5\), \(R=\sum_{j\in T}w_j\), \(a=x+R\).
Our required specialization is \(T=\{n\},R=1,p=n\).
Set \(D_t=0\) for \(t<0,D_0=1\), and
\[
 \Delta_tD=D_{t-1}-(a+1)D_t+xD_{t+1}
              +\sum_{j\in T}w_jD_{t+j}.
\]
For \(-n\le t\le-2\) take \(r_t=(\Delta_tD)^+\);
set \(r_{-1}=a-\max(0,R-x),r_0=0\), and \(s=r-\Delta D\)
throughout. Beginning at 1, use the following period \(p\):
\[
\begin{array}{c|c|c}
 & D\text{ tail}& r\text{ tail}\\\hline
 x\ge2&1^{p-3},0,-1,0&0^{p-2},a,\max(R,x-1)\\
 x=1&1^{p-4},0,-1,-1,1&0^{p-3},1,a,0
\end{array}
\]
At \(t\le-2\), \(|\Delta_tD|\le R<a\); at \(-1\),
\(\Delta_{-1}D=x-R,s_{-1}=\min(2R,a)\).
For \(x\ge2\), both digits at \(-2\) are zero; for
\(x=1\), \(r_{-2}=0,s_{-2}=R=b_2,s_{-3}=0\).
Thus a top equality at \(-1\) resets in at most two further
reads, allowed since \(n\ge p\ge5\).
On the tail the operator reduces to
\(D_{t-1}-D_t+x(D_{t+1}-D_t)\).
If \(x\ge2\) then \(s_0=R+1<a\), and the second stream's
positions \(p-3,p-2,p-1,p\) within a period beginning at 1
have digits \(x,x-1,R-1,\max(0,R-x+1)\); position 1 is
zero in the first period, one subsequently, all other positions
zero. These digits are strictly below \(a\), and each top digit
of \(r\) has a zero immediately below.
If \(x=1\) then \(s_0=1\), and its tail is
\((0^{p-5},1,0,0,R-1,2)^\infty\).
Digit 2 reaches \(a\) only for \(R=1\), when followed by
zero in reverse reading. In \(r\), each top digit is followed
by 1 and 0, allowed by \(b_2=R\ge1,b_3\ge1\).
Thus the two addresses are legal and represent one point by
telescoping, with distinctness from the width-two history.

For a different actual safe neighbour \(v=r-\Delta E\),
positive steps in \(T\) propagate to every sufficiently large
multiple of \(p\), because their gcd is \(p\).
If the initial mask is one, row \(-1\) and \(v\le a\)
give
\[
 x(1-E_0)+\sum_{j\in T}w_j(1-E_{j-1})
 \le\max(0,R-x)<R .
\]
Some \(j\in T\) has \(E_{j-1}=1\). Its digit is \(a\),
so propagation by \(T\) gives eventual ones at all phase
\(-1\) positions and their neighbours. Between these fixed
positions all remaining reference digits are zero; any zero mask
would propagate by step 1 to an already fixed one. Thus eventual
one is forced. For initial zero put \(h=2\) when \(x\ge2\),
\(h=3\) when \(x=1\). The zero digit at \(-h\) propagates
by \(T\) to sufficiently late \(jp-h\) and by predecessor
and step 1 along zero digits, giving
\[
 E_{(j-1)p+1}=\cdots=E_{jp-h+1}=0 .
\]
For \(x=1\), zero masks propagate from \(jp+1\) via
\(jp\) (zero digit) to \(jp-1\).
For \(x\ge2\) only the masks at \(jp\) remain. A one there,
with both sides zero, gives
\[
 v_{jp}=\max(R,x-1)+(a+1)-\sum_{j'\in T}w_{j'}E_{jp+j'}
 \ge a+1,
\]
impossible. Hence the mask becomes zero everywhere.
Both initial values contradict distinctness.

\subsection{All orders from five onwards}\label{neg:loworders}
We check the genuinely low-order endpoints of the preceding
proof, without relying on a finite classification of all parameters
of orders five to nine. The classical all-one family is treated
separately in Section~\ref{neg:allone}.
For the no-hole case, the row-intersection and minimum-mass proofs
work for \(n\ge5\), since \(2(n-2)\ge n\). At
\(n=5\) the cut reset has incoming index \(e+1\) with
\(e\le3\), and four fill rows exceed the first weight
index \(p\le3\). The predecessor of \(z=l+5\) remains
above the cut. For a longest run, the distances 1 and 4 cannot
both occur at its endpoints as that would force \(w_2=w_3=0\).
The proof using \eqref{neg:run} applies in both endpoint cases:
for \(2\le f\le3\), the complementary weight \(w_{5-f}>0\).
If \(f=1\), opposite extremes at distance below five have only
distances 1 or 4. Without an adjacent opposite pair a return to
a given sign after changing sign requires eight steps, impossible.
For adjacent extremes \(x,x+1\) the negative requires a second
same-sign weight, forcing \(w_3>0,D_{x+4}=-1\).
The two negatives exclude positives at \(x+2,x+3,x+4\),
so \(D_{x+5}=1\) and \(x+2\) is the mixed zero site
required by the original cut argument. The same inequalities
apply at all larger orders.

For \(n=5\), an interior symmetric hole is exactly
\(w_2=w_3=0\). Write \(x=w_1,z=w_4\).
If \(x=0,z>0\), use the diagonal construction; if
\(x>0,z=0\), use the first-weight-only construction with \(p=5\);
if \(x=z=0\) it is the all-one case. If both are positive,
use Section~\ref{neg:sparsefirst} with \(p=4\):
the two tail streams are \((a,x,0,0)\) and
\((z-1,0,x+2,x)\); the head in read order is
\((0,a,b,c_0,0)\), \((x+1,x+1,z,c_0+z,1)\)
where \(c_0=\min(b,x+1)\). The phase-2 coincident contributions
in the second tail are both included. This is legal even at
\(z=1\), and the mask is one at the nonzero classes modulo
four. Initial zero gives \(v_{-1}=-z\); initial one forces
\(v_{-2}=a,v_{-3}=b\) then \(v_{-4}=c_0+z>b\).
The three sparse cases also cover all \(n\ge6\) with
no positive internal weight in \([2,n-2]\).

Assume now \(n\ge6\) has a hole and there is an internal
positive weight. The support arguments yielding \(w_1=0,P-P=L\)
apply: the two genuine step and predecessor constructions are
valid for \(n\ge5\), as is the first-and-last jump construction;
the first-step argument with an additional internal step applies
already for \(n\ge6\). The cyclic quotient proof has no
order restriction. The two-step pulse proof in
Section~\ref{neg:pulse} works for \(n\ge6\) under the
very same conditions \eqref{neg:pulsecond}. For clarity,
\(1\le b\le n-2,4\le c\le2n-3,2\le d\le n-2\);
the first positive and first negative positions have distance
\(|c-n|\ge2\), the step from \(t\) to \(n\) is
missing and at least two, and the only extra conflict between
the columns was explicitly removed in \eqref{neg:pulsecond}.
The predecessor and terminal-weight estimates still give below-top
digits off the extremes. Row zero resets even if \(b=1\).
The fill length is \(n-1>p\), its strict rows \(b-n,t-n\)
are both within it, and the eventual-class propagation uses
\(q\ge4\), not \(n\ge10\). Even the first actual periodic
extremes are covered by the terminal propagation. Hence the last
two masks at \(t,b\) use their actual targets \(c,n\),
and both initial values remain excluded.

The single-addition proof works already at \(n\ge6\) for
\(4\le d\le n-2\), with trivial stabilizer. Its new digits
at 0,1,2 and old column equality checks are unchanged. Its
\(u=n-d\in[2,n-4]\), so the first reset row \(-1\) precedes
the modified row and \(U_{-1}\le w_{d+1}<b_3\), due also
to the terminal weight. Before modification all defaults are
below \(a\) because \(j+1,j+d<n\); afterwards
\(R_{-j}=w_j+w_{j+1},U_{-j}=0\) are at most \(b_j\)
and the actual incoming index is at most \(j-u+1\le n-1\).
The eventual zero prefix in the negative-phase argument is
crossed by genuine step \(d-2\in[2,n-4]\).
The default row \(2-n\) is below the modified row because
\(u\le n-4\). Its positive-target contributions have mask
one, and its terminal step sees the extra one at 2.
Thus the same two initial-value contradictions are valid.

There is one extra use of this construction with nontrivial
stabilizer: \(n=8,H=\{0,4\},S=\{3,4,7\}\).
Here \(L=G\setminus\{2,6\}\); take \(d=6\).
The required weights are \(w_5=w_6=0,w_4w_3>0\),
and \(u=2\), with no assumption on \(w_7\).
The same anchor legality proof applies. If any actual mask at
\(8k\) is zero, propagate by 8 to eventual zeros at phase 0,
then by steps 3,4 and predecessor to phases 3,4,7.
The reference digits \(R(3)=R(7)=0\) since \(5,1\notin S\);
step 3 therefore reaches phases 6 from 3 and 2 from 7.
The infinite-one phase set is consequently contained in
\(\{1,4,5\}=-S\) and excludes 6. For each
\(y\in-C\) the same inverse-step check gives
\(P+y=S\cup\{2\}\) by equal cardinalities (use predecessor
for class 7). The singleton difference of the sets forces a
single \(y\); \(6\notin P\) implies \(6+y\notin S\),
so \(R(-y)=f_y>0\). At a sufficiently late one of this
sole phase only the terminal step can contribute, contradicting
the upper digit bound. Hence every actual phase-zero mask is one.
If an actual phase-six mask is one, terminal propagation makes
that class eventually one and step 4 crosses the possible final
zero prefix as above. Thus phase six is always zero.
The original head contradictions at \(-6,-2\) exclude both
initial constants. This proves the exceptional nontrivial-stabilizer
case without dropping the stabilizer hypothesis in the general proof.

We finish the selection in all low orders. If \(h\ge2,q\ge4\)
and \(6\le n<10\), the only possibility is
\(n=8,h=2,q=4\). The quotient support is \(\{0,-1\}\);
its nonzero coset is \(\{3,7\}\), and the self-negative
element 4 of \(H\) must belong to the support. This is the
preceding exception.

For trivial stabilizer and a missing antipode write \(n=2N\).
If \(N\ge4\), the earlier two alternatives hold unchanged:
if \(w_2>0\), take \(d=N\) in \eqref{neg:extracond};
otherwise take \(s=N+2,t=2N-2\) with
\(t+2s-n=2N+2\). For \(N=4\) the reflection-fixed
positions cause no exception, and equal steps are allowed.
If \(N=3,n=6\), reflection forces \(S=\{4,5\}\).
For \(w_5>0\) use \(s=5,t=4\), then \(b=1,c=9\);
otherwise use Section~\ref{neg:order6} below.

For initial-segment quotient of trivial stabilizer with
\(n\ge2k+3\), \(k=1\) is diagonal.
If \(k=2\), one can avoid even the separate sparse-tail and
resonant arguments: for \(g=-1\) take \(s=t=n-2\),
with missing sum \(n-4\in[3,n-3]\) and
\(t+2s-n=2n-6\). If \(2g=-1\), take
\(g=(n-1)/2\ge3,d=g+2\in[4,n-2]\). Then
\(L=\{0,1,g,g+1,2g\}\), \(d\notin L\),
\(w_{d-1}=w_{n-2}=0\), and both required positive weights
in \eqref{neg:extracond} equal \(w_g>0\). This includes
\(n=7,d=5\).
If \(k\ge3,n\ge9\), use the earlier selection for \(n\ge10\);
at \(n=9,k=3\) the index \(r\) with \(rg=-1\)
is 1 or 2. For \(r=1,g=8\) take \(s=t=7\) with
missing sum 5; for \(r=2,g=4\) take \(s=4,t=3\)
with missing sum 7 and \(t+2s-9=2\).
Thus every low-order case has an actual construction, with
the one six-letter pair given next.

\subsection{Order six with genuine steps four and six}\label{neg:order6}
Let \(n=6,w_4=m_0\ge1,w_6=1\), all others zero.
Write \(a=m_0+1\), so the first four thresholds equal \(a\)
and the last two equal one. Take \(D_i=0\) for \(i<0\),
\(D_{2j}=1\) for \(j\ge0\), \(D_1=D_3=0\),
and \(D_{2j+1}=-1\) for \(j\ge2\).
Use the following streams beginning at \(-6\):
\[
\begin{array}{c|cc}
i&r_i&s_i\\\hline
-6,\ldots,-1&(1,a,a,0,a,0)&(0,a,0,0,0,1)\\
0,\ldots,5&(0,1,0,0,0,a)&(1,a,1,a-1,1,a-2)\\
i\ge6\text{ even}&0&2\\
i\ge7\text{ odd}&a&a-2
\end{array}
\]
Since \(\Delta_iD=D_{i-1}+m_0D_{i+4}+D_{i+6}-(a+1)D_i\),
the differences in the first two rows are respectively
\((1,0,a,0,a,-1)\), \((-1,-m_0,-1,-m_0,-1,2)\),
and thereafter \(-2,2\) by parity. Both streams lie in
\([0,a]\); top runs of \(r\) have length at most two.
For \(a>2\) the top positions in \(s\) are \(-5,1\);
for \(a=2\) also the even positions from 6, each followed
by zero in reverse reading. In either case resets occur in at
most three reads while thresholds are still \(a\).
The zero window \([-7,-1]\) and bounded difference show
equality of actual points, with distinct sources.

For \(v=r-\Delta E\), if the initial mask is zero, row
\(-3\) gives \(E_3=0\) by its terminal step, and then
\(E_2=0\) by predecessor. All even positions from 2 have zero
digit. Since \(4\mathbb N_0+6\mathbb N_0\) contains every
even integer at least four, propagation makes every sufficiently
late even mask zero, then all odd masks zero by the predecessor.
If initial one, row \(-5\) gives \(E_1=1\).
Its reference digit is 1, so the upper digit bound gives
\(E_0+m_0E_5+E_7\ge2\); thus \(E_5=1\) or \(E_7=1\).
All subsequent odd digits equal \(a\), and the same two-step
semigroup forces eventual ones on all odds, then all evens by
predecessor. Both constants contradict nonconstancy, so the
reference is isolated.

\subsection{The all-one family: actual complete central fibres}\label{neg:allone}
We recall the all-one non-ball case in the stronger form
needed for the complete-source statement: for every \(n\ge5\)
there is a disconnected complete central stable graph.
For orders five to nine the following are actual anchor pairs.
A word is specified by its finite head and its repeated period,
with low indices on the left.
\[
\begin{array}{c|l|l}
 n&\text{first head}&\text{first period}\\\hline
5&\texttt{000011101110001100110}&\texttt{00110}\\
6&\texttt{00010011110110000100}&\texttt{011100}\\
7&\texttt{001110011100011000111000}&\texttt{1110000}\\
8&\texttt{000111001111000110100111000}&\texttt{01110000}\\
9&\texttt{11000001100000111001111100011}&\texttt{000000011}
\end{array}
\]
\[
\begin{array}{c|l|l}
 n&\text{second head}&\text{second period}\\\hline
5&\texttt{110010000101111011000}&\texttt{11000}\\
6&\texttt{11010100100001110010}&\texttt{100110}\\
7&\texttt{111000100111000111000101}&\texttt{0101001}\\
8&\texttt{111100010001110001011000101}&\texttt{00101001}\\
9&\texttt{00000111011011001111000011000}&\texttt{010001000}
\end{array}
\]
Both streams avoid \(1^n\) including their periodic seams,
hence are original legal addresses.
Let \(L\) be their common head length, \(C=L+n-1\).
Starting with zero carry, update \(q\) by solving the original
integral equation \(Mq'=q+(r-s)e_1\), i.e., with
\(t=q+(r-s)e_1\), take
\(q'=(t_2,\ldots,t_n,t_1-\sum_{j=2}^nt_j)\).
The following entry carries at \(L\) return exactly after a
period of \(n\):
\[
\begin{array}{c|r|l}
n&L&q_L=q_{L+n}\\\hline
5&21&(1,1,-1,-1,0)\\
6&20&(1,-1,-1,0,1,0)\\
7&24&(-1,0,-1,1,0,0,1)\\
8&27&(0,-1,0,-1,1,0,0,1)\\
9&29&(0,1,0,0,0,1,0,-1,-1)
\end{array}
\]
Thus the bounded difference telescopes to the same point,
and the digit words differ before \(C\).
No different source can first diverge from the reference at or
after \(C\). Indeed reading any legal \(n-1\) consecutive
digits in the reference after the periodic cut synchronizes
its possible reverse automaton heights: reading zero resets,
reading one reduces residual height, and a run of \(n-1\) ones
by itself determines the surviving entrance/exit heights.
Beyond \(C\), the phase and reachable letter set therefore
repeat with the reference period. A first divergence there could
be postponed by inserting arbitrarily many complete reference
periods before it, preserving the actual head legality and
zero comparison carry up to the divergence. After it the
actual feasible comparison is unchanged except for time shift,
so bounded carry and legality give infinitely many distinct
actual sources at the original reference point. This contradicts
finite address multiplicity.

The remaining finite check for an isolated source uses only
the original letter occurrences, not a heuristic carry graph.
In letters numbered \(1,\ldots,n\), for high letter \(h<n\)
the low occurrence list is \((1,h+1)\) of digits 0,1,
and for \(h=n\) it is \((1)\) of digit 0.
Start a set of states \((q,l)\) with zero carry and every
low letter \(l\). At depth \(j\) take the known reference
digit at position \(j-1\); for every state and every original
occurrence of \(l\) in high letter \(h\), with digit \(s\),
compute \(q'\) by the integral update just displayed.
Retain \((q',h)\) if the carry cumulative amplitude is at
most one, \(q'\ne\pm e_1\), and also \(q'\ne0\) for
\(j\ge C\). Duplicates are merged. This includes every
actual distinct safe neighbour, since parents of safe edges
are safe or equal and a different address has diverged before
\(C\). The exact cardinalities of the distinct carries are:
\[
\begin{array}{c|rr|l}
n&C&\text{last depth}&\text{counts from }C\\\hline
5&25&30&9,8,6,3,2,0\\
6&25&31&13,12,10,9,7,3,0\\
7&30&37&21,20,19,17,13,11,7,0\\
8&34&42&37,36,34,33,31,27,23,15,0\\
9&37&46&129,128,127,125,121,113,97,65,2,0
\end{array}
\]
These counts can be checked directly from the finite recurrence,
including the extinction of the full decorated state set.
Thus no different safe source remains, while the other anchor
exists.

For \(n\ge10\) a fixed two-source family and a descent in
the order provide the proof; in this paragraph coordinates of
vectors begin at zero. Let \(p=n-1,r=2p,L=2n+4,T=L+3\),
\[
\begin{gathered}
 U=0001111\,0^{n-7}\,10010111\,0^{n-8}\,1110,\qquad
 Z=111100000\,1^{n-7}\,01001010\,1^{n-10}\,0001,\\
 V=\{5,p-3,p-2\},\quad J=\{0,1,p-1\},\\
 A=[V\cup\{4\}][V],\qquad B=[J\cup\{4\}][J].
\end{gathered}
\]
Here \([I]\) means the indicator word in \(p\) positions.
For a word \(W\) let \(C(W)=\sum_jW_jM^je\) with
\(e=e_0\), and for an \(r\)-period \(D\) let
\(s_D=(I-M^r)^{-1}C(D)\), with \(s_{D,t}\) its cyclic
shift at \(t\). Put \(X=C(U)+M^Ls_A\), and take the
central point \(\pi X\).

For any actual address \(w\) of this point, the remainder
\(R_j=M^{-j}(X-C(w[:j]))\) is bounded: its stable component
is an actual compact tail; its Perron component is a decaying term
minus a bounded discounted sum of digits. Set
\(c_t=R_{L+t}-s_{A,t}\), \(\delta_t=A_t-w_{L+t}\).
Initial values and transitions of \(c_t\) are integral.
For \(x=(c_t)_0,S=\sum c_t,h=x-S,k=h+\delta_t\),
the next state removes \(x\) and appends \(x+k\),
with new sum \(x+\delta_t\). The integer energy
\(\sum c_i^2-(\sum c_i)^2\) increases by \(2hk\ge0\):
\(h\in\mathbb Z,\delta_t\in\{-1,0,1\}\).
Boundedness makes the energy eventually constant.

The same holds after subtracting any integral comparison period
\(q_t\), yielding \((h-h_q)(k-k_q)=0\) eventually.
Two useful types of comparison words are
\[
 D_0(I)=[I\cup\{4\}][I],\quad |I|=3,\ 4\notin I;
 \qquad
 D_1(I)=[I\cup\{5\}][I\cup\{3,4\}],\quad
 |I|=2,\ I\cap\{3,4,5\}=\varnothing.
\]
With indicator polynomials and type \(e'\in\{0,1\}\), put
\(\Delta=I+B_{e'}-V\) (the indicator polynomial of the
reference subset \(V\)), \(B_0=0,B_1=t^3-t^4+t^5\).
Let \(g_j=-\Delta_j\) extended with period \(p\);
\(u_0=p^{-1}\sum jg_j\), \(u_{j+1}=u_j+g_j\), so
\(\sum_{j=0}^{p-1}u_j=0\).
The vector period \(v_t=(u_t,\ldots,u_{t+p})\) has input
\(g\). For type zero take \(q=v\).
For type one add the \(2p\)-periodic correction
\[
 z_4=e_p,\quad z_t=e_{p+4-t}-e_{p+5-t}\ (5\le t\le p+4),
 \quad z_{p+5}=-e_0,
\]
zero at all other phases. Substitution into the integer carry
transition verifies
\(q_t=s_{D,t}-s_{A,t}\). The comparison is integral precisely
when \(\sum_{i\in I}i\equiv-4e'\pmod p\), by the formula
for \(u_0\) and the integral correction.

The reference itself gives comparison \((h_q,k_q)=(0,0)\).
At each ordinary residue \(j\ne4\bmod p\) there is also an
integral comparison \((0,2A_t-1)\).
For \(j\in V\), use \(I=J\); for other residues
\(j\ne4\) choose \(I=\{j,k,-j-k\}\) of sum zero,
avoiding \(k=j,4,-2j,-j-4\) and the at most two
solutions of \(2k=-j\). Since \(p\ge9\), this is possible.
At residue 4 use \(D_1(\{p-3,p-1\})\), which gives
\((-1,0)\), \((1,0)\) in the two halves.
There are finitely many comparisons. The simultaneous stabilized
energy equations therefore force, writing the queue-first
coordinate at each time as \(x_j\) and its sum as \(S_j\),
\[
\begin{array}{ll}
j\not\equiv4\pmod p:&x_j=S_j,\quad x_{j+n}=S_{j+1},\\
j\equiv4\pmod p:&S_{j+1}=S_j,\quad x_{j+n}=x_j .
\end{array}
\]
Two ordinary transitions give \(S_{j+p}=S_j\) except at
residues 4 and 5. Setting \(b_m=S_{4+mp}=S_{5+mp}\),
the ordinary phase \(3+(m-1)p\) and exceptional phase
\(4+mp\) give \(b_{m-1}=b_{m+1}\).
Thus the queue coordinates and inputs are eventually \(2p\)
periodic. Extend this eventual word backward virtually to a period
\(D\). From \(e'=b_0-b_1=A_4-D_4\in\{0,1\}\),
the corresponding positions of its two halves differ only at
3,4,5 by \(-e',1-2e',e'\). The first half has exactly
\(4-e'\) ones. Hence \(D\) has one of the two displayed templates.
On late period boundaries the actual remainder and \(s_D\)
have the same stable projection and are rational; \(\pi\)
is injective on rational vectors since the Perron line has
successive-coordinate ratio irrational \(\beta\).
This proves that the actual period satisfies the integral
comparison condition.

The start of the virtual tail can be advanced uniformly to
\(T=L+3\). Each template has at most four ones in every
cyclic five-position window. As \(\sum_{i=1}^n\beta^{-i}=1\),
a legal reverse-discounted binary series has value at most one,
and the periodic value \(y^\circ\) of a template satisfies
\(1-y^\circ\ge1-\sum_{i=1}^5\beta^{-i}>\beta^{-6}\).
The Perron height at the reference cut satisfies
\[
 \beta^{-L}\ell X=\sum_{i=1}^{L}U_{L-i}\beta^{-i}-y_A^\circ,
 \qquad y_A^\circ=\sum_{i\ge1} A_{-i\bmod r}\beta^{-i}.
\]
The two legal reverse discounted series agree for the first
three places; the first differing blocks are \(0111,0110\)
for \(n\ge11\) and \(0111001,0111000\) for \(n=10\),
with \(U\) having digit one at the first discrepancy.
A legal remaining discounted suffix has value in \([0,1)\)
for these streams. Hence the first discrepancy dominates the
difference of their remaining suffixes and gives strict positivity;
agreement of the first three places bounds the difference by
\(\beta^{-3}\). Thus \(0<\beta^{-L}\ell X<\beta^{-3}\).
If \(j\) is the last differing digit between actual and
virtual tail, put
\[
 p_j=\sum_{i<j}w_i\beta^{i-j}\in[0,1),\qquad
 y_j^\circ=\sum_{i\ge1}\widehat D_{j-i}\beta^{-i}
 \in(0,1-\beta^{-6}).
\]
The actual and virtual remainders at \(j+1\) have the same
stable projection and are rational, so coincide by injectivity
on rational vectors. The backward recurrence gives
\(R_j-s_{D,j}=(w_j-\widehat D_j)e\), and taking the Perron
height gives
\[
 \beta^{-j}\ell X-p_j+y_j^\circ=w_j-\widehat D_j\in\{-1,1\}.
\]
The normalization \(\beta^{-L}\ell X>0\) and the bound
\(p_j<1\) make the left side strictly greater than \(-1\);
it must equal 1. Consequently
\(\beta^{-j}\ell X\ge1-y_j^\circ>\beta^{-6}\), and the
above upper bound \(\beta^{-L}\ell X<\beta^{-3}\)
gives \(j<L+3\). Thus it suffices to test a
length-\(T\) prefix \(W\) followed by the period \(D\)
beginning at phase 3, with exact displacement
\[
 C(W)=C(U)+M^L(C(D[:3])-q),
 \qquad q=(I-M^{2p})^{-1}(C(D)-C(A)).
 \tag{N28}\label{neg:unit-displacement}
\]

There is at most one legal prefix for a given template.
In length \(k\), the number of legal binary words is
\(N_k=\mathbf1^\top M^ke\), by the original substitution
recurrence. The high-to-low lexicographic rank of a legal
word \(W\) is \(\sum_k W_kN_k=\mathbf1^\top C(W)\):
when changing a 1 to 0 all legal shorter lower-position
words can be chosen. Hence the rank determines the legal prefix.

We detail the descent of \eqref{neg:unit-displacement}.
In \(\mathbb Z[t]/(f_n)\), \(f_n=t^n-\sum_{i<n}t^i\),
we have \(s=2-t=t^{-n}\), and \(1,t,\ldots,t^{n-1}\)
correspond to \(e,Me,\ldots,M^{n-1}e\) by an integral
unimodular basis change. Separate the polynomial
\[
 F=W-U-t^LD[:3]=F_0+t^nF_1+t^{2n}F_2,\qquad\deg F_2\le6.
\]
Since \((1-t^p)q=\Delta\) in this ring, the displacement
equation is equivalent to \(f_n\mid\mathcal E\), where
\[
 G=sF_0+F_1,\quad K=t^5\Delta-(t-1)^2G,\quad
 \mathcal E=sK-(t-1)^2F_2 .
\]
Writing \(\mathcal E=Qf_n\), \(\deg Q\le4,Q(1)=0\)
shows that its coefficients at 4 through \(n-1\) vanish.
The two canonical pairs \(UA^\infty, ZB^\infty\)
are legal. For the latter, direct substitution of the displayed
words yields
\(\mathcal E=(3-8t+5t^2+t^3-t^4)f_n\);
this identity can also be checked by multiplying by \(1-t\)
and using \(v=t^n\) as a formal variable, including the
empty repeated runs when \(n=10\).

Suppose \(n\ge17\). In the first two full rows of \(W\)
write their bits as \(a_i,b_i\), and \(C_i=2a_i-a_{i-1}+b_i\).
For \(9\le i<n\), the prescribed words give \(G_i=C_i\);
\(2K_i=K_{i-1}\) in this range. Since
\(2^{n-12}\mid K_{11}\) and \(|K_{11}|\le9\),
these integers vanish for \(11\le i<n\).
Thus
\[
 C_i-2C_{i-1}+C_{i-2}=1_{i-5\in I}\quad(11\le i<n).
\]
The integer list \(C_9,\ldots,C_{n-1}\) is convex,
of length at least eight with values in \([-1,3]\).
A strict decrease has at most three steps because four
would include the impossible adjacent \(0,-1\); a strict
increase has at most three because \(2,3\) is impossible.
Its minimum must occur at adjacent equal entries, which
cannot be \(-1,-1\), so it is nonnegative and the increase
has at most two steps. Consequently
\(C_{12}=C_{13}=C_{14}\in\{0,1,2\}\) (adjacent
3's are impossible). Substitution in the binary definition
gives \(a_{13}=a_{14},b_{13}=b_{14},9\notin I\).
These elementary endpoint bounds apply also at \(n=17\).

Delete column 14 of the two prefix rows and column 9 of the
two periodic half-words. Deleting column \(j\) in an
equal-coefficient window from \(j-k\) through \(j\)
commutes with multiplication by a polynomial of degree at
most \(k\), by comparing convolution coefficients.
Here \(F_{0,13}=F_{0,14}\), \(G_{12}=G_{13}=G_{14}\),
\(K_{13}=K_{14}=0\);
\(\mathcal D_{14}(t^5\Delta)=t^5\mathcal D_9\Delta\),
and \(F_2\) is unchanged. Thus
\(\mathcal E'=\mathcal D_{14}\mathcal E=Qf_{n-1}\)
(the last equality uses the constant coefficients of \(f_n\)
in positions 10 through 14).
This verifies the new displacement in the lower order itself,
whose integral matrix guarantees integrality of its comparison.
It is not a transport of a congruence by changing the modulus.
Any deleted prefix bit which is zero has an equal zero on its left;
deleting a one only shortens its run. Thus deletion cannot concatenate
a run of ones. Any newly forbidden run would have been an
old run of \(n-1\) ones avoiding the deletions. Before the
first deletion there are only 14 bits, between the two deletions
there are \(n-1\) bits (all one is impossible since the last
equals the next deleted bit), and after the second deletion
only \(n-8\) prefix bits remain. The period has at most four
initial ones, and its rotated initial zero precedes column 9.
Thus the lower-order word with its seam remains legal.
Different virtual periods remain different after deletion
(the deleted positions are zeros, also in the canonical periods),
and each period has at most one prefix. A third address would
therefore give a third address one order lower.

The seven finite bases \(10\le n\le16\) of this descent
require just the following explicit finite test. Enumerate
the subsets of the two displayed period templates, compute
\(q\) in \eqref{neg:unit-displacement} by rational elimination
in the matrix \(I-M^{2p}\), reject nonintegral \(q\), and
form the target vector of \(C(W)\).
If its coordinate sum is outside \([0,N_T)\), reject it;
otherwise invert the rank greedily from \(k=T-1\) to 0,
putting bit 1 precisely if the remaining rank is at least \(N_k\),
and then subtracting that number. Require final rank zero,
the exact full vector equality \eqref{neg:unit-displacement},
and absence of \(1^n\) in the recovered \(W\) followed
by two copies of the period rotated to phase 3.
The results, with the numbers of tested templates and integral
displacements, are
\[
\begin{array}{c|rrrrrrr}
n&10&11&12&13&14&15&16\\\hline
\text{templates}&71&105&148&201&265&341&430\\
\text{integral}&8&11&14&18&21&25&29\\
\text{accepted}&2&2&2&2&2&2&2
\end{array}
\]
In each case the accepted pairs are exactly
\((U A[:3],A),(Z B[:3],B)\).
The test uses only finite exact integer and rational arithmetic;
the displayed instructions suffice to reproduce it without an
oracle for addresses. Descent now shows that in every order
\(n\ge10\) the complete fibre at \(\pi X\) consists of
the two canonical infinite addresses.

Finally take depth \(h=n+7\).
For \(d=U-Z\) as a formal power series, the queue-first
coefficient generating function of the relative carry starting
from zero is
\[
 X_0(t)=\frac{t^n(1-t)d(t)}{1-(2-t)t^n}.
\]
Its coefficient at \(2n+3\) is
\([t^{n+3}](1-t)d+[t^3](2-t)(1-t)d=2\), using
\(d_{n+2}=d_{n+3}=0,d_1=d_2=-1,d_3=0\).
It is coordinate \(n-4\) (zero-indexed) of the relative
carry at depth \(h\), so the two labels cannot be adjacent
by safety. They are all the central incident labels there:
every actual closed central cylinder through that point has
a complete central address extending it. The resulting complete
stable graph has two isolated vertices. Together with the
five smaller-order witnesses this proves the all-one
complete-source assertion, and finishes all exceptional cases
of the negative bridge.

\end{document}